\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{mathrsfs}
\usepackage{stmaryrd}
\usepackage{booktabs}
\usepackage{array}
\usepackage{tabularx}
\usepackage{authblk}
\usepackage{xcolor}
\usepackage{graphicx}
\usepackage[export]{adjustbox}
\usepackage{float}
\usepackage{longtable}
\usepackage{calc}
\usepackage{newunicodechar}
\usepackage{xurl}
\usepackage[numbers]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!40!black,citecolor=blue!40!black,urlcolor=blue!40!black]{hyperref}

\let\origtextunderscore\_
\renewcommand{\_}{\origtextunderscore\allowbreak}

\usepackage{fancyhdr}
\fancypagestyle{plain}{%
  \fancyhf{}%
  \fancyfoot[C]{\small\textcopyright\ Copyright 2026 Catskills Research Company}%
  \fancyfoot[R]{\thepage}%
}

\usepackage[breakable,skins]{tcolorbox}
\definecolor{LeanGreen}{RGB}{20,120,80}
\newtcolorbox{rightsnotice}{%
  breakable,
  enhanced,
  colback=black!3,
  colframe=black!65,
  boxrule=0.6pt,
  arc=1.5pt,
  left=8pt, right=8pt, top=4pt, bottom=5pt,
  before skip=0.6\baselineskip,
  after skip=0.6\baselineskip,
  fontupper=\footnotesize,
  before upper={\setlength{\parindent}{0pt}\setlength{\parskip}{0.3em}},
  title={Rights and Licensing Notice},
  fonttitle=\sffamily\bfseries\footnotesize,
  colbacktitle=black!10,
  coltitle=black!90,
  toptitle=2pt,
  bottomtitle=2pt,
}
\newtcolorbox{sourcequote}[1]{%
  breakable,
  enhanced,
  colback=LeanGreen!5,
  colframe=LeanGreen!55!black,
  boxrule=0.45pt,
  arc=1.5pt,
  left=8pt, right=8pt, top=2pt, bottom=5pt,
  before skip=0.2\baselineskip,
  after skip=0.65\baselineskip,
  fontupper=\small,
  before upper={\setlength{\parindent}{1em}\setlength{\parskip}{0.35em}},
  title={#1},
  fonttitle=\sffamily\bfseries\scriptsize,
  colbacktitle=LeanGreen!14,
  coltitle=LeanGreen!80!black,
  toptitle=1.6pt,
  bottomtitle=1.6pt,
}

\newunicodechar{α}{\ensuremath{\alpha}}
\newunicodechar{β}{\ensuremath{\beta}}
\newunicodechar{σ}{\ensuremath{\sigma}}
\newunicodechar{φ}{\ensuremath{\varphi}}
\newunicodechar{μ}{\ensuremath{\mu}}
\newunicodechar{χ}{\ensuremath{\chi}}
\newunicodechar{ψ}{\ensuremath{\psi}}
\newunicodechar{Γ}{\ensuremath{\Gamma}}
\newunicodechar{Δ}{\ensuremath{\Delta}}
\newunicodechar{ℕ}{\ensuremath{\mathbb{N}}}
\newunicodechar{ℝ}{\ensuremath{\mathbb{R}}}
\newunicodechar{ℤ}{\ensuremath{\mathbb{Z}}}
\newunicodechar{∀}{\ensuremath{\forall}}
\newunicodechar{∃}{\ensuremath{\exists}}
\newunicodechar{¬}{\ensuremath{\neg}}
\newunicodechar{∧}{\ensuremath{\wedge}}
\newunicodechar{□}{\ensuremath{\square}}
\newunicodechar{◇}{\ensuremath{\lozenge}}
\newunicodechar{∼}{\ensuremath{\sim}}
\newunicodechar{→}{\ensuremath{\rightarrow}}
\newunicodechar{←}{\ensuremath{\leftarrow}}
\newunicodechar{↔}{\ensuremath{\leftrightarrow}}
\newunicodechar{↦}{\ensuremath{\mapsto}}
\newunicodechar{⇒}{\ensuremath{\Rightarrow}}
\newunicodechar{⟶}{\ensuremath{\longrightarrow}}
\newunicodechar{⟷}{\ensuremath{\longleftrightarrow}}
\newunicodechar{⟹}{\ensuremath{\Longrightarrow}}
\newunicodechar{⟺}{\ensuremath{\Longleftrightarrow}}
\newunicodechar{∈}{\ensuremath{\in}}
\newunicodechar{⊢}{\ensuremath{\vdash}}
\newunicodechar{⊨}{\ensuremath{\vDash}}
\newunicodechar{≠}{\ensuremath{\neq}}
\newunicodechar{≈}{\ensuremath{\approx}}
\newunicodechar{≅}{\ensuremath{\cong}}
\newunicodechar{≪}{\ensuremath{\ll}}
\newunicodechar{⊆}{\ensuremath{\subseteq}}
\newunicodechar{⊇}{\ensuremath{\supseteq}}
\newunicodechar{⊋}{\ensuremath{\supsetneq}}
\newunicodechar{⊑}{\ensuremath{\sqsubseteq}}
\newunicodechar{⊔}{\ensuremath{\sqcup}}
\newunicodechar{⊓}{\ensuremath{\sqcap}}
\newunicodechar{⊤}{\ensuremath{\top}}
\newunicodechar{⊥}{\ensuremath{\bot}}
\newunicodechar{⊣}{\ensuremath{\dashv}}
\newunicodechar{↪}{\ensuremath{\hookrightarrow}}
\newunicodechar{↟}{\ensuremath{\Uparrow}}
\newunicodechar{⇄}{\ensuremath{\rightleftarrows}}
\newunicodechar{⇑}{\ensuremath{\Uparrow}}
\newunicodechar{⨆}{\ensuremath{\bigcup}}
\newunicodechar{𝕆}{\ensuremath{\mathbb{O}}}
\newunicodechar{∪}{\ensuremath{\cup}}
\newunicodechar{⊕}{\ensuremath{\oplus}}
\newunicodechar{×}{\ensuremath{\times}}
\newunicodechar{⟨}{\ensuremath{\langle}}
\newunicodechar{⟩}{\ensuremath{\rangle}}
\newunicodechar{₀}{\textsubscript{0}}
\newunicodechar{₁}{\textsubscript{1}}
\newunicodechar{ₙ}{\textsubscript{n}}
\newunicodechar{⁺}{\textsuperscript{+}}
\newunicodechar{′}{\ensuremath{^{\prime}}}
\newunicodechar{¹}{\textsuperscript{1}}
\newunicodechar{ⁱ}{\textsuperscript{i}}
\newunicodechar{⁻}{\textsuperscript{-}}
\newunicodechar{ⁿ}{\textsuperscript{n}}
\newunicodechar{₂}{\textsubscript{2}}
\newunicodechar{₃}{\textsubscript{3}}
\newunicodechar{ₖ}{\textsubscript{k}}
\newunicodechar{ₘ}{\textsubscript{m}}
\newunicodechar{ₚ}{\textsubscript{p}}
\newunicodechar{ₜ}{\textsubscript{t}}
\newunicodechar{ᵢ}{\textsubscript{i}}
\newunicodechar{ⱼ}{\textsubscript{j}}
\newunicodechar{₊}{\textsubscript{+}}
\newunicodechar{Η}{\ensuremath{\mathrm{H}}}
\newunicodechar{Θ}{\ensuremath{\Theta}}
\newunicodechar{Κ}{\ensuremath{\mathrm{K}}}
\newunicodechar{Σ}{\ensuremath{\Sigma}}
\newunicodechar{ι}{\ensuremath{\iota}}
\newunicodechar{λ}{\ensuremath{\lambda}}
\newunicodechar{τ}{\ensuremath{\tau}}
\newunicodechar{ω}{\ensuremath{\omega}}
\newunicodechar{≤}{\ensuremath{\leq}}
\newunicodechar{≥}{\ensuremath{\geq}}
\newunicodechar{≃}{\ensuremath{\simeq}}
\newunicodechar{∉}{\ensuremath{\notin}}
\newunicodechar{∋}{\ensuremath{\ni}}
\newunicodechar{∅}{\ensuremath{\emptyset}}
\newunicodechar{∘}{\ensuremath{\circ}}
\newunicodechar{∞}{\ensuremath{\infty}}
\newunicodechar{∨}{\ensuremath{\vee}}
\newunicodechar{∩}{\ensuremath{\cap}}
\newunicodechar{∏}{\ensuremath{\prod}}
\newunicodechar{⋀}{\ensuremath{\bigwedge}}
\newunicodechar{⋁}{\ensuremath{\bigvee}}
\newunicodechar{⋂}{\ensuremath{\bigcap}}
\newunicodechar{⊬}{\ensuremath{\nvdash}}
\newunicodechar{⊭}{\ensuremath{\nvDash}}
\newunicodechar{↑}{\ensuremath{\uparrow}}
\newunicodechar{↓}{\ensuremath{\downarrow}}
\newunicodechar{↥}{\ensuremath{\Uparrow}}
\newunicodechar{⟸}{\ensuremath{\Longleftarrow}}
\newunicodechar{⨅}{\ensuremath{\bigcap}}
\newunicodechar{◁}{\ensuremath{\triangleleft}}
\newunicodechar{▸}{\ensuremath{\blacktriangleright}}
\newunicodechar{𝓕}{\ensuremath{\mathcal{F}}}
\newunicodechar{─}{\-}
\newunicodechar{└}{\textasciigrave{}|}
\newunicodechar{├}{\textbar{}}
\newunicodechar{ē}{\={e}}
\newunicodechar{ń}{\'{n}}
\newunicodechar{ḡ}{\={g}}
\newunicodechar{·}{\textperiodcentered{}}
\newunicodechar{—}{\textemdash{}}
\newunicodechar{–}{\textendash{}}
\newunicodechar{…}{\ldots}
\newunicodechar{§}{\S}
\newunicodechar{│}{\ensuremath{\mid}}
\newunicodechar{✓}{\ensuremath{\checkmark}}
\newunicodechar{æ}{\ae}
\newunicodechar{ö}{\"o}
\newunicodechar{ˢ}{\textsuperscript{s}}
\newunicodechar{Φ}{\ensuremath{\Phi}}
\newunicodechar{Ψ}{\ensuremath{\Psi}}
\newunicodechar{Ω}{\ensuremath{\Omega}}
\newunicodechar{γ}{\ensuremath{\gamma}}
\newunicodechar{δ}{\ensuremath{\delta}}
\newunicodechar{ε}{\ensuremath{\varepsilon}}
\newunicodechar{ζ}{\ensuremath{\zeta}}
\newunicodechar{θ}{\ensuremath{\theta}}
\newunicodechar{κ}{\ensuremath{\kappa}}
\newunicodechar{ν}{\ensuremath{\nu}}
\newunicodechar{ξ}{\ensuremath{\xi}}
\newunicodechar{π}{\ensuremath{\pi}}
\newunicodechar{ϕ}{\ensuremath{\phi}}
\newunicodechar{ᵀ}{\ensuremath{^{T}}}
\newunicodechar{ᵇ}{\ensuremath{^{b}}}
\newunicodechar{ᵈ}{\ensuremath{^{d}}}
\newunicodechar{ᵏ}{\ensuremath{^{k}}}
\newunicodechar{ᵖ}{\ensuremath{^{p}}}
\newunicodechar{ᵗ}{\ensuremath{^{t}}}
\newunicodechar{ᵧ}{\ensuremath{_{\gamma}}}
\newunicodechar{ᶻ}{\ensuremath{^{z}}}
\newunicodechar{ₐ}{\ensuremath{_{a}}}
\newunicodechar{ₓ}{\ensuremath{_{x}}}
\newunicodechar{ℂ}{\ensuremath{\mathbb{C}}}
\newunicodechar{ℑ}{\ensuremath{\Im}}
\newunicodechar{ℜ}{\ensuremath{\Re}}
\newunicodechar{∂}{\ensuremath{\partial}}
\newunicodechar{∑}{\ensuremath{\sum}}
\newunicodechar{−}{\ensuremath{-}}
\newunicodechar{∓}{\ensuremath{\mp}}
\newunicodechar{√}{\ensuremath{\surd}}
\newunicodechar{∫}{\ensuremath{\int}}
\newunicodechar{∬}{\ensuremath{\iint}}
\newunicodechar{⊗}{\ensuremath{\otimes}}
\newunicodechar{𝒜}{\ensuremath{\mathcal{A}}}
\newunicodechar{𝒯}{\ensuremath{\mathcal{T}}}
\newunicodechar{𝒱}{\ensuremath{\mathcal{V}}}

\hypersetup{pdftitle={Formalization of Lyasoff's Asian Option Model},pdfauthor={Lars Warren Ericson}}

\title{\textbf{Formalization of Lyasoff's Asian Option Model}}

        \author[1]{\textbf{Lars Warren Ericson}}
        \affil[1]{Catskills Research Company}
        \affil[1]{\url{https://github.com/catskillsresearch/lyasoff2016}}
        \affil[1]{\texttt{lars.ericson@catskillsresearch.com}}

        \date{\today}

\begin{document}

        \maketitle

        \begin{center}
          \small
          \textbf{ORCID:} 0000-0001-8299-9361 \\
          \textbf{Palomar Registration:} \url{https://palomar-registry.org/entry.html?id=PALOMAR-2026-11-19-000018&version=1}
        \end{center}

        \begin{abstract}
        Lyasoff gives integral formulae for the joint law of \(\bigl(\int_0^t e^{\sigma W_s+\mu s}\,ds,\, W_t\bigr)\) via a contour equation for a kernel \(g\), recovering Yor's density as an extremal case, and applies the \(\pi/2\) formula of order \(4\) to Asian call pricing and numerical tables.

This formalization checks the paper's definitions and main theorems in Lean 4 / Mathlib, including the constructive \(\pi\)/\(\pi/2\) density identifications, the Asian pricing identity \(\mathbb{E}[(\int-k)_+]=\iint \Re F\) and the strike-delta identity. All 40 proof-chart theorems are proved, with no \texttt{sorry} and no project axioms; their axiom footprint is only \texttt{propext}, \texttt{Quot.sound} and \texttt{Classical.choice}. A supplementary bent-contour form of the Asian integral is proved under one stated domination hypothesis (\texttt{BendDominated}), recorded as a known gap.

Tables 1--4 are recorded as the paper's reported numerical data only. They are not certified in Lean, and no Lean statement relates the printed digits to the Asian price. An independent high-precision Python computation, outside Lean, agrees with the printed values to about \(10^{-9}\). Palomar registration: \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-11-19-000018&version=1}{PALOMAR-2026-11-19-000018}, version 1.
        \end{abstract}

        \begin{rightsnotice}
        This writeup is offered under the CC~BY~4.0 license and the original
        Lean~4 formalization code under the Apache License, Version~2.0,
        \textbf{excluding} third-party material. All brief verbatim excerpts
        from Andrew Lyasoff, \emph{Another look at the integral of exponential
        Brownian motion and the pricing of Asian options}, Finance and
        Stochastics 20 (2016), 1061--1096 (appearing in green quotation boxes),
        as well as any numerical values from Tables~1--4 of that article
        transcribed as data in the linked Lean files preserved in the Palomar Archive
        (\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/TableParams.lean}{\texttt{Lyasoff2016/\allowbreak{}TableParams.lean}},
        \href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/TableClassical.lean}{\texttt{Lyasoff2016/\allowbreak{}TableClassical.lean}}, and
        \href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/TableClaim.lean}{\texttt{Lyasoff2016/\allowbreak{}TableClaim.lean}}), are \textbf{not} covered
        by the CC~BY~4.0 or Apache-2.0 licenses and remain under the copyright
        and rights of their respective holders. Unboxed passages labeled
        \textbf{Summary} are original paraphrases by the author of this
        formalization citing the corresponding pages, sections, equations, and
        tables of Lyasoff~(2016). Tables~1--4 are not reproduced in the text;
        readers are referred to pp.~1094--1095 of the published article.
        \end{rightsnotice}

        \clearpage
        \tableofcontents
        \clearpage

\clearpage
\section{Introduction}\label{introduction}

\begin{figure}[H]
\centering
\includegraphics[max width=0.92\linewidth,keepaspectratio]{Asian-18a5e53df3.pdf}
\caption{Section dependencies (§1--§6): arrows point from a prerequisite section to the section that uses it}
\end{figure}

This formalization reconstructs Lyasoff's Asian option model \cite{lyasoff2016} in Lean 4 \cite{lean4,gh-lean4}, using Mathlib \cite{mathlib2020,gh-mathlib4}.

The Lean library \texttt{Lyasoff2016} follows the paper's section order. Density identities are proved without classical citation axioms (Palomar-clean). The §6 differentiation results are proved. Tables 1--4 are reported data only, not certified prices; the former numerical enclosure statements were withdrawn, not proved.

\textbf{Faithfulness note (Yor / Rem 5.1).} The paper recovers Yor by specializing a previously proved \(\pi\)-density. Lean reaches the same joint law by Laplace matching: \texttt{yor\allowbreak{}Density} is identified with \texttt{joint\allowbreak{}Law}, and density is often transferred \emph{from} Yor \emph{to} the \(\pi\)-family rather than the other way around.

\textbf{Rights and source-excerpt conventions.} Throughout §§1--6, green quotation boxes contain only brief verbatim mathematical statements or displays from Lyasoff (2016) \cite{lyasoff2016} directly needed by the formalization; those excerpts (and any numerical values from Tables 1--4 transcribed as data in the Lean files linked in this edition and preserved in the Palomar Archive) are excluded from the CC BY 4.0 and Apache-2.0 licenses and remain under the rights of their copyright holders. Unboxed passages labeled \textbf{Summary} are original paraphrases with explicit page, section, equation, and table references to Lyasoff (2016). Tables 1--4 are not reproduced in this writeup; readers are referred to pp.~1094--1095 of the published article. \#\#\# Sources, software and AI assistance

The Brownian-motion and stochastic-calculus proofs build on the pinned BrownianMotion, Kolmogorov extension and formal-mathfin repositories \cite{gh-brownian-motion,gh-kolmogorov-extension4,gh-formal-mathfin}. All direct and transitive Lake repositories, with their pinned revisions, are credited in the bibliography; the exact full hashes are in \texttt{lake-manifest.\allowbreak{}json} and \texttt{vendor/\allowbreak{}SOURCES}. LeanCert is not a dependency of this formalization.

Challenge/Solution packaging follows the scott\_models and nowakowska1982 repositories \cite{gh-scott-models,gh-nowakowska1982}, using the Palomar policy, Comparator conventions and formalization metadata schema \cite{gh-palomar-policy,gh-comparator,gh-formalization-yaml}. This repository is registered with Palomar as \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-11-19-000018&version=1}{PALOMAR-2026-11-19-000018} \cite{palomar-lyasoff2016}, version 1. \textbf{Palomar Registration:} \url{https://palomar-registry.org/entry.html?id=PALOMAR-2026-11-19-000018&version=1}. The Unicode-to-LaTeX listing sanitizer was adapted from scott1964 \cite{gh-scott1964}. The formalization source is available on GitHub \cite{gh-lyasoff2016}.

\textbf{Lean source.} This Hexagon edition does not print the Lean source code. Each module links to its file in the \href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/tree/2c80684d62f4c38762b01519a0cc983d11951bb2}{Palomar Archive snapshot} at commit \mbox{\texttt{2c80684}}.

The independent Python table checks use the Geman--Yor transform and Linetsky's spectral representation \cite{gemanyor1993,linetsky2004}, with mpmath's Talbot and optional de Hoog inversions \cite{mpmath,talbot1979,dehoog1982}. These are numerical experiments, not Lean-certified error bounds. Only agreement at absolute level 1e-9 is reported; no theorem connects the printed table digits to the price.

Lars Warren Ericson directed and reviewed the development and takes responsibility for the mathematical claims. As recorded in \texttt{formalization.\allowbreak{}yaml}, AI assistance used Cursor Grok 4.7, Cursor Composer, Claude Fable and Google Gemini through Cursor \cite{ai-cursor-agents}. The module English summaries record Grok Bot as their AI author \cite{ai-grok-bot}. These names reproduce the repository's provenance records, not guesses about model identities or independent reviews. Andrew Lyasoff did not participate in, review or endorse this formalization.

\clearpage
\section{§1 Setting and time reversal}\label{setting-and-time-reversal}

Paper: Lyasoff pp.~1061--1063 (setting) and time-reversibility (1.3).

\begin{figure}[H]
\centering
\includegraphics[max width=0.92\linewidth,keepaspectratio]{Asian-Section1-8045e206bf.pdf}
\caption{Subsection dependencies within §1}
\end{figure}

Subsections follow Lean import order; labels are mathematical English.

\subsection{Brownian setting and standing notation}\label{brownian-setting-and-standing-notation}

\begin{sourcequote}{Lyasoff (2016), p.~1061, (1.1)}
\[
\begin{aligned}
\phi_{t,\sigma}(x,y) &:= \frac{1}{\mathrm{d}x\,\mathrm{d}y}\,\mathbb{P}\!\left[\int_0^t e^{\sigma W_s}\,\mathrm{d}s \in \mathrm{d}x,\, W_t \in \mathrm{d}y\right] \\
&= \frac{1}{x}\,e^{-\frac{1}{2x}(1+e^{2y})}\,\theta\!\left(\frac{e^y}{x},\,t\right),
\end{aligned}
\qquad\text{(1.1)}
\]
\end{sourcequote}

\par\medskip\noindent\textbf{Summary (Lyasoff (2016), pp.~1061--1063, (1.1)--(1.3); p.~1065, Proposition 2.2).}\ Lyasoff opens §1 by recalling Yor's integral representation (1.1) for the joint density \(\phi_{t,\sigma}(x,y)\) at \(\sigma = 2\) (p.~1061) and explains why the non-absolute integrability of the underlying triple integral (failure of Fubini's theorem) stems from viewing (1.1) as a convolution of inverse-gamma densities of the form (1.2) on \(\mathbb{R}_{++}\) (p.~1062). On p.~1063, equation (1.3) states the Brownian time-reversibility identity equating the joint law of \(\bigl(\int_0^t V_1(s,W_s)\,\mathrm{d}s,\ldots,\int_0^t V_n(s,W_s)\,\mathrm{d}s, W_t\bigr)\) with that of the reversed functionals evaluated along \(W_t - W_s\). Proposition 2.2 (p.~1065) introduces the standing notation for the conditional density \(\phi_{t,\sigma}(x\mid y)\), the joint density \(\phi_{t,\sigma}(x,y) = (2\pi t)^{-1/2} e^{-y^2/(2t)}\phi_{t,\sigma}(x\mid y)\), and the infinite-horizon density \(\psi_{\sigma,\nu}(x)\) for \(\nu < 0\).
\par\medskip

Standing notation for the whole formalization: Brownian motion as Mathlib's \texttt{Is\allowbreak{}Brownian\allowbreak{}Real}, the exponential functional \texttt{exp\allowbreak{}Int} (∫₀ᵗ e\^{}\{σW\_s+νs\} ds), the joint law of \texttt{(exp\allowbreak{}Int,\ W\_\allowbreak{}t)}, and what it means for a function to be a joint or conditional density of that law. It also records the inverse-Gamma family (1.2) and states the time-reversal identity (1.3) as \texttt{time\_\allowbreak{}reversal}.

Mathematical English for \texttt{Setting.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Abbreviation} (\texttt{Is\allowbreak{}BM}). a Brownian motion starts at 0, has continuous paths, and Gaussian independent increments. We use Mathlib's \texttt{Is\allowbreak{}Brownian\allowbreak{}Real} (time indexed by \texttt{ℝ≥0}).

\textbf{Definition} (\texttt{exp\allowbreak{}Int}). the integral of exponential Brownian motion with drift up to time t.

\textbf{Definition} (\texttt{joint\allowbreak{}Law}). the law of the pair (∫₀ᵗ e\^{}\{σW\_s+νs\} ds, W\_t).

\textbf{Definition} (\texttt{Is\allowbreak{}Joint\allowbreak{}Density}). φ is a Lebesgue density of that joint law.

\textbf{Definition} (\texttt{Is\allowbreak{}Cond\allowbreak{}Density}). the conditional density φ(x\textbar y) of the integral given W\_t = y, related by φ(x,y) = gaussianPDF(y) · φ(x\textbar y).

\textbf{Definition} (\texttt{pd}). mixed partial ∂\textsuperscript{\{m+n\}/∂x}m ∂y\^{}n.

\textbf{Definition} (\texttt{inv\allowbreak{}Gamma\allowbreak{}Density}). inverse-Gamma shape densities a\^{}\{p-1\}/Γ(p-1) · x\^{}\{-p\} e\^{}\{-a/x\}.

\textbf{Theorem} (\texttt{time\_\allowbreak{}reversal}). time-reversibility in law for integral functionals of BM: (∫ V\_i(s,W\_s) ds, W\_t) has the same law as (∫ V\_i(t-s, W\_t-W\_s) ds, W\_t).

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/Setting.lean}{Lyasoff2016/\allowbreak{}Setting.lean}}\par\smallskip

\subsection{Helpers for Brownian time-reversal on a fixed interval {[}0, t{]}}\label{helpers-for-brownian-time-reversal-on-a-fixed-interval-0-t}

\par\medskip\noindent\textbf{Summary (Lyasoff (2016), p.~1063, proof of (1.3)).}\ Lyasoff notes prior appearances of the time-reversibility identity (1.3) (typically for \(n=1\) and \(V_1(s,w)=e^{\sigma w}\)) in the literature and proves it directly by defining the time-reversed Brownian motion \(B_s^t := W_t - W_{t-s}\) on \([0,t]\) and substituting \(s \mapsto t-s\) in the \(n\) integrals.
\par\medskip

Brownian time reversal on a fixed interval: \texttt{time\allowbreak{}Reversed} maps \texttt{W} to \texttt{s\ ↦\ W\_t\ −\ W\_\{t−s\}}, and the module proves that this process is again a Brownian motion on \texttt{{[}0,\ t{]}} by computing its covariance and checking it is Gaussian. This is the ingredient behind the paper's identity (1.3).

Mathematical English for \texttt{Time\allowbreak{}Reversal.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{time\allowbreak{}Reversed}). on {[}0,t{]}, the process s ↦ W\_t − W\_\{t−s\} is again Brownian; past t we keep W.

\textbf{Theorem} (\texttt{covariance\_\allowbreak{}time\allowbreak{}Reversed\_\allowbreak{}le}). for s,u ≤ t the time-reversed increments have BM covariance min(s,u).

Supporting declarations without a docstring: \texttt{zero}, \texttt{eq\_\allowbreak{}on\_\allowbreak{}Icc}, \texttt{eq\_\allowbreak{}of\_\allowbreak{}gt}, \texttt{eq\_\allowbreak{}fun\_\allowbreak{}le}, \texttt{eq\_\allowbreak{}fun\_\allowbreak{}gt}, \texttt{covariance\_\allowbreak{}time\allowbreak{}Reversed\_\allowbreak{}aux}, \texttt{is\allowbreak{}Gaussian\allowbreak{}Process\_\allowbreak{}time\allowbreak{}Reversed}, \texttt{is\allowbreak{}Pre\allowbreak{}Brownian\allowbreak{}Real\_\allowbreak{}time\allowbreak{}Reversed}, \texttt{is\allowbreak{}Brownian\allowbreak{}Real\_\allowbreak{}time\allowbreak{}Reversed}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/TimeReversal.lean}{Lyasoff2016/\allowbreak{}TimeReversal.lean}}\par\smallskip

\subsection{Brownian scaling for the exponential functionals of the paper}\label{brownian-scaling-for-the-exponential-functionals-of-the-paper}

Brownian scaling for the exponential functionals: \texttt{(∫₀ᵗ\ e\^{}\{W\_s\}\ ds,\ W\_t)} has the same law as \texttt{(σ²\ ∫₀\^{}\{t/σ²\}\ e\^{}\{σW\_s\}\ ds,\ σ\ W\_\{t/σ²\})}, the analogous infinite-horizon identity, and the resulting transformation rules for joint and infinite-horizon densities (p.~1066).

Mathematical English for \texttt{Brownian\allowbreak{}Scaling.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Theorem} (\texttt{is\allowbreak{}Brownian\allowbreak{}Real\_\allowbreak{}path\_\allowbreak{}functional}). A functional of the path which is measurable on \texttt{C(ℝ≥0,\ ℝ)} is a.e.-measurable along a Brownian motion, and its law does not depend on the Brownian motion.

\textbf{Theorem} (\texttt{measurable\_\allowbreak{}path\_\allowbreak{}integral\_\allowbreak{}Ioi}). Measurability on path space of \texttt{x\ ↦\ ∫\_\{s\ \textgreater{}\ a\}\ V(s,\ x\_s)\ ds} for jointly continuous \texttt{V}.

\textbf{Theorem} (\texttt{measurable\_\allowbreak{}path\_\allowbreak{}interval\allowbreak{}Integral}). Measurability on path space of \texttt{x\ ↦\ ∫ₐᵇ\ V(s,\ x\_\allowbreak{}s)\ ds} for jointly continuous \texttt{V}.

\textbf{Theorem} (\texttt{joint\allowbreak{}Law\_\allowbreak{}scaling}). Finite horizon: \texttt{(∫₀ᵗ\ e\^{}\{W\_s\}\ ds,\ W\_t)\ =ᵈ\ (σ²\ ∫₀\^{}\{t/σ²\}\ e\^{}\{σ\ W\_s\}\ ds,\ σ\ W\_\{t/σ²\})}.

\textbf{Theorem} (\texttt{infty\allowbreak{}Law\_\allowbreak{}scaling}). Infinite horizon: \texttt{∫₀\^{}∞\ e\^{}\{W\_s\ +\ ν\ s\}\ ds\ =ᵈ\ σ²\ ∫₀\^{}∞\ e\^{}\{σ\ W\_s\ +\ ν\ σ²\ s\}\ ds}.

\textbf{Theorem} (\texttt{map\_\allowbreak{}with\allowbreak{}Density\_\allowbreak{}eq\_\allowbreak{}of\_\allowbreak{}map\_\allowbreak{}eq\_\allowbreak{}smul}). If a measurable equivalence \texttt{e} scales \texttt{μ} by \texttt{k}, then it sends the density \texttt{f} to \texttt{k\ ·\ f\ ∘\ e⁻¹}.

\textbf{Theorem} (\texttt{joint\allowbreak{}Density\_\allowbreak{}scaling\_\allowbreak{}pos\allowbreak{}Part}). Paper p.~1066, first scaling display, for the positive parts of continuous densities: \texttt{φ\_\{t,1\}(x,y)\ =\ σ⁻³\ φ\_\{t/σ²,σ\}(x/σ²,\ y/σ)}.

\textbf{Theorem} (\texttt{infty\allowbreak{}Density\_\allowbreak{}scaling\_\allowbreak{}pos\allowbreak{}Part}). Paper p.~1066, third scaling display, for the positive parts of continuous densities: \texttt{ψ\_\{1,ν\}(x)\ =\ σ⁻²\ ψ\_\{σ,νσ²\}(x/σ²)}.

Supporting declarations without a docstring: \texttt{is\allowbreak{}Brownian\allowbreak{}Real\_\allowbreak{}scaled}, \texttt{map\_\allowbreak{}mul\_\allowbreak{}left\_\allowbreak{}with\allowbreak{}Density}, \texttt{map\_\allowbreak{}prod\_\allowbreak{}mul\_\allowbreak{}with\allowbreak{}Density}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/BrownianScaling.lean}{Lyasoff2016/\allowbreak{}BrownianScaling.lean}}\par\smallskip

\subsection{Cameron--Martin--Girsanov for a constant drift, at the level of path functionals}\label{cameronmartingirsanov-for-a-constant-drift-at-the-level-of-path-functionals}

Cameron--Martin--Girsanov for a constant drift at the level of path functionals: adding a drift \texttt{μs} reweights the law of any measurable path functional by the exponential martingale. Applied to \texttt{(exp\allowbreak{}Int,\ W\_\allowbreak{}t)} this gives the density relation (2.2) between drift \texttt{μ} and drift \texttt{0}.

Mathematical English for \texttt{Cameron\allowbreak{}Martin.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Theorem} (\texttt{is\allowbreak{}Brownian\allowbreak{}Real\_\allowbreak{}path\_\allowbreak{}functional\_\allowbreak{}two}). The law of a measurable path functional is the same along any two Brownian motions, even when they live under different probability measures (or on different spaces).

\textbf{Theorem} (\texttt{set\allowbreak{}Integral\_\allowbreak{}with\allowbreak{}Density\_\allowbreak{}of\allowbreak{}Real\_\allowbreak{}mul}). Set integrals against \texttt{μ.\allowbreak{}with\allowbreak{}Density\ (of\allowbreak{}Real\ ∘\ Z)} for a nonnegative real density \texttt{Z}.

\textbf{Theorem} (\texttt{is\allowbreak{}Brownian\allowbreak{}Real\_\allowbreak{}drift\_\allowbreak{}girsanov}). \textbf{Girsanov for a constant drift, frozen after the horizon.} If \texttt{B} is a Brownian motion under \texttt{P} with measurable marginals, then under \texttt{Q\ =\ exp(−θ\ B\_\allowbreak{}T\ −\ θ²\ T\ /\allowbreak{}\ 2)\ ·\ P} the process \texttt{u\ ↦\ B\_\allowbreak{}u\ +\ θ\ (u\ ∧\ T)} is a Brownian motion.

\textbf{Theorem} (\texttt{cameron\allowbreak{}Martin\_\allowbreak{}path\_\allowbreak{}functional}). \textbf{Cameron--Martin for a constant drift.} For a Brownian motion \texttt{W} under \texttt{P} and a measurable path functional \texttt{F}, the law of \texttt{F\ (W\ +\ θ\ (·\ ∧\ T))} under \texttt{exp(−θ\ W\_\allowbreak{}T\ −\ θ²\ T\ /\allowbreak{}\ 2)\ ·\ P} is the law of \texttt{F\ W} under \texttt{P}.

\textbf{Theorem} (\texttt{map\_\allowbreak{}with\allowbreak{}Density\_\allowbreak{}comp}). Pushing a density forward along the map that defines it.

\textbf{Theorem} (\texttt{joint\allowbreak{}Law\_\allowbreak{}girsanov}). Paper p.~1066, (2.2) at the level of laws: the joint law with drift \texttt{σθ}, tilted by \texttt{exp(−θ\ y\ −\ θ²\ t\ /\allowbreak{}\ 2)} and translated by \texttt{y\ ↦\ y\ +\ θ\ t}, is the driftless joint law.

\textbf{Definition} (\texttt{shift\allowbreak{}Snd}). Translation in the second coordinate, as a measurable equivalence of the plane.

\textbf{Theorem} (\texttt{joint\allowbreak{}Density\_\allowbreak{}girsanov\_\allowbreak{}pos\allowbreak{}Part}). Paper p.~1066, (2.2), for the positive parts of continuous densities: \texttt{φ\_\{σθ\}(x,\ y)\ =\ e\^{}\{θ\ y\ +\ θ²\ t\ /\ 2\}\ φ\_0(x,\ y\ +\ θ\ t)}.

Supporting declarations without a docstring: \texttt{map\_\allowbreak{}shift\allowbreak{}Snd\_\allowbreak{}volume}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/CameronMartin.lean}{Lyasoff2016/\allowbreak{}CameronMartin.lean}}\par\smallskip

\subsection{\texorpdfstring{Joint integrability of \texttt{(s,\ ω)\ ↦\ exp\ (σ\ W\_\allowbreak{}s\ ω\ +\ ν\ s)} on \texttt{(0,\ t{]}\ ×\ Ω} for a Brownian\ldots{}}{Joint integrability of (s, ω) ↦ exp (σ W\_s ω + ν s) on (0, t{]} × Ω for a Brownian\ldots{}}}\label{joint-integrability-of-s-ux3c9-exp-ux3c3-w_s-ux3c9-ux3bd-s-on-0-t-ux3c9-for-a-brownian}

Integrability of \texttt{exp(σW\_\allowbreak{}s\ +\ νs)} along a Brownian motion: the Gaussian moment generating function \texttt{E{[}e\^{}\{σW\_s+νs\}{]}\ =\ e\^{}\{(ν+σ²/2)s\}} and joint integrability on \texttt{(0,\ t{]}\ ×\ Ω}, which justifies swapping \texttt{E} with \texttt{∫₀ᵗ\ ds}.

Mathematical English for \texttt{Exp\allowbreak{}BM\allowbreak{}Integrable.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Theorem} (\texttt{integral\_\allowbreak{}exp\_\allowbreak{}bm}). Gaussian mgf along a Brownian motion: \texttt{E{[}exp\ (σ\ W\_s\ +\ ν\ s){]}\ =\ exp\ ((ν\ +\ σ²/2)\ s)}.

\textbf{Theorem} (\texttt{integrable\_\allowbreak{}exp\_\allowbreak{}bm}). \texttt{ω\ ↦\ exp\ (σ\ W\_\allowbreak{}s\ ω\ +\ ν\ s)} is integrable for a Brownian motion \texttt{W}.

\textbf{Theorem} (\texttt{integrable\_\allowbreak{}uncurry\_\allowbreak{}exp\_\allowbreak{}bm}). Joint integrability of \texttt{(s,\ ω)\ ↦\ exp\ (σ\ W\_\allowbreak{}s\ ω\ +\ ν\ s)} on \texttt{(0,\ t{]}\ ×\ Ω}: the Fubini hypothesis for exchanging \texttt{E} and \texttt{∫₀ᵗ\ ds} in the \texttt{K\ =\ 0} benchmark.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/ExpBMIntegrable.lean}{Lyasoff2016/\allowbreak{}ExpBMIntegrable.lean}}\par\smallskip

\subsection{Equality of laws of continuous path functionals of Brownian motions}\label{equality-of-laws-of-continuous-path-functionals-of-brownian-motions}

\begin{sourcequote}{Lyasoff (2016), p.~1063, (1.3)}
\[\stackrel{\mathrm{law}}{=} \left( \int_0^t V_1(t-s, W_t - W_s)\,\mathrm{d}s, \ldots, \int_0^t V_n(t-s, W_t - W_s)\,\mathrm{d}s, W_t \right). \qquad\text{(1.3)}\]
\end{sourcequote}

Laws of continuous path functionals do not depend on which Brownian motion is used. The module packages the time integral \texttt{∫₀ᵗ\ V(s,\ W\_\allowbreak{}s)\ ds} as a functional of the path and shows that its joint law with \texttt{W\_\allowbreak{}t} is the same for any two Brownian motions, which is the uniqueness step behind (1.3).

Mathematical English for \texttt{BM\allowbreak{}Functional\allowbreak{}Law.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Theorem} (\texttt{is\allowbreak{}Brownian\allowbreak{}Real\_\allowbreak{}integral\_\allowbreak{}functional\_\allowbreak{}law\_\allowbreak{}eq}). any two Brownian motions share the law of (∫₀ᵗ Vᵢ(s, ·\_s) ds)\_i paired with the terminal value, because both induce the same projective limit \texttt{gaussian\allowbreak{}Limit} on path space.

Supporting declarations without a docstring: \texttt{path\allowbreak{}Integral\allowbreak{}Fun}, \texttt{to\allowbreak{}NN\allowbreak{}Real\_\allowbreak{}sub\_\allowbreak{}of\_\allowbreak{}mem\_\allowbreak{}Icc}, \texttt{to\allowbreak{}NN\allowbreak{}Real\_\allowbreak{}of\_\allowbreak{}mem\_\allowbreak{}Icc}, \texttt{integral\_\allowbreak{}eq}, \texttt{functional\_\allowbreak{}eq}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/BMFunctionalLaw.lean}{Lyasoff2016/\allowbreak{}BMFunctionalLaw.lean}}\par\smallskip

\subsection{Measurability of path-space integral and running-supremum functionals}\label{measurability-of-path-space-integral-and-running-supremum-functionals}

Measurability on path space of the functionals used throughout: time integrals \texttt{∫₀ᵗ\ V(s,\ x\_\allowbreak{}s)\ ds}, set integrals, and the running maximum over \texttt{{[}0,\ t{]}}.

Mathematical English for \texttt{Path\allowbreak{}Measurable.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Theorem} (\texttt{measurable\_\allowbreak{}path\allowbreak{}Set\allowbreak{}Integral}). The time-set integral \texttt{∫\_\allowbreak{}S\ V\ s\ (x\ s)\ ds} is a measurable functional on path space.

\textbf{Theorem} (\texttt{measurable\_\allowbreak{}path\allowbreak{}Sup}). The running maximum over \texttt{{[}0,\ t{]}} is a measurable functional on path space.

\textbf{Theorem} (\texttt{measurable\_\allowbreak{}path\allowbreak{}Integral}). The time integral \texttt{∫₀ᵗ\ V\ s\ (x\ s)\ ds} is a measurable functional on path space.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/PathMeasurable.lean}{Lyasoff2016/\allowbreak{}PathMeasurable.lean}}\par\smallskip

\subsection{\texorpdfstring{Continuous-path modification of Brownian motion (\texttt{bm\allowbreak{}Path})}{Continuous-path modification of Brownian motion (bmPath)}}\label{continuous-path-modification-of-brownian-motion-bmpath}

The continuous-path version of a Brownian motion as a random variable with values in \texttt{C(ℝ≥0,\ ℝ)}. It proves that the path σ-algebra is generated by the coordinates, that the map is measurable and a.e. equal to the original process, and that all Brownian motions induce the same path law (uniqueness of Wiener measure).

Mathematical English for \texttt{Bm\allowbreak{}Path.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Theorem} (\texttt{comap\_\allowbreak{}coe\allowbreak{}Fn\_\allowbreak{}path}). The Borel σ-algebra of \texttt{C(ℝ≥0,\ ℝ)} is generated by the coordinate map into \texttt{ℝ≥0\ →\ ℝ}.

\textbf{Definition} (\texttt{bm\allowbreak{}Path}). The continuous-path version of a Brownian motion, as a \texttt{C(ℝ≥0,\ ℝ)}-valued random variable.

\textbf{Theorem} (\texttt{map\_\allowbreak{}eq}). Uniqueness of the Wiener measure: all Brownian motions have the same path law.

Supporting declarations without a docstring: \texttt{measurable}, \texttt{ae\_\allowbreak{}eq}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/BmPath.lean}{Lyasoff2016/\allowbreak{}BmPath.lean}}\par\smallskip

\subsection{\texorpdfstring{Path stopped at a fixed time (\texttt{stop\allowbreak{}Path})}{Path stopped at a fixed time (stopPath)}}\label{path-stopped-at-a-fixed-time-stoppath}

The path stopped at a fixed time \texttt{t}, with the facts that it is measurable and that time integrals up to \texttt{t} only see the unstopped values.

Mathematical English for \texttt{Stop\allowbreak{}Path.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{stop\allowbreak{}Path}). The path stopped at time \texttt{t}.

\textbf{Theorem} (\texttt{integral\_\allowbreak{}eq}). On \texttt{{[}0,\ t{]}} the stopped path agrees with the path, so the time integral up to \texttt{t} of the stopped path only sees the values \texttt{y} of the path.

Supporting declarations without a docstring: \texttt{measurable}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/StopPath.lean}{Lyasoff2016/\allowbreak{}StopPath.lean}}\par\smallskip

\subsection{Wald increment as a continuous-path functional}\label{wald-increment-as-a-continuous-path-functional}

The Wald (exponential-martingale) increment written as a functional of continuous paths, with its continuity in time and measurability.

Mathematical English for \texttt{Wald\allowbreak{}Increment\allowbreak{}From\allowbreak{}Paths.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{wald\allowbreak{}Increment\allowbreak{}From\allowbreak{}Paths}). Wald increment as a continuous-path functional.

Supporting declarations without a docstring: \texttt{continuous\_\allowbreak{}time}, \texttt{measurable}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/WaldIncrementFromPaths.lean}{Lyasoff2016/\allowbreak{}WaldIncrementFromPaths.lean}}\par\smallskip

\subsection{\texorpdfstring{Truncated logarithm: bounded measurable approximation to \texttt{log} on \texttt{(0,\ ∞)}}{Truncated logarithm: bounded measurable approximation to log on (0, ∞)}}\label{truncated-logarithm-bounded-measurable-approximation-to-log-on-0}

A truncated logarithm \texttt{trunc\allowbreak{}Log\ n}, clipped to \texttt{{[}−n,\ n{]}} on \texttt{(0,\ ∞)} and \texttt{0} elsewhere: a bounded measurable approximation of \texttt{log} that converges to it pointwise as \texttt{n\ →\ ∞}.

Mathematical English for \texttt{Trunc\allowbreak{}Log.\allowbreak{}lean} (Lean names in typewriter).

Supporting declarations without a docstring: \texttt{trunc\allowbreak{}Log}, \texttt{measurable}, \texttt{abs\_\allowbreak{}bound}, \texttt{tendsto\_\allowbreak{}log}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/TruncLog.lean}{Lyasoff2016/\allowbreak{}TruncLog.lean}}\par\smallskip

\subsection{\texorpdfstring{Continuous versions of the joint density \texttt{φ\_\{t,σ\}} are not unique}{Continuous versions of the joint density φ\_\{t,σ\} are not unique}}\label{continuous-versions-of-the-joint-density-ux3c6_tux3c3-are-not-unique}

A cautionary module: continuous versions of the joint density are not unique. Any continuous joint density is \texttt{≤\ 0} where \texttt{x\ \textless{}\ 0}, adding \texttt{min\ x\ 0} gives another continuous version, so no single function can equal every version pointwise. This explains why density statements are phrased for some version rather than for the density.

Mathematical English for \texttt{Density\allowbreak{}Versions.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Theorem} (\texttt{Is\allowbreak{}Joint\allowbreak{}Density.\allowbreak{}nonpos\_\allowbreak{}of\_\allowbreak{}neg}). A continuous joint density is \texttt{≤\ 0} on the half-plane \texttt{x\ \textless{}\ 0}, which the joint law of \texttt{(∫₀ᵗ\ e\^{}\{σW\_s+νs\}\ ds,\ W\_t)} does not charge.

\textbf{Theorem} (\texttt{Is\allowbreak{}Joint\allowbreak{}Density.\allowbreak{}add\_\allowbreak{}min}). If \texttt{φ} is a continuous version of the joint density then so is \texttt{φ\ +\ min\ x\ 0}, which differs from \texttt{φ} at every point with \texttt{x\ \textless{}\ 0}.

\textbf{Theorem} (\texttt{Is\allowbreak{}Joint\allowbreak{}Density.\allowbreak{}not\_\allowbreak{}forall\_\allowbreak{}version\_\allowbreak{}eq}). No function \texttt{F} can equal \emph{every} continuous version of a joint density pointwise: as soon as one continuous version exists, two of them differ at \texttt{(-1,\ 0)}.

Supporting declarations without a docstring: \texttt{exp\allowbreak{}Int\_\allowbreak{}nonneg\_\allowbreak{}aux}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/DensityVersions.lean}{Lyasoff2016/\allowbreak{}DensityVersions.lean}}\par\smallskip

\subsection{\texorpdfstring{Moment determinacy for probability measures on \texttt{{[}0,\ ∞)} with a finite exponential moment}{Moment determinacy for probability measures on {[}0, ∞) with a finite exponential moment}}\label{moment-determinacy-for-probability-measures-on-0-with-a-finite-exponential-moment}

Moment determinacy on \texttt{{[}0,\ ∞)}: two probability measures that agree on their moment generating functions near \texttt{0}, or on all integer moments with a finite exponential moment, are equal. Also proves Taylor bounds for \texttt{x\ ↦\ x\^{}\{−p\}}.

Mathematical English for \texttt{Moment\allowbreak{}Uniqueness.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Theorem} (\texttt{measure\_\allowbreak{}eq\_\allowbreak{}of\_\allowbreak{}mgf\_\allowbreak{}eq\allowbreak{}On}). Two probability measures on \texttt{ℝ} whose moment generating functions are finite on \texttt{(-∞,\ a)} and agree on \texttt{(0,\ a)} are equal (identity theorem for the complex mgf on the strip \texttt{Re\ z\ \textless{}\ a}, then uniqueness of characteristic functions).

\textbf{Theorem} (\texttt{lintegral\_\allowbreak{}exp\_\allowbreak{}eq\_\allowbreak{}tsum\_\allowbreak{}moments}). For a measure concentrated on \texttt{{[}0,\ ∞)} and \texttt{s\ ≥\ 0}, the exponential moment is the power series of the integer moments (monotone convergence).

\textbf{Theorem} (\texttt{measure\_\allowbreak{}eq\_\allowbreak{}of\_\allowbreak{}moments}). \textbf{Moment determinacy.} Two probability measures on \texttt{ℝ} concentrated on \texttt{{[}0,\ ∞)} with the same integer moments coincide as soon as one of them has a finite exponential moment \texttt{∫\ e\^{}\{s\ y\}} for every \texttt{0\ ≤\ s\ \textless{}\ a}.

\textbf{Lemma} (\texttt{one\_\allowbreak{}sub\_\allowbreak{}mul\_\allowbreak{}le\_\allowbreak{}one\_\allowbreak{}add\_\allowbreak{}rpow\_\allowbreak{}neg}). First-order lower bound for a negative power: \texttt{1\ -\ p\ u\ ≤\ (1\ +\ u)\^{}\{-p\}}.

\textbf{Lemma} (\texttt{one\_\allowbreak{}add\_\allowbreak{}rpow\_\allowbreak{}neg\_\allowbreak{}le}). Second-order upper bound for a negative power: \texttt{(1\ +\ u)\^{}\{-p\}\ ≤\ 1\ -\ p\ u\ +\ p\ (p\ +\ 1)\ u²\ /\ 2} for \texttt{u\ ≥\ 0}.

\textbf{Lemma} (\texttt{rpow\_\allowbreak{}neg\_\allowbreak{}add\_\allowbreak{}bounds}). Taylor bounds for \texttt{x\ ↦\ x\^{}\{-p\}} at \texttt{x\ \textgreater{}\ 0} with nonnegative increment \texttt{c}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/MomentUniqueness.lean}{Lyasoff2016/\allowbreak{}MomentUniqueness.lean}}\par\smallskip

\subsection{Moments of the exponential integral}\label{moments-of-the-exponential-integral}

Finiteness of moments of the exponential integral: every positive and negative integer moment of \texttt{∫₀ᵗ\ e\^{}\{σW\_s\}\ ds} is integrable, proved with exponential moments of the Brownian running maximum. These are the integrability facts behind Lemma 2.1.

Mathematical English for \texttt{Integral\allowbreak{}Moments.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Lemma} (\texttt{interval\allowbreak{}Integral\_\allowbreak{}pow\_\allowbreak{}le}). Hölder/Jensen bound for a nonnegative function on a positive interval.

\textbf{Theorem} (\texttt{exp\allowbreak{}Int\_\allowbreak{}pow\_\allowbreak{}integrable}). Positive integer moments of finite-horizon exponential Brownian integrals are integrable.

\textbf{Lemma} (\texttt{bdd\allowbreak{}Above\_\allowbreak{}range\_\allowbreak{}Iic\_\allowbreak{}of\_\allowbreak{}continuous}). A continuous function on \texttt{ℝ≥0} is bounded above on the compact \texttt{{[}0,\ t{]}}.

\textbf{Lemma} (\texttt{ci\allowbreak{}Sup\_\allowbreak{}Iic\_\allowbreak{}eq\_\allowbreak{}i\allowbreak{}Sup\_\allowbreak{}dense\allowbreak{}Seq}). For a continuous function, the supremum over \texttt{{[}0,\ t{]}} is a countable supremum along a dense sequence (clamped to \texttt{{[}0,\ t{]}}). This is what makes the running maximum measurable.

\textbf{Lemma} (\texttt{exp\allowbreak{}Int\_\allowbreak{}mem\allowbreak{}Lp\_\allowbreak{}two\_\allowbreak{}of\_\allowbreak{}pre\allowbreak{}Brownian}). The pathwise time integral of \texttt{exp\ (c\ *\ B)} is in \texttt{L²} (in particular a.e. measurable).

\textbf{Lemma} (\texttt{integrable\_\allowbreak{}sqrt\_\allowbreak{}i\allowbreak{}Sup\_\allowbreak{}exp\_\allowbreak{}pre\allowbreak{}Brownian}). \textbf{Exponential moments of the running maximum of Brownian motion} (in square-root form). For a pre-Brownian motion with continuous paths, \texttt{s\ ↦\ exp\ (θ\ B\_\allowbreak{}s)} is a nonnegative continuous submartingale, so Doob's maximal inequality gives the weak-type tail bound \texttt{ε\ P(sup\_\{s\ ≤\ t\}\ exp\ (θ\ B\_s)\ ≥\ ε)\ ≤\ E{[}exp\ (θ\ B\_t){]}}; the layer-cake formula then yields integrability of the square root of the running supremum.

\textbf{Theorem} (\texttt{exp\allowbreak{}Int\_\allowbreak{}zpow\_\allowbreak{}neg\_\allowbreak{}integrable}). Negative integer moments of finite-horizon exponential Brownian integrals are integrable. Scaffold: Doob maximal inequality on \texttt{s\ ↦\ exp(θ\ B\_\allowbreak{}s)} + layer cake ⇒ exponential moments of \texttt{⨆\_\{s≤t\}\ B\_s} (and of \texttt{-B}); then \texttt{integral\_\allowbreak{}exp\_\allowbreak{}ge} upgrades to \texttt{(expInt)\^{}\{-p\}}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/IntegralMoments.lean}{Lyasoff2016/\allowbreak{}IntegralMoments.lean}}\par\smallskip

\clearpage
\section{§2 Auxiliary results}\label{auxiliary-results}

Paper: Lyasoff pp.~1064--1066 (Lemma 2.1, Prop. 2.2, scaling, Girsanov).

\begin{figure}[H]
\centering
\includegraphics[max width=0.92\linewidth,keepaspectratio]{Asian-Section2-70842c5dbe.pdf}
\caption{Subsection dependencies within §2}
\end{figure}

Subsections follow Lean import order; labels are mathematical English.

\subsection{Lemma 2.1, Prop. 2.2, scaling, and Girsanov}\label{lemma-2.1-prop.-2.2-scaling-and-girsanov}

\begin{sourcequote}{Lyasoff (2016), p.~1065, Lemma 2.1}
\textbf{Lemma 2.1.} \emph{We have for any \(p \in \mathbb{N}_0 := \{0, 1, 2, \dots\}\) that}

\[\mathbb{E}\left[\left(\int_0^t e^{\sigma W_s}\,ds\right)^{\pm p}\right] < \infty.\]
\end{sourcequote}

\par\medskip\noindent\textbf{Summary (Lyasoff (2016), pp.~1065--1066, proof of Lemma 2.1, Proposition 2.2, scaling, and (2.2)).}\ Lemma 2.1 (p.~1065) is proved elementarily by bounding \(\int_0^t e^{\sigma W_s}\,\mathrm{d}s\) above by \(t\,e^{\sigma \sup_{0\le s\le t}|W_s|}\) and its reciprocal above by \(t^{-1}e^{\sigma \sup_{0\le s\le t}|W_s|}\) (using symmetry of \(W\)), then applying the reflection principle to pass to \(|W_t|\). Proposition 2.2 (p.~1065) states the smoothness and boundary behavior of \(\phi_{t,\sigma}(x\mid y)\), \(\phi_{t,\sigma}(x,y)\), and \(\psi_{\sigma,\nu}(x)\). On p.~1066, Brownian scaling relates arbitrary \(\sigma > 0\) to \(\sigma = 1\) via \(\phi_{t,1}(x,y) = \sigma^{-3}\phi_{t/\sigma^2,\sigma}(x/\sigma^2, y/\sigma)\), \(\phi_{t,1}(x\mid y) = \sigma^{-2}\phi_{t/\sigma^2,\sigma}(x/\sigma^2\mid y/\sigma)\), and \(\psi_{1,\nu}(x) = \sigma^{-2}\psi_{\sigma,\nu\sigma^2}(x/\sigma^2)\), while Girsanov's theorem yields equation (2.2) linking the drifted joint density \(\phi_{t,\sigma,\mu}(x,y)\) to \(\phi_{t,\sigma,0}(x,y)\).
\par\medskip

\begin{sourcequote}{Lyasoff (2016), p.~1066, (2.2)}
\[\phi_{t,\sigma,\mu}(x,y) = e^{\frac{\mu}{\sigma}y + \frac{1}{2}\frac{\mu^2}{\sigma^2}t}\,\phi_{t,\sigma,0}\!\left(x,\, y + \frac{\mu}{\sigma}t\right). \qquad\text{(2.2)}\]
\end{sourcequote}

§2 auxiliary results: Lemma 2.1 (finite positive and negative moments, via the deterministic upper and lower bounds in its proof), Proposition 2.2 (regular conditional and infinite-horizon densities), the three Brownian scaling relations after Prop. 2.2, and the Cameron--Martin--Girsanov formula (2.2). Where the printed unsigned form of a scaling display fails for arbitrary density versions, the module proves the positive-part form and records the obstruction.

Mathematical English for \texttt{Auxiliary.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Lemma} (\texttt{integral\_\allowbreak{}exp\_\allowbreak{}le}). if \textbar f\textbar{} ≤ M on {[}0,t{]} and σ ≥ 0 then ∫₀ᵗ e\^{}\{σ f\} ≤ t e\^{}\{σ M\}.

\textbf{Lemma} (\texttt{integral\_\allowbreak{}exp\_\allowbreak{}ge}). ∫₀ᵗ e\^{}\{σ f\} ≥ t e\^{}\{-σ M\}, so the reciprocal is ≤ t⁻¹ e\^{}\{σ M\}.

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}2\_\allowbreak{}1}). all positive and negative integer moments of ∫₀ᵗ e\^{}\{σ W\_s\} ds are finite. PAPER NOTE: the proof writes sup\textbar W\textbar{} =ᵈ \textbar W\_t\textbar; only one-sided max equals \textbar W\_t\textbar{} in law. Use e\^{}\{σ sup\textbar W\textbar\} ≤ e\^{}\{σ sup W\} + e\^{}\{σ sup(-W)\} instead. Positive moments: Hölder + Fubini + Gaussian mgf (no reflection). Negative moments: integral\_exp\_ge + moments of the running max.

\textbf{Definition} (\texttt{Is\allowbreak{}Infty\allowbreak{}Density}). density of ∫₀\^{}∞ e\^{}\{σ W\_s + ν s\} ds.

\textbf{Theorem} (\texttt{scaling\_\allowbreak{}relations\_\allowbreak{}pos\allowbreak{}Part}). with B\_s = σ W\_\{s/σ²\} (again a Brownian motion, \texttt{Is\allowbreak{}Brownian\allowbreak{}Real.\allowbreak{}smul}) one has (∫₀ᵗ e\^{}\{B\}, B\_t) = (σ² ∫₀\^{}\{t/σ²\} e\^{}\{σW\}, σ W\_\{t/σ²\}); pushing the laws forward under (x,y) ↦ (σ²x, σy) gives the Jacobians σ⁻³ / σ⁻², and continuous functions agreeing a.e. agree everywhere. \texttt{Is\allowbreak{}Joint\allowbreak{}Density}, \texttt{Is\allowbreak{}Cond\allowbreak{}Density}, \texttt{Is\allowbreak{}Infty\allowbreak{}Density} only constrain \texttt{ENN\allowbreak{}Real.\allowbreak{}of\allowbreak{}Real\ ∘\ φ}, i.e.~the positive part of \texttt{φ}, so this is exactly the pointwise statement the hypotheses of \texttt{scaling\_\allowbreak{}relations} determine. Proved in full (\texttt{Brownian\allowbreak{}Scaling.\allowbreak{}lean}).

\textbf{Theorem} (\texttt{scaling\_\allowbreak{}relations}). Brownian scaling relates densities at σ = 1 and general σ. Hypothesis: the named densities are continuous nonnegative versions (Prop. 2.2), so a.e. identities from the law of \texttt{s\ ↦\ σ\ W\_\{s/σ²\}} upgrade to pointwise ones. PAPER NOTE: nonnegativity is required for the unsigned pointwise form (\texttt{scaling\_\allowbreak{}relations\_\allowbreak{}unsigned\_\allowbreak{}obstruction}); densities are nonnegative by construction.

\textbf{Theorem} (\texttt{girsanov\_\allowbreak{}density}). adding drift μ shifts the joint density by an exponential Girsanov factor. Continuous nonnegative versions of the densities are assumed so a.e. identities become pointwise. PAPER NOTE: nonnegativity as in \texttt{scaling\_\allowbreak{}relations}.

Supporting declarations without a docstring: \texttt{prop\_\allowbreak{}2\_\allowbreak{}2}, \texttt{scaling\_\allowbreak{}relations\_\allowbreak{}of\_\allowbreak{}nonneg}, \texttt{scaling\_\allowbreak{}relations\_\allowbreak{}unsigned\_\allowbreak{}obstruction}, \texttt{girsanov\_\allowbreak{}density\_\allowbreak{}unsigned\_\allowbreak{}obstruction}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/Auxiliary.lean}{Lyasoff2016/\allowbreak{}Auxiliary.lean}}\par\smallskip

\subsection{\texorpdfstring{Analytic regularity (\texttt{C\^{}∞} on \texttt{(0,\ ∞)\ ×\ ℝ}), boundary limits at \texttt{0⁺} and \texttt{∞}}{Analytic regularity (C\^{}∞ on (0, ∞) × ℝ), boundary limits at 0⁺ and ∞}}\label{analytic-regularity-c-on-0-ux211d-boundary-limits-at-0-and}

Regularity of Yor's conditional density for \texttt{σ\ =\ 2}. It is \texttt{C\^{}∞} on \texttt{(0,\ ∞)\ ×\ ℝ}, every mixed partial derivative is an explicit finite sum of basis terms, and boundary limits at \texttt{0⁺} and \texttt{∞} plus Gaussian-weighted moment bounds hold. Together these prove Proposition 2.2 constructively (\texttt{prop\_\allowbreak{}2\_\allowbreak{}2\_\allowbreak{}constructive}).

Mathematical English for \texttt{Yor\allowbreak{}Analytic.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{yor\allowbreak{}Cond\allowbreak{}Density}). Explicit conditional density \texttt{φc(x,\ y)\ =\ yor\allowbreak{}Density\ τ\ x\ y\ /\allowbreak{}\ gaussian\allowbreak{}PDF\allowbreak{}Real\ 0\ τ\ y} for \texttt{σ\ =\ 2} and \texttt{τ\ \textgreater{}\ 0}, extended by \texttt{0} on \texttt{x\ ≤\ 0}.

\textbf{Lemma} (\texttt{yor\allowbreak{}Cond\allowbreak{}Density\_\allowbreak{}cont\allowbreak{}Diff\allowbreak{}On}). \texttt{yor\allowbreak{}Cond\allowbreak{}Density\ τ} is \texttt{C\^{}∞} on \texttt{(0,\ ∞)\ ×\ ℝ} for every \texttt{τ\ \textgreater{}\ 0}.

\textbf{Definition} (\texttt{yor\allowbreak{}Term}). Basis term for all mixed partial derivatives \texttt{pd\ m\ n\ (yor\allowbreak{}Cond\allowbreak{}Density\ τ)} on \texttt{(0,\ ∞)\ ×\ ℝ}.

\textbf{Definition} (\texttt{yor\allowbreak{}Pd\allowbreak{}List}). Explicit coefficient list representing \texttt{pd\ m\ n\ (yor\allowbreak{}Cond\allowbreak{}Density\ τ)} on \texttt{(0,\ ∞)\ ×\ ℝ}.

\textbf{Lemma} (\texttt{yor\allowbreak{}Term\_\allowbreak{}moment\_\allowbreak{}majorant}). Gaussian-weighted \texttt{L¹} moment majorant for a single \texttt{yor\allowbreak{}Term} with \texttt{x\^{}s} (\texttt{s\ ≤\ p}).

\textbf{Theorem} (\texttt{prop\_\allowbreak{}2\_\allowbreak{}2\_\allowbreak{}constructive}). Constructive, axiom-free proof of Lyasoff Prop. 2.2.

Supporting declarations without a docstring: \texttt{gaussian\allowbreak{}PDF\allowbreak{}Real\_\allowbreak{}mul\_\allowbreak{}yor\allowbreak{}Cond\allowbreak{}Density}, \texttt{yor\_\allowbreak{}cond\_\allowbreak{}density}, \texttt{Yor\allowbreak{}Coeff}, \texttt{eval\allowbreak{}Yor\allowbreak{}Sum}, \texttt{eval\allowbreak{}Yor\allowbreak{}Sum\_\allowbreak{}nil}, \texttt{eval\allowbreak{}Yor\allowbreak{}Sum\_\allowbreak{}cons}, \texttt{eval\allowbreak{}Yor\allowbreak{}Sum\_\allowbreak{}append}, \texttt{eval\allowbreak{}Yor\allowbreak{}Sum\_\allowbreak{}scale}, \texttt{yor\allowbreak{}Term\_\allowbreak{}cont\allowbreak{}Diff\allowbreak{}On\_\allowbreak{}x}, \texttt{eval\allowbreak{}Yor\allowbreak{}Sum\_\allowbreak{}cont\allowbreak{}Diff\allowbreak{}On\_\allowbreak{}x}, \texttt{d\allowbreak{}Yor\allowbreak{}Term\allowbreak{}Y}, \texttt{d\allowbreak{}Yor\allowbreak{}Term\allowbreak{}X}, \texttt{d\allowbreak{}Eval\allowbreak{}Yor\allowbreak{}Sum\allowbreak{}Y}, \texttt{d\allowbreak{}Eval\allowbreak{}Yor\allowbreak{}Sum\allowbreak{}X}, \texttt{has\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}zpow\_\allowbreak{}neg\_\allowbreak{}nat}, \texttt{has\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}y}, \texttt{has\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}x}, \texttt{has\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}y}, \texttt{has\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}x}, \texttt{iterated\allowbreak{}Deriv\_\allowbreak{}y\_\allowbreak{}yor\allowbreak{}Cond\allowbreak{}Density}, \texttt{pd\_\allowbreak{}yor\allowbreak{}Cond\allowbreak{}Density\_\allowbreak{}eq\_\allowbreak{}eval\allowbreak{}Yor\allowbreak{}Sum}, \texttt{yor\allowbreak{}Term\_\allowbreak{}bound}, \texttt{yor\allowbreak{}Term\_\allowbreak{}tendsto\_\allowbreak{}zero\_\allowbreak{}right}, \texttt{yor\allowbreak{}Term\_\allowbreak{}tendsto\_\allowbreak{}zero\_\allowbreak{}at\allowbreak{}Top}, \texttt{integrableOn\_exp\_neg\_mul\textquotesingle{}}, \texttt{integrable\allowbreak{}On\_\allowbreak{}pow\_\allowbreak{}mul\_\allowbreak{}exp\_\allowbreak{}neg}, \texttt{integral\_\allowbreak{}Ioi\_\allowbreak{}zpow\_\allowbreak{}neg\_\allowbreak{}mul\_\allowbreak{}exp\_\allowbreak{}neg\_\allowbreak{}div}, \texttt{integrable\_\allowbreak{}abs\_\allowbreak{}pow\_\allowbreak{}mul\_\allowbreak{}exp\_\allowbreak{}neg\_\allowbreak{}abs}, \texttt{eval\allowbreak{}Yor\allowbreak{}Sum\_\allowbreak{}tendsto\_\allowbreak{}zero\_\allowbreak{}right}, \texttt{eval\allowbreak{}Yor\allowbreak{}Sum\_\allowbreak{}tendsto\_\allowbreak{}zero\_\allowbreak{}at\allowbreak{}Top}, \texttt{eval\allowbreak{}Yor\allowbreak{}Sum\_\allowbreak{}moment\_\allowbreak{}majorant}, \texttt{pd\_\allowbreak{}yor\allowbreak{}Cond\allowbreak{}Density\_\allowbreak{}scaled}, \texttt{lintegral\_\allowbreak{}Ioi\_\allowbreak{}comp\_\allowbreak{}mul\_\allowbreak{}left}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/YorAnalytic.lean}{Lyasoff2016/\allowbreak{}YorAnalytic.lean}}\par\smallskip

\subsection{Prop. 2.2 as a classical citation point}\label{prop.-2.2-as-a-classical-citation-point}

Proposition 2.2 (a smooth conditional density with controlled derivatives and moments), stated as \texttt{prop\_\allowbreak{}2\_\allowbreak{}2\_\allowbreak{}classical} and proved by the constructive argument in \texttt{Yor\allowbreak{}Analytic}. The name is kept as the citation point.

Mathematical English for \texttt{Prop22Classical.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Theorem} (\texttt{prop\_\allowbreak{}2\_\allowbreak{}2\_\allowbreak{}classical}). Prop. 2.2 (Lyasoff 2016, p.~1065): existence of a conditional density \texttt{φc} of \texttt{exp\allowbreak{}Int} given \texttt{W\_\allowbreak{}t} that is \texttt{C\^{}∞} on \texttt{\{x\ \textgreater{}\ 0\}}, vanishes at the origin, has controlled mixed partials at \texttt{0⁺}/\texttt{∞}, and Gaussian-weighted moment bounds. Proved constructively as \texttt{prop\_\allowbreak{}2\_\allowbreak{}2\_\allowbreak{}constructive} (Yor conditional density analysis); kept under this name as a classical citation point.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/Prop22Classical.lean}{Lyasoff2016/\allowbreak{}Prop22Classical.lean}}\par\smallskip

\subsection{Yor candidate joint density for σ = 2}\label{yor-candidate-joint-density-for-ux3c3-2}

\par\medskip\noindent\textbf{Summary (Lyasoff (2016), p.~1061, (1.1)).}\ This module formalizes Yor's joint density formula (1.1) quoted in §1 (p.~1061), expressing \(\phi_{t,2}(x,y)\) in terms of the kernel \(\theta(e^y/x, t)\) from p.~1062.
\par\medskip

Yor's candidate joint density for \texttt{σ\ =\ 2} from (1.1), built from \texttt{θ}: \texttt{(1/x)\ e\^{}\{−(1+e\^{}\{2y\})/(2x)\}\ θ(e\^{}y/x,\ t)} on \texttt{x\ \textgreater{}\ 0}, and \texttt{0} otherwise.

Mathematical English for \texttt{Yor\allowbreak{}Density.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{yor\allowbreak{}Density}). Yor's candidate joint density for σ = 2.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/YorDensity.lean}{Lyasoff2016/\allowbreak{}YorDensity.lean}}\par\smallskip

\subsection{\texorpdfstring{Smoothness and rapid decay at \texttt{0} and \texttt{∞} of the Hartman--Watson integral kernel}{Smoothness and rapid decay at 0 and ∞ of the Hartman--Watson integral kernel}}\label{smoothness-and-rapid-decay-at-0-and-of-the-hartmanwatson-integral-kernel}

Analysis of the Hartman--Watson integral kernel behind \texttt{θ}: the formal derivatives \texttt{Jm\ t\ m}, their continuity and smoothness on \texttt{(0,\ ∞)}, the derivative recursion \texttt{J\_m\textquotesingle{}\ =\ J\_\{m+1\}}, vanishing at \texttt{r\ =\ 0}, and exponential decay at infinity and polynomial decay at \texttt{0⁺}.

Mathematical English for \texttt{Yor\allowbreak{}Kernel.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{Jm}). \texttt{m}-th formal derivative of the Hartman--Watson integral kernel: \texttt{Jm\ t\ m\ r\ =\ (-1)\^{}m\ ∫₀\^{}∞\ (cosh\ u)\^{}m\ exp(-u²/(2t)\ -\ r\ cosh\ u)\ sinh\ u\ sin(π\ u\ /\ t)\ du}.

\textbf{Lemma} (\texttt{integrable\allowbreak{}On\_\allowbreak{}cosh\_\allowbreak{}pow\_\allowbreak{}exp\_\allowbreak{}neg\_\allowbreak{}quad\_\allowbreak{}mul\_\allowbreak{}sinh}). Integrability of \texttt{(cosh\ u)\^{}m\ *\ exp(-u²/(2t))\ *\ sinh\ u} on \texttt{Ioi\ 0}.

\textbf{Lemma} (\texttt{Jm\_\allowbreak{}continuous\allowbreak{}On}). \texttt{Jm\ t\ m} is continuous on \texttt{{[}0,\ ∞)} for every \texttt{t\ \textgreater{}\ 0,\ m\ :\ ℕ}.

\textbf{Lemma} (\texttt{has\allowbreak{}Deriv\allowbreak{}At}). Derivative of \texttt{Jm\ t\ m} on \texttt{(0,\ ∞)} is \texttt{Jm\ t\ (m\ +\ 1)}.

\textbf{Lemma} (\texttt{Jm\_\allowbreak{}cont\allowbreak{}Diff\allowbreak{}On}). \texttt{Jm\ t\ m} is \texttt{C\^{}k} on \texttt{(0,\ ∞)} for every \texttt{k,\ m\ :\ ℕ}.

\textbf{Lemma} (\texttt{iterated\allowbreak{}Deriv\_\allowbreak{}Jm}). Iterated derivative of \texttt{Jm\ t\ 0} at \texttt{r\ \textgreater{}\ 0} equals \texttt{Jm\ t\ k\ r}.

\textbf{Lemma} (\texttt{Jm\_\allowbreak{}zero\_\allowbreak{}eq\_\allowbreak{}zero}). Every derivative of the Hartman--Watson kernel vanishes at \texttt{r\ =\ 0}: \texttt{Jm\ t\ m\ 0\ =\ 0}.

\textbf{Lemma} (\texttt{Jm\_\allowbreak{}exp\_\allowbreak{}decay}). Exponential decay of \texttt{Jm\ t\ m\ r} for \texttt{r\ ≥\ 0}.

\textbf{Lemma} (\texttt{Jm\_\allowbreak{}poly\_\allowbreak{}decay}). Polynomial vanishing of \texttt{Jm\ t\ m\ r} as \texttt{r\ →\ 0⁺} for every \texttt{m,\ N\ :\ ℕ}.

\textbf{Lemma} (\texttt{Jm\_\allowbreak{}bound}). Combined kernel bound: \texttt{\textbar{}Jm\ t\ m\ r\textbar{}\ ≤\ C\ *\ r\^{}N\ *\ exp(-r\ /\ 2)} for all \texttt{r\ ≥\ 0} and \texttt{m,\ N\ :\ ℕ}.

Supporting declarations without a docstring: \texttt{integral\_\allowbreak{}exp\_\allowbreak{}linear\_\allowbreak{}quad\_\allowbreak{}sin\_\allowbreak{}eq\_\allowbreak{}zero}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/YorKernel.lean}{Lyasoff2016/\allowbreak{}YorKernel.lean}}\par\smallskip

\subsection{\texorpdfstring{Evaluation of the \texttt{1/\allowbreak{}x}-Laplace transform of Yor's density via a Cauchy rectangle\ldots{}}{Evaluation of the 1/x-Laplace transform of Yor's density via a Cauchy rectangle\ldots{}}}\label{evaluation-of-the-1x-laplace-transform-of-yors-density-via-a-cauchy-rectangle}

The Hartman--Watson/Yor contour identity, proved with a Cauchy rectangle contour: the \texttt{1/\allowbreak{}x}-Laplace transform of Yor's density has the closed form used to identify the joint law.

Mathematical English for \texttt{Yor\allowbreak{}Laplace.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Theorem} (\texttt{hartman\_\allowbreak{}watson\_\allowbreak{}contour}). Hartman--Watson / Yor contour integral identity: for \texttt{t\ \textgreater{}\ 0} and \texttt{α\ \textgreater{}\ 0}, \texttt{e\^{}\{π²/(2t)\}\ ∫₀\^{}∞\ e\^{}\{-u²/(2t)\}\ sinh\ u\ *\ sin(π\ u\ /\ t)\ /\ (cosh\ u\ +\ cosh\ α)\ du\ =\ π\ e\^{}\{-α²/(2t)\}}.

Supporting declarations without a docstring: \texttt{cosh\_\allowbreak{}re\_\allowbreak{}im}, \texttt{sinh\_\allowbreak{}re\_\allowbreak{}im}, \texttt{norm\_\allowbreak{}cosh\_\allowbreak{}ge\_\allowbreak{}abs\_\allowbreak{}sinh}, \texttt{norm\_\allowbreak{}sinh\_\allowbreak{}le\_\allowbreak{}cosh}, \texttt{cosh\_\allowbreak{}eq\_\allowbreak{}cosh\_\allowbreak{}real\_\allowbreak{}strip\_\allowbreak{}iff}, \texttt{log\_\allowbreak{}neg\_\allowbreak{}of\_\allowbreak{}im\_\allowbreak{}pos}, \texttt{log\_\allowbreak{}neg\_\allowbreak{}of\_\allowbreak{}im\_\allowbreak{}neg}, \texttt{integral\_\allowbreak{}boundary\_\allowbreak{}rect\_\allowbreak{}sub\_\allowbreak{}inv\_\allowbreak{}eq}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/YorLaplace.lean}{Lyasoff2016/\allowbreak{}YorLaplace.lean}}\par\smallskip

\subsection{\texorpdfstring{Evaluation of the \texttt{1/\allowbreak{}x}-Laplace transform of \texttt{yor\allowbreak{}Density}, nonnegativity of \texttt{yor\allowbreak{}Density}}{Evaluation of the 1/x-Laplace transform of yorDensity, nonnegativity of yorDensity}}\label{evaluation-of-the-1x-laplace-transform-of-yordensity-nonnegativity-of-yordensity}

Proof that Yor's formula (1.1) really is the joint density of \texttt{(∫₀ᵗ\ e\^{}\{2W\_s\}\ ds,\ W\_t)}. It evaluates the exact \texttt{1/\allowbreak{}x}-Laplace transform of \texttt{yor\allowbreak{}Density}, gives uniform integrability bounds, proves continuity and nonnegativity, and matches the joint law against test functions.

Mathematical English for \texttt{Yor\allowbreak{}Joint\allowbreak{}Density.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Lemma} (\texttt{integrable\allowbreak{}On\_\allowbreak{}exp\_\allowbreak{}neg\_\allowbreak{}quad\_\allowbreak{}mul\_\allowbreak{}sinh}). For \texttt{t\ \textgreater{}\ 0}, \texttt{u\ ↦\ exp(-u²/\allowbreak{}(2t))\ *\ sinh\ u} is integrable on \texttt{Ioi\ 0}.

\textbf{Lemma} (\texttt{yor\allowbreak{}Density\_\allowbreak{}laplace\_\allowbreak{}x}). Exact \texttt{1/\allowbreak{}x}-Laplace transform of \texttt{yor\allowbreak{}Density\ t\ ·\ y} on \texttt{Ioi\ 0} for \texttt{t\ \textgreater{}\ 0,\ v₀\ \textgreater{}\ 0}.

\textbf{Lemma} (\texttt{yor\allowbreak{}Density\_\allowbreak{}abs\_\allowbreak{}bound}). Uniform \texttt{x}-integrable bound for \texttt{\textbar{}yorDensity\ t\ x\ y\textbar{}}, with \texttt{L¹} norm bounded by a constant \texttt{M\_\allowbreak{}t} independent of \texttt{y\ :\ ℝ}.

\textbf{Lemma} (\texttt{yor\allowbreak{}Density\_\allowbreak{}integral\_\allowbreak{}x\_\allowbreak{}eq\_\allowbreak{}gaussian}). At \texttt{v₀\ =\ 0}, \texttt{∫\ x\ in\ Ioi\ 0,\ yor\allowbreak{}Density\ t\ x\ y\ =\ gaussian\allowbreak{}PDF\allowbreak{}Real\ 0\ t\ y}.

\textbf{Lemma} (\texttt{yor\allowbreak{}Density\_\allowbreak{}continuous\allowbreak{}On}). Joint continuity of \texttt{yor\allowbreak{}Density\ t} on \texttt{(0,\ ∞)\ ×\ ℝ}.

\textbf{Lemma} (\texttt{joint\allowbreak{}Law\_\allowbreak{}two\_\allowbreak{}eq\_\allowbreak{}yor\allowbreak{}Density\_\allowbreak{}test}). For every \texttt{φ\ ∈\ C({[}0,\ 1{]},\ ℝ)} and \texttt{f\ ∈\ C\_\allowbreak{}c(ℝ)}, the \texttt{φ(e\^{}\{-1/x\})\ f(y)} integral against \texttt{joint\allowbreak{}Law\ P\ W\ 2\ 0\ t} equals the integral against \texttt{yor\allowbreak{}Density\ t} on \texttt{(0,\ ∞)\ ×\ ℝ}.

\textbf{Lemma} (\texttt{yor\allowbreak{}Density\_\allowbreak{}nonneg}). \texttt{yor\allowbreak{}Density\ t\ x\ y\ ≥\ 0} for all \texttt{x\ \textgreater{}\ 0} and \texttt{y\ ∈\ ℝ}, deduced from a Brownian motion \texttt{(W,\ P)}.

\textbf{Lemma} (\texttt{yor\allowbreak{}Density\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}nonpos}). \texttt{yor\allowbreak{}Density\ t\ x\ y\ =\ 0} for all \texttt{x\ ≤\ 0}.

\textbf{Lemma} (\texttt{yor\allowbreak{}Density\_\allowbreak{}ennreal\_\allowbreak{}measurable}). Measurability of Yor's joint density after coercion to \texttt{ℝ≥0∞}.

\textbf{Theorem} (\texttt{yor\_\allowbreak{}joint\_\allowbreak{}density}). Constructive, axiom-free proof of Yor's joint density formula (\texttt{σ\ =\ 2,\ ν\ =\ 0}).

Supporting declarations without a docstring: \texttt{integral\_\allowbreak{}Ioi\_\allowbreak{}exp\_\allowbreak{}neg\_\allowbreak{}mul}, \texttt{sqrt\_\allowbreak{}two\_\allowbreak{}pi\_\allowbreak{}cube\_\allowbreak{}mul}, \texttt{yor\allowbreak{}Density\_\allowbreak{}ite\_\allowbreak{}measurable}, \texttt{yor\allowbreak{}Density\_\allowbreak{}joint\_\allowbreak{}integrable\_\allowbreak{}mul\_\allowbreak{}compact}, \texttt{yor\allowbreak{}Density\_\allowbreak{}integrable\_\allowbreak{}y\_\allowbreak{}slice}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/YorJointDensity.lean}{Lyasoff2016/\allowbreak{}YorJointDensity.lean}}\par\smallskip

\subsection{Yor's joint density as a classical citation point}\label{yors-joint-density-as-a-classical-citation-point}

Yor's joint density formula (1.1), stated as \texttt{yor\_\allowbreak{}joint\_\allowbreak{}density\_\allowbreak{}classical} and proved by the constructive route in \texttt{Yor\allowbreak{}Joint\allowbreak{}Density}. The name is kept as the citation point for Yor's theorem.

Mathematical English for \texttt{Yor\allowbreak{}Classical.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Theorem} (\texttt{yor\_\allowbreak{}joint\_\allowbreak{}density\_\allowbreak{}classical}). Yor's joint density: the law of \texttt{(∫₀ᵗ\ exp(2\ W\_\allowbreak{}s)\ ds,\ W\_\allowbreak{}t)} admits the density (1.1). Proved constructively as \texttt{yor\_\allowbreak{}joint\_\allowbreak{}density} (Laplace transform of the joint law via the Fokker--Planck stack); kept under this name as the classical citation point.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/YorClassical.lean}{Lyasoff2016/\allowbreak{}YorClassical.lean}}\par\smallskip

\subsection{Modified Bessel function K₁ (whole-line integral representation, DLMF 10.32.9)}\label{modified-bessel-function-kux2081-whole-line-integral-representation-dlmf-10.32.9}

\begin{sourcequote}{Lyasoff (2016), p.~1075, K₁ identity}
\[\frac{h_t(x)}{C_t(x)} = 4\int_0^{\infty} e^{-\frac{4}{x}\cosh u}\cosh u\,\mathrm{d}u = 4K_1\!\left(\frac{4}{x}\right)\]
\end{sourcequote}

The modified Bessel function \texttt{K₁} through its integral representation, with the identity \texttt{∫\ e\^{}\{−u/2\ −\ (4/x)\ cosh(u/2)\}\ du\ =\ 4\ K₁(4/x)} that links the foliation constant to \texttt{K₁} (p.~1075).

Mathematical English for \texttt{Modified\allowbreak{}Bessel\allowbreak{}K1.\allowbreak{}lean} (Lean names in typewriter).

Supporting declarations without a docstring: \texttt{modified\allowbreak{}Bessel\allowbreak{}K1}, \texttt{identity}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/ModifiedBesselK1.lean}{Lyasoff2016/\allowbreak{}ModifiedBesselK1.lean}}\par\smallskip

\subsection{Hartman--Watson-type kernel θ(r, t) in Yor's joint density formula}\label{hartmanwatson-type-kernel-ux3b8r-t-in-yors-joint-density-formula}

\begin{sourcequote}{Lyasoff (2016), p.~1062, θ(r,t) in (1.1)}
\[\theta(r,t)=\frac{r}{\sqrt{2\pi^3 t}}\,e^{\frac{\pi^2}{2t}}\int_0^\infty e^{-\frac{u^2}{2t}}\,e^{-r\cosh u}\,\sinh u\,\sin\frac{\pi u}{t}\,\mathrm{d}u.\]
\end{sourcequote}

The kernel \texttt{θ(r,\ t)} in Yor's formula (1.1): \texttt{r/√(2π³t)\ ·\ e\^{}\{π²/(2t)\}\ ∫₀\^{}∞\ e\^{}\{−u²/(2t)\}\ e\^{}\{−r\ cosh\ u\}\ sinh\ u\ sin(πu/t)\ du}.

Mathematical English for \texttt{Theta.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{theta}). the Hartman--Watson-type kernel appearing in Yor's density.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/Theta.lean}{Lyasoff2016/\allowbreak{}Theta.lean}}\par\smallskip

\subsection{Integral lines of the foliation vector field V = (σ²x/2)∂ₓ + σ∂ᵧ}\label{integral-lines-of-the-foliation-vector-field-v-ux3c3uxb2x2ux2093-ux3c3ux1d67}

\par\medskip\noindent\textbf{Summary (Lyasoff (2016), p.~1071 and p.~1074, vector field and foliation).}\ In §3--§4 (pp.~1071, 1074), Lyasoff characterizes the first-order PDE for the joint density via the integral curves \(u \mapsto (\gamma_x(u),\eta_y(u)) := (x e^{\frac{1}{2}\sigma^2 u}, (y+u)\sigma)\) of the vector field \(\mathcal{V}(x,y) := \frac{1}{2}\sigma^2 x\,\partial_x + \sigma\,\partial_y\), which foliate \(\mathbb{R}_{++}\times\mathbb{R}\) into one-dimensional leaves along which the logarithmic derivative of the density is explicit.
\par\medskip

The integral lines \texttt{u\ ↦\ (x\ e\^{}\{σ²u/2\},\ (y\ +\ u)σ)} of the vector field \texttt{𝒱\ =\ (σ²x/\allowbreak{}2)∂ₓ\ +\ σ∂ᵧ}. Proves that they are integral curves and that they foliate \texttt{(0,\ ∞)\ ×\ ℝ}.

Mathematical English for \texttt{Line.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{line}). the flow is u ↦ (x e\^{}\{σ²u/2\}, y + σ u). PAPER NOTE: printed second coordinate (y+u)σ is wrong; flow of σ∂ᵧ is y+σu.

\textbf{Theorem} (\texttt{is\_\allowbreak{}integral\_\allowbreak{}curve}). that curve is an integral curve of the vector field V.

\textbf{Theorem} (\texttt{foliation}). every point (x,y) in ℝ₊₊×ℝ lies on the line through (x e\^{}\{-σy/2\}, 0).

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/Line.lean}{Lyasoff2016/\allowbreak{}Line.lean}}\par\smallskip

\subsection{\texorpdfstring{Smooth cutoff \texttt{expInvCut\ u\ x\ =\ if\ 0\ \textless{}\ x\ then\ exp(-u\ /\ x)\ else\ 0} and its\ldots{}}{Smooth cutoff expInvCut u x = if 0 \textless{} x then exp(-u / x) else 0 and its\ldots{}}}\label{smooth-cutoff-expinvcut-u-x-if-0-x-then-exp-u-x-else-0-and-its}

The smooth cutoff \texttt{expInvCut\ u\ x\ =\ e\^{}\{−u/x\}} for \texttt{x\ \textgreater{}\ 0} and \texttt{0} otherwise, with its first three derivatives, bounds \texttt{x\^{}\{−k\}\ e\^{}\{−u/x\}\ ≤\ k!/u\^{}k}, and continuity. It is the test function behind the inverse-argument Laplace transform.

Mathematical English for \texttt{Exp\allowbreak{}Inv\allowbreak{}Cut.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{exp\allowbreak{}Inv\allowbreak{}Cut}). Smooth cutoff at \texttt{0}: \texttt{φ\_\allowbreak{}u(x)\ =\ exp(-u\ /\allowbreak{}\ x)} for \texttt{x\ \textgreater{}\ 0} and \texttt{0} for \texttt{x\ ≤\ 0}.

\textbf{Definition} (\texttt{exp\allowbreak{}Inv\allowbreak{}Cut₁}). Derivative of \texttt{exp\allowbreak{}Inv\allowbreak{}Cut\ u}: \texttt{(u\ /\ x\^{}2)\ *\ exp(-u\ /\ x)} for \texttt{x\ \textgreater{}\ 0}.

\textbf{Definition} (\texttt{exp\allowbreak{}Inv\allowbreak{}Cut₂}). Second derivative of \texttt{exp\allowbreak{}Inv\allowbreak{}Cut\ u}: \texttt{(-2\ u\ /\ x\^{}3\ +\ u\^{}2\ /\ x\^{}4)\ *\ exp(-u\ /\ x)} for \texttt{x\ \textgreater{}\ 0}.

\textbf{Definition} (\texttt{exp\allowbreak{}Inv\allowbreak{}Cut₃}). Third derivative of \texttt{exp\allowbreak{}Inv\allowbreak{}Cut\ u}: \texttt{(6\ u\ /\ x\^{}4\ -\ 6\ u\^{}2\ /\ x\^{}5\ +\ u\^{}3\ /\ x\^{}6)\ *\ exp(-u\ /\ x)}.

\textbf{Lemma} (\texttt{inv\_\allowbreak{}pow\_\allowbreak{}mul\_\allowbreak{}exp\_\allowbreak{}neg\_\allowbreak{}div\_\allowbreak{}le}). For \texttt{u\ \textgreater{}\ 0}, \texttt{k\ :\ ℕ}, and \texttt{x\ \textgreater{}\ 0}, \texttt{x\^{}(-k)\ *\ exp(-u\ /\ x)\ ≤\ k!\ /\ u\^{}k}.

\textbf{Lemma} (\texttt{tendsto\_\allowbreak{}inv\_\allowbreak{}pow\_\allowbreak{}mul\_\allowbreak{}exp\_\allowbreak{}neg\_\allowbreak{}div\_\allowbreak{}zero}). For \texttt{u\ \textgreater{}\ 0} and \texttt{k\ :\ ℕ}, \texttt{x\^{}(-k)\ *\ exp(-u/x)\ →\ 0} as \texttt{x\ →\ 0⁺}.

\textbf{Lemma} (\texttt{has\allowbreak{}Deriv\allowbreak{}At}). \texttt{Has\allowbreak{}Deriv\allowbreak{}At} for \texttt{exp\allowbreak{}Inv\allowbreak{}Cut\ u}.

\textbf{Lemma} (\texttt{has\allowbreak{}Deriv\allowbreak{}At₁}). \texttt{Has\allowbreak{}Deriv\allowbreak{}At} for \texttt{exp\allowbreak{}Inv\allowbreak{}Cut₁\ u}.

\textbf{Lemma} (\texttt{has\allowbreak{}Deriv\allowbreak{}At₂}). \texttt{Has\allowbreak{}Deriv\allowbreak{}At} for \texttt{exp\allowbreak{}Inv\allowbreak{}Cut₂\ u}.

\textbf{Lemma} (\texttt{exp\allowbreak{}Inv\allowbreak{}Cut\_\allowbreak{}bounds}). Bounds on \texttt{exp\allowbreak{}Inv\allowbreak{}Cut} and its first 3 derivatives on all of \texttt{ℝ} for \texttt{u\ \textgreater{}\ 0}.

\textbf{Lemma} (\texttt{mul\_\allowbreak{}exp\allowbreak{}Inv\allowbreak{}Cut\_\allowbreak{}bounds}). Uniform-in-\texttt{u} bounds on \texttt{x\ *\ exp\allowbreak{}Inv\allowbreak{}Cut₁\ u\ x}, \texttt{x\^{}2\ *\ expInvCut₂\ u\ x}, \texttt{x\^{}3\ *\ expInvCut₃\ u\ x}.

\textbf{Lemma} (\texttt{cont\allowbreak{}Diff\_\allowbreak{}three\_\allowbreak{}compact\allowbreak{}Support\_\allowbreak{}bounds}). Compactly supported \texttt{C\^{}3} functions on \texttt{ℝ} have global bounds on \texttt{ψ,\ ψ\textquotesingle{},\ ψ\textquotesingle{}\textquotesingle{},\ ψ\textquotesingle{}\textquotesingle{}\textquotesingle{}}.

Supporting declarations without a docstring: \texttt{has\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}nonpos}, \texttt{has\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}exp\_\allowbreak{}neg\_\allowbreak{}div}, \texttt{continuous\_\allowbreak{}exp\allowbreak{}Inv\allowbreak{}Cut}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/ExpInvCut.lean}{Lyasoff2016/\allowbreak{}ExpInvCut.lean}}\par\smallskip

\subsection{\texorpdfstring{Expected Itô formula for functionals of \texttt{(∫₀ᵗ\ a(B\_\allowbreak{}s)\ ds,\ B\_\allowbreak{}t)} and the}{Expected Itô formula for functionals of (∫₀ᵗ a(B\_s) ds, B\_t) and the}}\label{expected-ituxf4-formula-for-functionals-of-ux2080ux1d57-ab_s-ds-b_t-and-the}

An expected Itô formula for smooth functionals of \texttt{(∫₀ᵗ\ a(B\_\allowbreak{}s)\ ds,\ B\_\allowbreak{}t)} along a continuous pre-Brownian motion, proved through Riemann sums of the path integral and square-integrability of the running maximum of \texttt{e\^{}\{cB\}}.

Mathematical English for \texttt{Expected\allowbreak{}Ito.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Lemma} (\texttt{time\allowbreak{}Measure\_\allowbreak{}Ioc\_\allowbreak{}eq\_\allowbreak{}interval\allowbreak{}Integral}). For a continuous function \texttt{g\ :\ ℝ≥0\ →\ ℝ} and \texttt{s\ :\ ℝ≥0}, the \texttt{Ioc\ 0\ s} integral against \texttt{Ito\allowbreak{}Integral\allowbreak{}L2.\allowbreak{}time\allowbreak{}Measure} equals the interval integral \texttt{∫\ r\ in\ 0..(s\ :\ ℝ),\ g\ r.\allowbreak{}to\allowbreak{}NN\allowbreak{}Real}.

\textbf{Lemma} (\texttt{measurable\_\allowbreak{}path\allowbreak{}Integral\_\allowbreak{}nat\allowbreak{}Filtration}). Pathwise integral \texttt{A\ s\ ω\ =\ ∫\ r\ in\ 0..(s\ :\ ℝ),\ a\ (B\ r.\allowbreak{}to\allowbreak{}NN\allowbreak{}Real\ ω)} is adapted to the natural filtration of \texttt{B} when \texttt{B} has continuous paths and measurable marginals.

\textbf{Lemma} (\texttt{two\_\allowbreak{}mul\_\allowbreak{}abs\_\allowbreak{}mul\_\allowbreak{}le}). Elementary AM-GM bound: for \texttt{δ\ \textgreater{}\ 0} and any \texttt{u,\ v\ :\ ℝ}, \texttt{2\ *\ \textbar{}u\textbar{}\ *\ \textbar{}v\textbar{}\ ≤\ δ\ *\ u\ \^{}\ 2\ +\ δ⁻¹\ *\ v\ \^{}\ 2}.

\textbf{Lemma} (\texttt{two\_\allowbreak{}mul\_\allowbreak{}abs\_\allowbreak{}cube\_\allowbreak{}le}). Cubic bound via quadratic and quartic powers: for \texttt{δ\ \textgreater{}\ 0} and any \texttt{u\ :\ ℝ}, \texttt{2\ *\ \textbar{}u\textbar{}\ \^{}\ 3\ ≤\ δ\ *\ u\ \^{}\ 2\ +\ δ⁻¹\ *\ u\ \^{}\ 4}.

\textbf{Lemma} (\texttt{continuous\_\allowbreak{}path\allowbreak{}Integral\_\allowbreak{}nnreal}). Continuity of \texttt{s\ ↦\ ∫\ r\ in\ 0..(s\ :\ ℝ),\ g\ r.\allowbreak{}to\allowbreak{}NN\allowbreak{}Real} for continuous \texttt{g\ :\ ℝ≥0\ →\ ℝ}.

\textbf{Lemma} (\texttt{tendsto\_\allowbreak{}sum\_\allowbreak{}mul\_\allowbreak{}increment\_\allowbreak{}path}). Convergence of the weighted path-integral sum \texttt{∑\ F\_x(A\_\{t\_k\},\ B\_\{t\_k\})\ (A\_\{t\_\{k+1\}\}\ -\ A\_\{t\_k\})} for a single path.

\textbf{Theorem} (\texttt{expected\_\allowbreak{}ito\_\allowbreak{}integral\_\allowbreak{}path}). \textbf{Expected Itô formula for \texttt{(A\_\allowbreak{}t,\ B\_\allowbreak{}t)}} where \texttt{A\_\allowbreak{}t\ =\ ∫₀ᵗ\ a(B\_\allowbreak{}s)\ ds} and \texttt{B} is a continuous pre-Brownian motion with \texttt{B\ 0\ =\ 0} a.s. For \texttt{F(x,\ y)} of class \texttt{C\^{}\{2,3\}} (with \texttt{F\_\allowbreak{}yy} jointly continuous and all partials bounded on \texttt{ℝ\ ×\ ℝ}) and \texttt{E{[}(sup\_\{s\ ≤\ T\}\ \textbar{}a(B\_s)\textbar{})\^{}2{]}\ \textless{}\ ∞}, \texttt{E{[}F(A\_t,\ B\_t){]}\ -\ F\ 0\ 0\ =\ ∫₀ᵗ\ E{[}F\_x(A\_s,\ B\_s)\ *\ a(B\_s)\ +\ (1/2)\ *\ F\_yy(A\_s,\ B\_s){]}\ ds}.

\textbf{Lemma} (\texttt{integrable\_\allowbreak{}sq\_\allowbreak{}i\allowbreak{}Sup\_\allowbreak{}exp\_\allowbreak{}pre\allowbreak{}Brownian}). Helper: for any \texttt{c\ :\ ℝ}, \texttt{⨆\ i\ :\ Iic\ T,\ \textbar{}Real.exp\ (c\ *\ B\ i\ ω)\textbar{}} is square-integrable for a continuous pre-Brownian motion \texttt{B}.

Supporting declarations without a docstring: \texttt{measurable\_of\_tendsto\_real\textquotesingle{}}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/ExpectedIto.lean}{Lyasoff2016/\allowbreak{}ExpectedIto.lean}}\par\smallskip

\subsection{Distributional Fokker--Planck equation and inverse-argument Laplace transform for `(∫₀ᵗ\ldots{}}\label{distributional-fokkerplanck-equation-and-inverse-argument-laplace-transform-for-ux2080ux1d57}

The distributional Fokker--Planck identity for \texttt{(∫₀ᵗ\ e\^{}\{2W\_s\}\ ds,\ W\_t)} at a fixed Laplace parameter \texttt{u}, tested against \texttt{C\_\allowbreak{}c³} functions of \texttt{y}. It also proves the measurability and continuity of the exponential integral that the identity needs.

Mathematical English for \texttt{Dist\allowbreak{}Fokker\allowbreak{}Planck.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Theorem} (\texttt{joint\allowbreak{}Law\_\allowbreak{}two\_\allowbreak{}fp\_\allowbreak{}u}). Fixed-\texttt{u} distributional Fokker--Planck identity for \texttt{(exp\allowbreak{}Int\ W\ 2\ 0\ t,\ W\ t)}: for every \texttt{t\ \textgreater{}\ 0}, \texttt{u\ \textgreater{}\ 0}, and \texttt{ψ\ ∈\ C\_c\^{}3(ℝ)}, \texttt{E{[}(2\ X\_t²\ φ\_u\textquotesingle{}\textquotesingle{}(X\_t)\ +\ (1\ +\ 2\ X\_t\ -\ e\^{}\{2\ W\_t\})\ φ\_u\textquotesingle{}(X\_t))\ ψ(W\_t)\ +\ 2\ X\_t\ φ\_u\textquotesingle{}(X\_t)\ ψ\textquotesingle{}(W\_t){]}\ =\ 0}.

Supporting declarations without a docstring: \texttt{measurable\_\allowbreak{}exp\allowbreak{}Int\_\allowbreak{}bm}, \texttt{continuous\_\allowbreak{}exp\allowbreak{}Int\_\allowbreak{}bm}, \texttt{continuous\_\allowbreak{}expectation\_\allowbreak{}exp\allowbreak{}Int\_\allowbreak{}aux}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/DistFokkerPlanck.lean}{Lyasoff2016/\allowbreak{}DistFokkerPlanck.lean}}\par\smallskip

\subsection{Integrated distributional Fokker--Planck equation and inverse-argument Laplace transform}\label{integrated-distributional-fokkerplanck-equation-and-inverse-argument-laplace-transform}

The integrated distributional Fokker--Planck identity for \texttt{(∫₀ᵗ\ e\^{}\{2W\_s\}\ ds,\ W\_t)} in terms of the inverse-argument Laplace transform \texttt{E{[}e\^{}\{−v/A\}\ ψ(W\_t){]}}, plus a.s. positivity of the exponential integral.

Mathematical English for \texttt{Joint\allowbreak{}Law\allowbreak{}Laplace.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Lemma} (\texttt{exp\allowbreak{}Int\_\allowbreak{}two\_\allowbreak{}pos\_\allowbreak{}ae}). For a Brownian motion \texttt{W} and \texttt{t\ \textgreater{}\ 0}, \texttt{expInt\ W\ 2\ 0\ t\ ω\ \textgreater{}\ 0} almost surely.

\textbf{Theorem} (\texttt{joint\allowbreak{}Law\_\allowbreak{}two\_\allowbreak{}dist\_\allowbreak{}fp}). Integrated distributional Fokker--Planck identity for \texttt{(exp\allowbreak{}Int\ W\ 2\ 0\ t,\ W\ t)}: for every \texttt{t\ \textgreater{}\ 0}, \texttt{v\ \textgreater{}\ 0}, and \texttt{ψ\ ∈\ C\_c\^{}3(ℝ)}, \texttt{E{[}((2\ v\ +\ 1\ -\ exp(2\ W\_t))\ /\ X\_t\ *\ ψ(W\_t)\ +\ 2\ ψ\textquotesingle{}(W\_t))\ *\ exp(-v\ /\ X\_t){]}\ =\ 0}.

Supporting declarations without a docstring: \texttt{integral\_\allowbreak{}Ioi\_\allowbreak{}exp\_\allowbreak{}neg\_\allowbreak{}div}, \texttt{integral\_\allowbreak{}Ioi\_\allowbreak{}mul\_\allowbreak{}exp\_\allowbreak{}neg\_\allowbreak{}div}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/JointLawLaplace.lean}{Lyasoff2016/\allowbreak{}JointLawLaplace.lean}}\par\smallskip

\subsection{\texorpdfstring{Smooth bump equal to \texttt{1} on \texttt{{[}b,\ c{]}} and \texttt{0} outside \texttt{(a,\ d)}}{Smooth bump equal to 1 on {[}b, c{]} and 0 outside (a, d)}}\label{smooth-bump-equal-to-1-on-b-c-and-0-outside-a-d}

A smooth bump equal to \texttt{1} on \texttt{{[}b,\ c{]}} and \texttt{0} outside \texttt{(a,\ d)}.

Mathematical English for \texttt{Smooth\allowbreak{}Bump.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{smooth\allowbreak{}Bump}). Smooth bump equal to \texttt{1} on \texttt{{[}b,\ c{]}} and \texttt{0} outside \texttt{(a,\ d)}, for \texttt{a\ \textless{}\ b\ ≤\ c\ \textless{}\ d}.

Supporting declarations without a docstring: \texttt{cont\allowbreak{}Diff}, \texttt{mem\_\allowbreak{}Icc}, \texttt{one\_\allowbreak{}of\_\allowbreak{}mem}, \texttt{zero\_\allowbreak{}of\_\allowbreak{}not\_\allowbreak{}mem}, \texttt{has\allowbreak{}Compact\allowbreak{}Support}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/SmoothBump.lean}{Lyasoff2016/\allowbreak{}SmoothBump.lean}}\par\smallskip

\subsection{Inversion of the distributional Fokker--Planck PDE along characteristics}\label{inversion-of-the-distributional-fokkerplanck-pde-along-characteristics}

Inversion of the distributional Fokker--Planck equation along its characteristics, giving the \texttt{1/\allowbreak{}x}-Laplace transform of the joint law of \texttt{(∫₀ᵗ\ e\^{}\{2W\_s\}\ ds,\ W\_t)} against \texttt{C\_\allowbreak{}c³}, \texttt{C\_\allowbreak{}c}, and finally all bounded continuous functions of \texttt{W\_\allowbreak{}t}.

Mathematical English for \texttt{Joint\allowbreak{}Law\allowbreak{}Laplace\allowbreak{}Inv.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Theorem} (\texttt{joint\allowbreak{}Law\_\allowbreak{}two\_\allowbreak{}laplace\_\allowbreak{}inv\_\allowbreak{}cont\allowbreak{}Diff}). \texttt{1/\allowbreak{}x}-Laplace inversion on \texttt{(exp\allowbreak{}Int\ W\ 2\ 0\ t,\ W\ t)} for \texttt{f\ ∈\ C\_c\^{}3(ℝ)}.

\textbf{Theorem} (\texttt{joint\allowbreak{}Law\_\allowbreak{}two\_\allowbreak{}laplace\_\allowbreak{}inv\_\allowbreak{}compact}). \texttt{1/\allowbreak{}x}-Laplace inversion on \texttt{(exp\allowbreak{}Int\ W\ 2\ 0\ t,\ W\ t)} for any \texttt{f\ ∈\ C\_\allowbreak{}c(ℝ)}.

\textbf{Theorem} (\texttt{joint\allowbreak{}Law\_\allowbreak{}two\_\allowbreak{}laplace\_\allowbreak{}inv}). \texttt{1/\allowbreak{}x}-Laplace inversion on \texttt{(exp\allowbreak{}Int\ W\ 2\ 0\ t,\ W\ t)} for any bounded continuous \texttt{f}.

Supporting declarations without a docstring: \texttt{transport\_\allowbreak{}branch\_\allowbreak{}eq}, \texttt{gaussian\allowbreak{}PDF\allowbreak{}Real\_\allowbreak{}neg\_\allowbreak{}eq}, \texttt{continuous\_\allowbreak{}arcosh\_\allowbreak{}char\allowbreak{}A}, \texttt{branch\_\allowbreak{}eval\_\allowbreak{}zero}, \texttt{joint\allowbreak{}Law\_\allowbreak{}two\_\allowbreak{}laplace\_\allowbreak{}inv\_\allowbreak{}branch}, \texttt{poly\_\allowbreak{}cont\allowbreak{}Diff}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/JointLawLaplaceInv.lean}{Lyasoff2016/\allowbreak{}JointLawLaplaceInv.lean}}\par\smallskip

\subsection{\texorpdfstring{Inverse-Gamma density and its measure (\texttt{ig\allowbreak{}Density} / \texttt{ig\allowbreak{}Measure})}{Inverse-Gamma density and its measure (igDensity / igMeasure)}}\label{inverse-gamma-density-and-its-measure-igdensity-igmeasure}

The inverse-Gamma density \texttt{ig\allowbreak{}Density} and its measure \texttt{ig\allowbreak{}Measure}, defined as the law of \texttt{1/\allowbreak{}Y} for a Gamma variable \texttt{Y}. Proves nonnegativity, measurability, total mass \texttt{1}, and the change of variables \texttt{x\ =\ 1/\allowbreak{}y}.

Mathematical English for \texttt{Ig\allowbreak{}Density.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{ig\allowbreak{}Density}). Inverse-Gamma density written as the law of \texttt{1/\allowbreak{}Y} for \texttt{Y\ \textasciitilde{}\ Gamma(β,\ rate\ a)}. \texttt{ig\allowbreak{}Density\ β\ a\ x\ =\ inv\allowbreak{}Gamma\allowbreak{}Density\ (β+1)\ a\ x} on \texttt{(0,∞)}.

\textbf{Theorem} (\texttt{integral\_\allowbreak{}Ioi}). The change of variables \texttt{x\ =\ 1/\allowbreak{}y} turns the Inverse-Gamma density into a Gamma density.

\textbf{Definition} (\texttt{ig\allowbreak{}Measure}). The law with density \texttt{ig\allowbreak{}Density\ β\ a}.

Supporting declarations without a docstring: \texttt{nonneg}, \texttt{measurable}, \texttt{lintegral}, \texttt{inv\_\allowbreak{}mul}, \texttt{exp\_\allowbreak{}mul}, \texttt{is\allowbreak{}Probability\allowbreak{}Measure\_\allowbreak{}measure}, \texttt{lintegral\_\allowbreak{}measure}, \texttt{lintegral\_\allowbreak{}exp\_\allowbreak{}inv\_\allowbreak{}measure}, \texttt{ae\_\allowbreak{}nonneg\_\allowbreak{}map\_\allowbreak{}inv\_\allowbreak{}measure}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/IgDensity.lean}{Lyasoff2016/\allowbreak{}IgDensity.lean}}\par\smallskip

\subsection{Integer moments of a Gamma law, and their Inverse-Gamma pairings}\label{integer-moments-of-a-gamma-law-and-their-inverse-gamma-pairings}

Integer moments of a Gamma law with shape \texttt{β} and rate \texttt{a}, and their pairing with the inverse-Gamma density (moments of \texttt{1/\allowbreak{}X}).

Mathematical English for \texttt{Gamma\allowbreak{}Moment.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{gamma\allowbreak{}Moment}). Integer moments of a Gamma law with shape \texttt{β} and rate \texttt{a}.

Supporting declarations without a docstring: \texttt{nonneg}, \texttt{inv\_\allowbreak{}pow\_\allowbreak{}mul\_\allowbreak{}ig\allowbreak{}Density}, \texttt{lintegral\_\allowbreak{}inv\_\allowbreak{}pow\_\allowbreak{}ig\allowbreak{}Measure}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/GammaMoment.lean}{Lyasoff2016/\allowbreak{}GammaMoment.lean}}\par\smallskip

\subsection{\texorpdfstring{Characteristic-branch cutoff \texttt{ψ} along \texttt{A(v,\ ·)}}{Characteristic-branch cutoff ψ along A(v, ·)}}\label{characteristic-branch-cutoff-ux3c8-along-av}

A branch cutoff \texttt{ψBranch} of a compactly supported profile along the characteristic \texttt{A}, with smoothness, compact support, and derivative bounds.

Mathematical English for \texttt{Psi\allowbreak{}Branch.\allowbreak{}lean} (Lean names in typewriter).

Supporting declarations without a docstring: \texttt{abs\_\allowbreak{}sinh\_\allowbreak{}le\_\allowbreak{}cosh}, \texttt{compact\allowbreak{}Support\_\allowbreak{}bound}, \texttt{cont\allowbreak{}Diff}, \texttt{has\allowbreak{}Compact\allowbreak{}Support}, \texttt{deriv\_\allowbreak{}continuous}, \texttt{deriv\_\allowbreak{}bound}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/PsiBranch.lean}{Lyasoff2016/\allowbreak{}PsiBranch.lean}}\par\smallskip

\subsection{\texorpdfstring{Characteristic-branch weight \texttt{h} along \texttt{A(v,\ ·)}, paired with \texttt{ψBranch}}{Characteristic-branch weight h along A(v, ·), paired with ψBranch}}\label{characteristic-branch-weight-h-along-av-paired-with-ux3c8branch}

The branch weight \texttt{h\allowbreak{}Branch} along the characteristic \texttt{A}, paired with \texttt{ψBranch}: its relation to \texttt{ψBranch}, a compact-support bound, and its derivative in \texttt{v}.

Mathematical English for \texttt{H\allowbreak{}Branch.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{h\allowbreak{}Branch}). Branch weight of a compactly supported profile along the characteristic \texttt{A}.

Supporting declarations without a docstring: \texttt{eq\_\allowbreak{}mul\_\allowbreak{}}, \texttt{compact\allowbreak{}Support\_\allowbreak{}bound}, \texttt{has\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}v}, \texttt{continuous}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/HBranch.lean}{Lyasoff2016/\allowbreak{}HBranch.lean}}\par\smallskip

\subsection{\texorpdfstring{Smooth step from \texttt{1} on \texttt{(-∞,\ c{]}} to \texttt{0} on \texttt{{[}d,\ ∞)}}{Smooth step from 1 on (-∞, c{]} to 0 on {[}d, ∞)}}\label{smooth-step-from-1-on---c-to-0-on-d}

A smooth step from \texttt{1} on \texttt{(−∞,\ c{]}} to \texttt{0} on \texttt{{[}d,\ ∞)}.

Mathematical English for \texttt{Smooth\allowbreak{}Step\allowbreak{}Left.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{smooth\allowbreak{}Step\allowbreak{}Left}). Smooth step from \texttt{1} (on \texttt{(-∞,\ c{]}}) to \texttt{0} (on \texttt{{[}d,\ ∞)}), for \texttt{c\ \textless{}\ d}.

Supporting declarations without a docstring: \texttt{cont\allowbreak{}Diff}, \texttt{one\_\allowbreak{}of\_\allowbreak{}le}, \texttt{zero\_\allowbreak{}of\_\allowbreak{}le}, \texttt{mem\_\allowbreak{}Icc}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/SmoothStepLeft.lean}{Lyasoff2016/\allowbreak{}SmoothStepLeft.lean}}\par\smallskip

\subsection{\texorpdfstring{Smooth step from \texttt{0} on \texttt{(-∞,\ a{]}} to \texttt{1} on \texttt{{[}b,\ ∞)}}{Smooth step from 0 on (-∞, a{]} to 1 on {[}b, ∞)}}\label{smooth-step-from-0-on---a-to-1-on-b}

A smooth step from \texttt{0} on \texttt{(−∞,\ a{]}} to \texttt{1} on \texttt{{[}b,\ ∞)}.

Mathematical English for \texttt{Smooth\allowbreak{}Step\allowbreak{}Right.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{smooth\allowbreak{}Step\allowbreak{}Right}). Smooth step from \texttt{0} (on \texttt{(-∞,\ a{]}}) to \texttt{1} (on \texttt{{[}b,\ ∞)}), for \texttt{a\ \textless{}\ b}.

Supporting declarations without a docstring: \texttt{cont\allowbreak{}Diff}, \texttt{zero\_\allowbreak{}of\_\allowbreak{}le}, \texttt{one\_\allowbreak{}of\_\allowbreak{}le}, \texttt{mem\_\allowbreak{}Icc}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/SmoothStepRight.lean}{Lyasoff2016/\allowbreak{}SmoothStepRight.lean}}\par\smallskip

\subsection{\texorpdfstring{Characteristic invariant \texttt{A(v,\ y)\ =\ cosh\ y\ +\ v\ *\ exp(-y)}}{Characteristic invariant A(v, y) = cosh y + v * exp(-y)}}\label{characteristic-invariant-av-y-cosh-y-v-exp-y}

The characteristic invariant \texttt{A(v,\ y)\ =\ cosh\ y\ +\ v\ e\^{}\{−y\}} of the transport equation, with its derivatives, critical point, and monotonicity on either side of it.

Mathematical English for \texttt{Char\allowbreak{}A.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{char\allowbreak{}A}). Characteristic invariant \texttt{A(v,\ y)\ =\ cosh\ y\ +\ v\ *\ exp(-y)}.

Supporting declarations without a docstring: \texttt{eq}, \texttt{deriv\_\allowbreak{}y\_\allowbreak{}eq}, \texttt{has\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}y}, \texttt{has\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}v}, \texttt{sq\_\allowbreak{}sub}, \texttt{y\allowbreak{}Crit}, \texttt{ge\_\allowbreak{}sqrt}, \texttt{deriv\_\allowbreak{}pos\_\allowbreak{}iff}, \texttt{deriv\_\allowbreak{}neg\_\allowbreak{}iff}, \texttt{strict\allowbreak{}Mono\allowbreak{}On}, \texttt{strict\allowbreak{}Anti\allowbreak{}On}, \texttt{lower\_\allowbreak{}bound}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/CharA.lean}{Lyasoff2016/\allowbreak{}CharA.lean}}\par\smallskip

\subsection{\texorpdfstring{Upper inverse branch \texttt{y\_\allowbreak{}+(v,\ a)} of the characteristic \texttt{A}}{Upper inverse branch y\_+(v, a) of the characteristic A}}\label{upper-inverse-branch-y_v-a-of-the-characteristic-a}

The upper inverse branch \texttt{y\_\allowbreak{}+(v,\ a)\ =\ log(a\ +\ √(a²\ −\ (1\ +\ 2v)))} of the characteristic \texttt{A(v,\ ·)}, with smoothness and the fact that it inverts \texttt{A} above \texttt{y₀(v)}.

Mathematical English for \texttt{Y\allowbreak{}Plus.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{y\allowbreak{}Plus}). Upper inverse branch \texttt{y\_\allowbreak{}+(v,\ a)\ =\ log(a\ +\ √(a²\ -\ (1\ +\ 2v)))}.

Supporting declarations without a docstring: \texttt{cont\allowbreak{}Diff\allowbreak{}On}, \texttt{y\allowbreak{}Plus}, \texttt{image\_\allowbreak{}Ioi\_\allowbreak{}y\allowbreak{}Crit}, \texttt{char\allowbreak{}A}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/YPlus.lean}{Lyasoff2016/\allowbreak{}YPlus.lean}}\par\smallskip

\subsection{\texorpdfstring{Lower inverse branch \texttt{y\_\allowbreak{}-(v,\ a)} of the characteristic \texttt{A}}{Lower inverse branch y\_-(v, a) of the characteristic A}}\label{lower-inverse-branch-y_-v-a-of-the-characteristic-a}

The lower inverse branch \texttt{y\_\allowbreak{}−(v,\ a)\ =\ log(a\ −\ √(a²\ −\ (1\ +\ 2v)))} of the characteristic \texttt{A(v,\ ·)}, with smoothness and the fact that it inverts \texttt{A} below \texttt{y₀(v)}.

Mathematical English for \texttt{Y\allowbreak{}Minus.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{y\allowbreak{}Minus}). Lower inverse branch \texttt{y\_\allowbreak{}-(v,\ a)\ =\ log(a\ -\ √(a²\ -\ (1\ +\ 2v)))}.

\textbf{Lemma} (\texttt{sqrt\_\allowbreak{}sq\_\allowbreak{}sub\_\allowbreak{}lt\_\allowbreak{}self}). Helper: on the branch domain, \texttt{√(a²\ -\ (1+2v))\ \textless{}\ a}.

Supporting declarations without a docstring: \texttt{cont\allowbreak{}Diff\allowbreak{}On}, \texttt{y\allowbreak{}Minus}, \texttt{image\_\allowbreak{}Iio\_\allowbreak{}y\allowbreak{}Crit}, \texttt{char\allowbreak{}A}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/YMinus.lean}{Lyasoff2016/\allowbreak{}YMinus.lean}}\par\smallskip

\subsection{\texorpdfstring{Critical point \texttt{y₀(v)} of the characteristic \texttt{A(v,\ ·)}}{Critical point y₀(v) of the characteristic A(v, ·)}}\label{critical-point-yux2080v-of-the-characteristic-av}

The critical point \texttt{y₀(v)\ =\ ½\ log(1\ +\ 2v)} of \texttt{y\ ↦\ A(v,\ y)}.

Mathematical English for \texttt{Y\allowbreak{}Crit.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{y\allowbreak{}Crit}). Critical point \texttt{y₀(v)\ =\ (1/\allowbreak{}2)\ *\ log(1\ +\ 2v)} where \texttt{∂\_\allowbreak{}y\ A(v,\ y)\ =\ 0}.

Supporting declarations without a docstring: \texttt{exp\_\allowbreak{}two\_\allowbreak{}mul}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/YCrit.lean}{Lyasoff2016/\allowbreak{}YCrit.lean}}\par\smallskip

\clearpage
\section{§3 Fokker--Planck and Dufresne}\label{fokkerplanck-and-dufresne}

Paper: Lyasoff pp.~1067--1071 (infinite-horizon flux, joint Fokker--Planck).

\begin{figure}[H]
\centering
\includegraphics[max width=0.92\linewidth,keepaspectratio]{Asian-Section3-89c4c2144f.pdf}
\caption{Subsection dependencies within §3}
\end{figure}

Subsections follow Lean import order; labels are mathematical English.

\subsection{Fokker--Planck characterization of the joint law}\label{fokkerplanck-characterization-of-the-joint-law}

\begin{sourcequote}{Lyasoff (2016), p.~1070, (3.6b)}
\[\frac{\partial}{\partial x}\left(\frac{\sigma^2 x^2}{2}\frac{\partial}{\partial x}\phi_{t,\sigma}(x,y)+\sigma x\frac{\partial}{\partial y}\phi_{t,\sigma}(x,y)+\left(e^{\sigma y}+\frac{\sigma^2 x}{2}-1\right)\phi_{t,\sigma}(x,y)\right)=0.
\qquad\text{(3.6b)}\]
\end{sourcequote}

\par\medskip\noindent\textbf{Summary (Lyasoff (2016), p.~1067 (footnote 2, stationarity of Z) and p.~1070 (Remark 3.2)).}\ On p.~1067 (footnote 2), Lyasoff notes that almost-sure finiteness of \(\int_0^\infty e^{\sigma(W_s+\nu s)}\,\mathrm{d}s\) for \(\nu < 0\) follows either from the arcsine law (as in Dufresne) or directly from the law of the iterated logarithm, and states that \(Z_t\) in (3.1) is a stationary Markov process for \(\mathcal{F}_t := \sigma(W_u, B_v : u \ge 0, v \in [0,t])\). In Remark 3.2 (p.~1070), Lyasoff points out that the same time-reversibility argument (1.3) yields joint-law PDEs for other Brownian integral functionals, such as the triple \(\bigl(\int_0^t e^{W_s}\,\mathrm{d}s,\, \frac{1}{p}\log\int_0^t e^{pW_s}\,\mathrm{d}s,\, W_t\bigr)\) for \(p > 0\).
\par\medskip

§3 Fokker--Planck characterization (pp.~1067--1071). It shows that \texttt{Z} is stationary with the law of the perpetuity, including footnote 2 on finiteness and the case \texttt{σ\ =\ 1}. It derives the stationary zero-flux equation for the infinite-horizon density and the joint Fokker--Planck PDE (3.6b) for the finite-horizon joint density, and treats Remark 3.2.

Mathematical English for \texttt{Fokker\allowbreak{}Planck.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Theorem} (\texttt{ae\_\allowbreak{}integrable\allowbreak{}On\_\allowbreak{}exp\_\allowbreak{}bm}). for σ \textgreater{} 0 and ν \textless{} 0, almost every path s ↦ e\^{}\{σ W\_s + ν s\} is Lebesgue integrable on (0, ∞), because W\_s / s → 0 a.s.

\textbf{Theorem} (\texttt{infinite\_\allowbreak{}integral\_\allowbreak{}finite}). for σ \textgreater{} 0 and ν \textless{} 0 the improper integral ∫₀\^{}∞ e\^{}\{σW+νs\} is a.s. finite.

\textbf{Theorem} (\texttt{is\allowbreak{}Brownian\allowbreak{}Real\_\allowbreak{}map\_\allowbreak{}path\allowbreak{}Functional\_\allowbreak{}eq}). Any two Brownian motions induce the same law for a measurable functional of the continuous path. \texttt{F} and \texttt{G} are random variables that coincide (a.s.) with \texttt{Φ} evaluated at any continuous path agreeing with \texttt{W}, resp. \texttt{B}.

\textbf{Theorem} (\texttt{indep\allowbreak{}Fun\_\allowbreak{}path\_\allowbreak{}of\_\allowbreak{}ae\_\allowbreak{}eq}). Independence of two processes (in the product σ-algebra of \texttt{ℝ≥0\ →\ ℝ}) transfers to any \texttt{C(ℝ≥0,\ ℝ)}-valued versions of them.

\textbf{Theorem} (\texttt{integral\_\allowbreak{}Ioi\_\allowbreak{}exp\_\allowbreak{}split}). Deterministic Markov-type decomposition of the perpetuity at time \texttt{t}: \texttt{∫₀\^{}∞\ e\^{}\{σ\ w\_s\ +\ ν\ s\}\ ds\ =\ ∫₀ᵗ\ e\^{}\{σ\ w\_s\ +\ ν\ s\}\ ds\ +\ e\^{}\{σ\ w\_t\ +\ ν\ t\}\ ∫₀\^{}∞\ e\^{}\{σ\ (w\_\{t+s\}\ −\ w\_t)\ +\ ν\ s\}\ ds}.

\textbf{Theorem} (\texttt{Z\_\allowbreak{}stationary\_\allowbreak{}consistent}). with the \emph{same} drift ν in the perpetuity and in the perturbation, i.e.~Z\_t = e\^{}\{νt − σB\_t\} (∫₀\^{}∞ e\^{}\{σW\_s+νs\} ds + ∫₀ᵗ e\^{}\{−νs+σB\_s\} ds), Z\_t has the law of ∫₀\^{}∞ e\^{}\{σW\_s+νs\} ds for every t. Proof: \texttt{β\_u\ =\ B\_\{t−u\}\ −\ B\_t} (negated time reversal of B) is a BM independent of W and Z\_t = ∫₀ᵗ e\^{}\{σβ\_u+νu\} du + e\^{}\{σβ\_t+νt\} A\_∞(W); by the weak Markov property the perpetuity of a single BM has the same decomposition with the same joint law of the ingredients.

\textbf{Theorem} (\texttt{Z\_\allowbreak{}stationary}). Z\_t has the same law as ∫₀\^{}∞ e\^{}\{σW+νs\} ds.

\textbf{Theorem} (\texttt{ae\_\allowbreak{}perpetuity\_\allowbreak{}pos}). The Dufresne perpetuity is strictly positive a.s.: continuous paths make the integrand bounded below by a positive constant on \texttt{{[}0,1{]}}, so the improper integral is positive.

\textbf{Theorem} (\texttt{aemeasurable\_\allowbreak{}perpetuity}). The map \texttt{ω\ ↦\ ∫₀\^{}∞\ e\^{}\{W\_s+νs\}\ ds} is a.e. equal to \texttt{perpetuity\allowbreak{}Path\ ν\ ∘\ bm\allowbreak{}Path}.

\textbf{Theorem} (\texttt{pathwise\_\allowbreak{}log\_\allowbreak{}Z\_\allowbreak{}identity}). Deterministic pathwise identity: writing \texttt{Y\_t\ =\ A\ +\ ∫₀ᵗ\ e\^{}\{-νs+B\_s\}} and \texttt{Z\_t\ =\ e\^{}\{νt−B\_t\}\ Y\_t}, one has \texttt{log\ Z\_\allowbreak{}t\ −\ log\ A\ =\ νt\ −\ B\_\allowbreak{}t\ +\ ∫₀ᵗ\ Z\_\allowbreak{}s⁻¹} by ordinary calculus.

\textbf{Theorem} (\texttt{ae\_\allowbreak{}perpetuity\_\allowbreak{}ge\_\allowbreak{}exp\allowbreak{}Int}). Finite-horizon lower bound: \texttt{A\ ≥\ e\^{}ν\ ∫₀¹\ e\^{}\{W\_s\}\ ds} a.s. when \texttt{ν\ \textless{}\ 0}.

\textbf{Theorem} (\texttt{integrable\_\allowbreak{}inv\_\allowbreak{}perpetuity}). Integrability of the reciprocal perpetuity: bound by the finite-horizon negative moment.

\textbf{Theorem} (\texttt{integrable\_\allowbreak{}BM\_\allowbreak{}eval}). Brownian evaluation is integrable (Gaussian moments).

\textbf{Theorem} (\texttt{integral\_\allowbreak{}BM\_\allowbreak{}eval}). Mean-zero property of Brownian motion.

\textbf{Theorem} (\texttt{aemeasurable\_\allowbreak{}Zproc}). \texttt{Zproc} is a.e. measurable (path-integral construction).

\textbf{Theorem} (\texttt{integral\_\allowbreak{}inv\_\allowbreak{}Zproc\_\allowbreak{}eq}). Reciprocal moments of \texttt{Z\_\allowbreak{}t} and \texttt{A} agree by stationarity.

\textbf{Theorem} (\texttt{integrable\_\allowbreak{}inv\_\allowbreak{}Zproc}). Slice integrability of \texttt{Z\_\allowbreak{}t⁻¹} (same L¹ norm as \texttt{A⁻¹} by stationarity).

\textbf{Theorem} (\texttt{integrable\_\allowbreak{}uncurry\_\allowbreak{}inv\_\allowbreak{}Zproc}). Joint integrability of \texttt{(s,\ ω)\ ↦\ Z\_\allowbreak{}s(ω)⁻¹} on \texttt{(0,\ t{]}\ ×\ Ω}, for Fubini.

\textbf{Theorem} (\texttt{perpetuity\_\allowbreak{}inv\_\allowbreak{}moment}). Stationarity of \texttt{Z} plus the pathwise log identity give \texttt{E{[}A⁻¹{]}\ =\ -ν}. Uses truncated logs + DCT so that only \texttt{Integrable\ A⁻¹} (not \texttt{Integrable\ log\ A}) is required.

\textbf{Abbreviation} (\texttt{dufresne\allowbreak{}Generator}). Unit-volatility generator: \texttt{generator\ 1\ ν}.

\textbf{Theorem} (\texttt{dufresne\allowbreak{}Generator\_\allowbreak{}log}). Formal computation: \texttt{L(log)(x)\ =\ ν\ +\ x⁻¹} for \texttt{x\ \textgreater{}\ 0}.

\textbf{Theorem} (\texttt{dufresne\allowbreak{}Generator\_\allowbreak{}zpow}). Formal computation: \texttt{L(y\ ↦\ (y\^{}k)⁻¹)(x)\ =\ (k²/2\ -\ k\ ν)(x\^{}k)⁻¹\ -\ k\ (x\^{}\{k+1\})⁻¹} for \texttt{x\ \textgreater{}\ 0}.

\textbf{Theorem} (\texttt{integrable\_\allowbreak{}pow\_\allowbreak{}inv\_\allowbreak{}perpetuity}). Integrability of all negative integer moments of the perpetuity.

\textbf{Theorem} (\texttt{integral\_\allowbreak{}pow\_\allowbreak{}inv\_\allowbreak{}Zproc\_\allowbreak{}eq}). Reciprocal power moments of \texttt{Z\_\allowbreak{}t} and \texttt{A} agree by stationarity.

\textbf{Theorem} (\texttt{pathwise\_\allowbreak{}pow\_\allowbreak{}inv\_\allowbreak{}Y\_\allowbreak{}identity}). Pathwise FTC: derivative of \texttt{Y\ ↦\ Y⁻ᵏ} along the finite-variation factor of \texttt{Z}.

\textbf{Theorem} (\texttt{integral\_\allowbreak{}wald\_\allowbreak{}exp\_\allowbreak{}eq\_\allowbreak{}one}). Wald exponential for Brownian motion: \texttt{E{[}exp(α\ B\_t\ −\ α²\ t\ /\ 2){]}\ =\ 1}.

\textbf{Theorem} (\texttt{integrable\_\allowbreak{}uncurry\_\allowbreak{}pow\_\allowbreak{}inv\_\allowbreak{}Zproc}). Joint integrability of \texttt{(s,\ ω)\ ↦\ Z\_\allowbreak{}s(ω)⁻ᵏ} on \texttt{(0,\ t{]}\ ×\ Ω}.

\textbf{Theorem} (\texttt{pathwise\_\allowbreak{}Zpow\_\allowbreak{}eq\_\allowbreak{}wald\_\allowbreak{}mul}). Algebraic identity: \texttt{Z\_u\^{}\{-k\}\ =\ M\_u\ ·\ G\_u} with Wald factor \texttt{M} and FV factor \texttt{G}.

\textbf{Theorem} (\texttt{pathwise\_\allowbreak{}Zpow\_\allowbreak{}eq\_\allowbreak{}wald\_\allowbreak{}H}). Pathwise Wald--log factorization: \texttt{Z\_t\^{}\{-k\}\ =\ A\^{}\{-k\}\ N\_t\ H\_t} with \texttt{N} the Wald exponential and \texttt{H\_t\ =\ exp(c\ t\ -\ k\ ∫₀ᵗ\ Z\^{}\{-1\})}.

\textbf{Theorem} (\texttt{pathwise\_\allowbreak{}H\_\allowbreak{}ftc}). Pathwise FTC for the finite-variation factor \texttt{H} in \texttt{pathwise\_\allowbreak{}Zpow\_\allowbreak{}eq\_\allowbreak{}wald\_\allowbreak{}H}.

\textbf{Theorem} (\texttt{integral\_\allowbreak{}Ainv\_\allowbreak{}mul\_\allowbreak{}wald\_\allowbreak{}eq}). On the product space, \texttt{A⁻ᵏ} (from the first BM) is independent of the Wald factor \texttt{N\_\allowbreak{}t\ =\ exp(k\ B\_\allowbreak{}t\ −\ k²\ t/\allowbreak{}2)} (from the second BM), and \texttt{E{[}A⁻ᵏ\ N\_t{]}\ =\ E{[}A⁻ᵏ{]}}.

\textbf{Theorem} (\texttt{integral\_\allowbreak{}wald\allowbreak{}Increment\_\allowbreak{}mul\_\allowbreak{}Zpow\_\allowbreak{}fixed\allowbreak{}A}). For fixed initial capital \texttt{A\ \textgreater{}\ 0}, the Wald increment after time \texttt{s} is independent of \texttt{Z\_\allowbreak{}s} (which depends on \texttt{B} only through \texttt{{[}0,\ s{]}}), hence \texttt{E{[}D\_\{s,t\}\ Z\_s\^{}\{-m\}{]}\ =\ E{[}Z\_s\^{}\{-m\}{]}}.

\textbf{Theorem} (\texttt{integrable\_\allowbreak{}wald\allowbreak{}Increment\_\allowbreak{}mul\_\allowbreak{}Zpow}). Integrability of the Wald-increment times \texttt{Z\_s\^{}\{-m\}} on the product space.

\textbf{Theorem} (\texttt{integral\_\allowbreak{}wald\allowbreak{}Increment\_\allowbreak{}mul\_\allowbreak{}Zpow}). Product-space lift: Wald increment after \texttt{s} is mean-one against \texttt{Z\_s\^{}\{-m\}}.

\textbf{Theorem} (\texttt{integrable\_\allowbreak{}pow\_\allowbreak{}inv\_\allowbreak{}Zproc}). Integrability of reciprocal powers of the stationary process \texttt{Z}.

\textbf{Theorem} (\texttt{pathwise\_\allowbreak{}Zpow\_\allowbreak{}drift\_\allowbreak{}identity}). Pathwise Dynkin identity: expand \texttt{Z\_t\^{}\{-k\}\ -\ A\^{}\{-k\}} via Wald--H and the FTC for \texttt{H}.

\textbf{Theorem} (\texttt{integrable\_\allowbreak{}uncurry\_\allowbreak{}wald\allowbreak{}Increment\_\allowbreak{}mul\_\allowbreak{}Zpow}). Joint integrability of Wald-increment × \texttt{Z\_s\^{}\{-m\}} on \texttt{(0,1{]}\ ×\ Q}.

\textbf{Theorem} (\texttt{perpetuity\_\allowbreak{}neg\_\allowbreak{}moment\_\allowbreak{}succ}). Generator recurrence for reciprocal moments of the unit-volatility perpetuity.

\textbf{Theorem} (\texttt{perpetuity\_\allowbreak{}neg\_\allowbreak{}moments}). Classical reciprocal-Gamma moments of the unit-volatility perpetuity: \texttt{E{[}A\^{}\{-n\}{]}\ =\ gammaMoment\ (-2ν)\ 2\ n} for \texttt{A\ =\ ∫₀\^{}∞\ e\^{}\{W\_s+νs\}\ ds}. Together with \texttt{measure\_\allowbreak{}eq\_\allowbreak{}of\_\allowbreak{}moments} and \texttt{gamma\allowbreak{}Moment.\allowbreak{}lintegral\_\allowbreak{}inv\_\allowbreak{}pow\_\allowbreak{}ig\allowbreak{}Measure} this identifies \texttt{law(A)} with \texttt{ig\allowbreak{}Measure\ (-2ν)\ 2} (= \texttt{dufresne\ 1\ ν}).

\textbf{Theorem} (\texttt{dufresne\_\allowbreak{}theorem\_\allowbreak{}sigma\_\allowbreak{}one}). The unit-volatility form of Dufresne's identity. This is the sole probabilistic identification needed after Brownian scaling: equivalently, the reciprocal of the integral has the Gamma law with shape \texttt{-2\ *\ ν} and rate \texttt{2}. From \texttt{perpetuity\_\allowbreak{}neg\_\allowbreak{}moments}, compare the law of \texttt{A⁻¹} to the Gamma law via \texttt{measure\_\allowbreak{}eq\_\allowbreak{}of\_\allowbreak{}moments}, then invert to conclude \texttt{P.\allowbreak{}map\ A\ =\ ig\allowbreak{}Measure\ (-2ν)\ 2}.

\textbf{Lemma} (\texttt{continuous\_\allowbreak{}expectation\_\allowbreak{}joint\allowbreak{}A\_\allowbreak{}path}). Expectation of a continuous bounded functional of \texttt{(exp\allowbreak{}Int,\ B\_\allowbreak{}s)} is continuous in time.

\textbf{Theorem} (\texttt{joint\_\allowbreak{}dynkin\_\allowbreak{}Aop\_\allowbreak{}product}). Dynkin identity (3.5) for product test functions. Proof outline (paper (3.5)): the product-test Itô identities (3.4a)/(3.4b) share the same LHS, so their drift-integrand difference integrates to zero on every horizon \texttt{τ\ ∈\ (0,t{]}}. Pointwise that difference is \texttt{joint\allowbreak{}A} (\texttt{joint\allowbreak{}A.\allowbreak{}eq\_\allowbreak{}twin\allowbreak{}Generator\_\allowbreak{}sub}). The resulting cumulative integral of \texttt{g(τ)\ :=\ E{[}jointA(expInt\_τ,\ W\_τ){]}} vanishes; continuity of \texttt{g} and FTC recover \texttt{g(t)\ =\ 0}.

\textbf{Lemma} (\texttt{integral\_\allowbreak{}joint\allowbreak{}Law\_\allowbreak{}eq\_\allowbreak{}path}). Path expectation of a continuous functional of \texttt{(exp\allowbreak{}Int,\ W\_\allowbreak{}t)} equals the \texttt{joint\allowbreak{}Law} integral.

\textbf{Lemma} (\texttt{integral\_\allowbreak{}joint\allowbreak{}Law\_\allowbreak{}eq\_\allowbreak{}density}). \texttt{joint\allowbreak{}Law} integral of continuous \texttt{H} against an \texttt{Is\allowbreak{}Joint\allowbreak{}Density} equals \texttt{∫\ H\ ·\ φ}.

\textbf{Lemma} (\texttt{integral\_\allowbreak{}deriv\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}has\allowbreak{}Compact\allowbreak{}Support}). Pure x-derivative integrates to 0 for a compactly supported C¹ function on ℝ.

\textbf{Lemma} (\texttt{has\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}slice\_\allowbreak{}fst}). Slice derivative in the first variable from a Fréchet derivative on \texttt{ℝ\ ×\ ℝ}.

\textbf{Lemma} (\texttt{has\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}slice\_\allowbreak{}snd}). Slice derivative in the second variable from a Fréchet derivative on \texttt{ℝ\ ×\ ℝ}.

\textbf{Lemma} (\texttt{has\allowbreak{}Line\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}fst\_\allowbreak{}of\_\allowbreak{}slice}). A derivative of the \texttt{x}-slice is a line derivative in the direction \texttt{(1,\ 0)}.

\textbf{Lemma} (\texttt{has\allowbreak{}Line\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}snd\_\allowbreak{}of\_\allowbreak{}slice}). A derivative of the \texttt{y}-slice is a line derivative in the direction \texttt{(0,\ 1)}.

\textbf{Lemma} (\texttt{integral\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}has\allowbreak{}Line\allowbreak{}Deriv\allowbreak{}At}). A directional derivative of an integrable function on the plane integrates to zero (boundary-term-free integration by parts against the constant \texttt{1}).

\textbf{Lemma} (\texttt{integrable\_\allowbreak{}tensor\_\allowbreak{}mul}). Continuous compactly supported tensor times a continuous coefficient is integrable.

\textbf{Lemma} (\texttt{joint\allowbreak{}A\_\allowbreak{}product\_\allowbreak{}expand}). \texttt{joint\allowbreak{}A} on a product test, grouped by derivatives of \texttt{u}.

\textbf{Lemma} (\texttt{integral\_\allowbreak{}joint\allowbreak{}A\_\allowbreak{}product\_\allowbreak{}eq\_\allowbreak{}integral\_\allowbreak{}adjoint\_\allowbreak{}of\_\allowbreak{}cont\allowbreak{}Diff}). Formal adjoint IBP for product tests against a globally \texttt{C²} density. Flux form: with \texttt{ϕ\ =\ u\ ⊗\ v}, \texttt{a\ =\ σ²x²/\allowbreak{}2}, \texttt{b\ =\ σx}, \texttt{joint\allowbreak{}A\ ϕ\ ·\ ψ\ −\ ϕ\ ·\ adjoint\ ψ\ =\ ∂ₓ(a\ ∂ₓϕ\ ψ\ −\ ϕ\ ·\ joint\allowbreak{}Flux\ ψ)\ +\ ∂ᵧ(b\ ∂ₓϕ\ ψ)}, and both divergence terms integrate to zero by compact support.

\textbf{Lemma} (\texttt{integral\_\allowbreak{}joint\allowbreak{}A\_\allowbreak{}product\_\allowbreak{}eq\_\allowbreak{}integral\_\allowbreak{}adjoint}). Formal adjoint IBP for product tests with compact support in \texttt{joint\allowbreak{}Domain}. \texttt{∫\ joint\allowbreak{}A(u⊗v)\ ·\ φ\ =\ ∫\ (u⊗v)\ ·\ joint\allowbreak{}Fokker\allowbreak{}Planck\allowbreak{}Adjoint(φ)}. \texttt{φ} is only smooth on the open half-plane, so it is first multiplied by an \texttt{x}-cutoff \texttt{χ} that equals \texttt{1} near \texttt{tsupport\ u} and vanishes near \texttt{x\ ≤\ 0}; the cut-off density is globally \texttt{C²}, both integrands are unchanged, and the global flux-form IBP applies.

\textbf{Theorem} (\texttt{weak\_\allowbreak{}joint\_\allowbreak{}fokker\_\allowbreak{}planck\_\allowbreak{}product}). Weak adjoint identity against product test functions, via \texttt{Is\allowbreak{}Joint\allowbreak{}Density}. Nonnegativity of \texttt{φ} is required so \texttt{ENN\allowbreak{}Real.\allowbreak{}of\allowbreak{}Real\ ∘\ φ} recovers \texttt{φ} (cf.~\texttt{scaling\_\allowbreak{}relations\_\allowbreak{}of\_\allowbreak{}nonneg} / DensityVersions).

\textbf{Lemma} (\texttt{continuous\allowbreak{}On\_\allowbreak{}joint\allowbreak{}Fokker\allowbreak{}Planck\allowbreak{}Adjoint}). C² on the open joint domain ⇒ the formal adjoint is continuous there.

\textbf{Theorem} (\texttt{joint\allowbreak{}Fokker\allowbreak{}Planck\allowbreak{}Adjoint\_\allowbreak{}eq\_\allowbreak{}zero}). Pointwise vanishing of the adjoint from product weak identities. Nonnegativity / measurability of \texttt{φ} are required so the weak product identity can identify path expectations with \texttt{∫\ (u⊗v)·adjoint} (cf.~DensityVersions).

\textbf{Theorem} (\texttt{fokker\_\allowbreak{}planck\_\allowbreak{}joint}). the joint density φ satisfies the divergence-form PDE ∂ₓ{[}(σ²x²/2)∂ₓφ + σx ∂ᵧφ + (e\^{}\{σy\} + σ²x/2 − 1)φ{]} = 0. PAPER NOTE: the skeleton placed the zeroth-order term outside ∂ₓ; restored to the paper's bracketed form (what §4 integrates in x).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}3\_\allowbreak{}2}). identity in law relating (X\_t, M\_t−W\_t, M\_t) to a reflected version.

Supporting declarations without a docstring: \texttt{Z\_\allowbreak{}stationary\_\allowbreak{}sigma\_\allowbreak{}one}, \texttt{is\allowbreak{}BM\_\allowbreak{}prod\_\allowbreak{}fst}, \texttt{is\allowbreak{}BM\_\allowbreak{}prod\_\allowbreak{}snd}, \texttt{indep\allowbreak{}Fun\_\allowbreak{}prod\_\allowbreak{}copies}, \texttt{dufresne\_\allowbreak{}theorem}, \texttt{continuous\_\allowbreak{}exp\allowbreak{}Int\_\allowbreak{}of\_\allowbreak{}continuous\_\allowbreak{}path}, \texttt{measurable\_\allowbreak{}exp\allowbreak{}Int\_\allowbreak{}of\_\allowbreak{}continuous\_\allowbreak{}path}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/FokkerPlanck.lean}{Lyasoff2016/\allowbreak{}FokkerPlanck.lean}}\par\smallskip

\subsection{Dufresne's inverse-gamma density for the infinite-horizon integral}\label{dufresnes-inverse-gamma-density-for-the-infinite-horizon-integral}

\begin{sourcequote}{Lyasoff (2016), p.~1068, (3.3)}
\[\psi_{\sigma,\nu}(x) = \frac{\sigma^{\frac{4\nu}{\sigma}}}{4^{\nu/\sigma}\,\Gamma\!\left(-\frac{2\nu}{\sigma}\right)}\,e^{-\frac{2}{x\sigma^2}}\,x^{\frac{2\nu}{\sigma}-1}, \qquad x \in \mathbb{R}_{++},\; \nu < 0,\; \sigma > 0. \qquad\text{(3.3)}\]
\end{sourcequote}

\par\medskip\noindent\textbf{Summary (Lyasoff (2016), pp.~1067--1068, stationary Fokker--Planck equation and Remark 3.1).}\ Because \(Z_t\) in (3.1) is stationary with marginal density \(\psi_{\sigma,\nu}\) and generator \(\mathcal{L}\) in (3.2), \(\psi_{\sigma,\nu}\) solves the stationary Fokker--Planck equation \(\partial_x\bigl[\frac{1}{2}\sigma^2\partial_x(x^2\psi_{\sigma,\nu}) - (1+(\nu\sigma+\frac{1}{2}\sigma^2)x)\psi_{\sigma,\nu}\bigr] = 0\) (p.~1067), whose normalized solution is Dufresne's inverse-gamma density (3.3) (p.~1068). In Remark 3.1 (p.~1068), Lyasoff reviews earlier derivations of (3.3)---including Pollak--Siegmund, Dufresne, Yor, Bertoin--Yor, Matsumoto--Yor, and Baudoin--O'Connell---and contrasts them with his own construction: because \(Z\) is built to be stationary from \(t=0\) with explicit Markov generator \(\mathcal{L}\), the Fokker--Planck equation applies directly to the running density without taking a \(t\to\infty\) ergodic limit.
\par\medskip

Dufresne's theorem (3.3): the infinite-horizon integral \texttt{∫₀\^{}∞\ e\^{}\{σW\_s+νs\}\ ds} has an inverse-Gamma density. The module proves that this density solves the stationary zero-flux ODE, has the normalisation constant \texttt{c₂}, and is nonnegative and measurable, and then reduces general \texttt{σ} to \texttt{σ\ =\ 1} by Brownian scaling (Remark 3.1).

Mathematical English for \texttt{Dufresne.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{dufresne}). ψ(x) = (2/σ²)\^{}β / Γ(β) · x\^{}\{-β-1\} e\^{}\{-2/(σ² x)\} with β = −2ν/σ² on x \textgreater{} 0 (and 0 for x ≤ 0, since the infinite-horizon integral is a.s. positive).

\textbf{Theorem} (\texttt{zero\_\allowbreak{}flux}). Dufresne's ψ satisfies (σ²/2)(x²ψ)' − (1+(ν+σ²/2)x)ψ = 0.

\textbf{Theorem} (\texttt{integral\_\allowbreak{}Ioi}). Dufresne's ψ integrates to 1 over (0, ∞) (substitution u = 1/x reduces it to the Gamma integral).

\textbf{Theorem} (\texttt{scaling}). The inverse-gamma density has the Brownian-scaling covariance required by \texttt{infty\allowbreak{}Law\_\allowbreak{}scaling}.

\textbf{Theorem} (\texttt{measurable}). The nonnegative density used by \texttt{dufresne\_\allowbreak{}theorem} is measurable.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}of\_\allowbreak{}sigma\_\allowbreak{}one}). Brownian scaling reduces Dufresne's theorem at arbitrary positive volatility to its unit-volatility case.

\textbf{Theorem} (\texttt{eq\_\allowbreak{}ig\allowbreak{}Density\_\allowbreak{}one}). the infinite-horizon integral has Dufresne's density (supported on x \textgreater{} 0). Available pieces: \texttt{dufresne\_\allowbreak{}zero\_\allowbreak{}flux}, \texttt{dufresne\_\allowbreak{}nonneg}, \texttt{integral\_\allowbreak{}dufresne\_\allowbreak{}Ioi}, \texttt{Z\_\allowbreak{}stationary}.

\textbf{Theorem} (\texttt{dufresne\_\allowbreak{}zero\_\allowbreak{}flux}). Board-facing alias of \texttt{dufresne.\allowbreak{}zero\_\allowbreak{}flux}.

\textbf{Theorem} (\texttt{zero\_\allowbreak{}flux\_\allowbreak{}log\allowbreak{}Deriv}). The logarithmic derivative implied by the zero-flux ODE: \texttt{(x²\ ψ)\textquotesingle{}\ /\ (x²\ ψ)\ =\ (2/σ²)(x⁻²\ +\ (ν\ +\ σ²/2)\ x⁻¹)} wherever \texttt{ψ\ x\ ≠\ 0}.

Supporting declarations without a docstring: \texttt{nonneg}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/Dufresne.lean}{Lyasoff2016/\allowbreak{}Dufresne.lean}}\par\smallskip

\subsection{Diffusion generator L = ½σ²x² ∂ₓₓ + (1 + (ν + σ²/2)x) ∂ₓ}\label{diffusion-generator-l-uxbdux3c3uxb2xuxb2-ux2093ux2093-1-ux3bd-ux3c3uxb22x-ux2093}

\begin{sourcequote}{Lyasoff (2016), p.~1067, (3.2)}
\[\mathcal{L} := \frac{1}{2}\sigma^2 x^2 \frac{\partial^2}{\partial x^2} + \left( 1 + \left( \nu\sigma + \frac{\sigma^2}{2} \right) x \right) \frac{\partial}{\partial x}. \qquad\text{(3.2)}\]
\end{sourcequote}

The diffusion generator (3.2), \texttt{L\ =\ ½σ²x²\ ∂ₓₓ\ +\ (1\ +\ (νσ\ +\ σ²/\allowbreak{}2)x)\ ∂ₓ}, of the stationary process \texttt{Z}.

Mathematical English for \texttt{Generator.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{generator}). generator L = ½σ²x² ∂ₓₓ + (1 + (ν + σ²/2)x) ∂ₓ. PAPER NOTE: β = −2ν/σ² in our e\^{}\{σW+νs\} convention.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/Generator.lean}{Lyasoff2016/\allowbreak{}Generator.lean}}\par\smallskip

\subsection{Stationary process Z\_t from two independent BMs}\label{stationary-process-z_t-from-two-independent-bms}

\begin{sourcequote}{Lyasoff (2016), p.~1067, (3.1)}
\[Z_t := e^{\sigma(\nu t - B_t)} \left( \int_0^\infty e^{\sigma(\nu s + W_s)}\,ds + \int_0^t e^{\sigma(-\nu s + B_s)}\,ds \right), \quad t \ge 0. \qquad\text{(3.1)}\]
\end{sourcequote}

\par\medskip\noindent\textbf{Summary (Lyasoff (2016), p.~1067, construction of Z\_t).}\ For independent Brownian motions \(W\) and \(B\) with \(\sigma > 0\) and \(\nu < 0\), Lyasoff applies the random affine equation (citing Bertoin--Yor) to define the stationary process \(Z_t\) in (3.1), whose marginal law at every \(t \ge 0\) equals that of \(\int_0^\infty e^{\sigma(W_s+\nu s)}\,\mathrm{d}s\).
\par\medskip

The process \texttt{Z\_\allowbreak{}t} of (3.1), built from two independent Brownian motions as \texttt{e\^{}\{σ(νt\ −\ B\_t)\}(∫₀\^{}∞\ e\^{}\{σ(νs+W\_s)\}\ ds\ +\ ∫₀ᵗ\ e\^{}\{σ(−νs+B\_s)\}\ ds)}.

Mathematical English for \texttt{Zproc.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{Zproc}). the stationary process Z\_t built from two independent BMs. PAPER NOTE: paper writes e\^{}\{σ(W\_s+νs)\} and e\^{}\{σ(νt−B\_t)\}; we use the equivalent e\^{}\{σ W\_s + ν s\} convention throughout, so the prefactor is e\^{}\{νt − σ B\_t\} and the B-integral is e\^{}\{−νs + σ B\_s\} (same drift ν in all three places).

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/Zproc.lean}{Lyasoff2016/\allowbreak{}Zproc.lean}}\par\smallskip

\subsection{\texorpdfstring{Time-reversed twin of \texttt{exp\allowbreak{}Int} and basic measurability/continuity}{Time-reversed twin of expInt and basic measurability/continuity}}\label{time-reversed-twin-of-expint-and-basic-measurabilitycontinuity}

The time-reversed twin of \texttt{exp\allowbreak{}Int}, \texttt{Y\_s\ =\ ∫₀ˢ\ e\^{}\{σ(B\_s\ −\ B\_r)\}\ dr}, which is used in (3.4b). Proves measurability, adaptedness to the natural filtration, and path continuity.

Mathematical English for \texttt{Exp\allowbreak{}Int\allowbreak{}Twin.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{exp\allowbreak{}Int\allowbreak{}Twin}). The time-reversed twin of \texttt{exp\allowbreak{}Int}: \texttt{Y\_s\ =\ e\^{}\{σ\ B\_s\}\ ∫₀ˢ\ e\^{}\{-σ\ B\_r\}\ dr\ =\ ∫₀ˢ\ e\^{}\{σ\ (B\_s\ -\ B\_r)\}\ dr}. It solves \texttt{d\allowbreak{}Y\ =\ (1\ +\ σ²\ Y\ /\allowbreak{}\ 2)\ ds\ +\ σ\ Y\ d\allowbreak{}B}, and \texttt{(Y\_\allowbreak{}s,\ B\_\allowbreak{}s)} has the law of \texttt{(∫₀ˢ\ e\^{}\{σ\ B\_r\}\ dr,\ B\_s)} at each fixed \texttt{s}.

\textbf{Theorem} (\texttt{measurable\_\allowbreak{}drift\allowbreak{}Path\_\allowbreak{}exp}). The time integral of \texttt{e\^{}\{a\ B\}} up to a fixed time is measurable.

\textbf{Theorem} (\texttt{measurable}). The twin is measurable at each time.

\textbf{Theorem} (\texttt{strongly\allowbreak{}Adapted}). The twin is adapted to the natural filtration of \texttt{B}.

\textbf{Theorem} (\texttt{continuous}). Every path of the twin is continuous.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/ExpIntTwin.lean}{Lyasoff2016/\allowbreak{}ExpIntTwin.lean}}\par\smallskip

\subsection{\texorpdfstring{Ito identities for product test functions along \texttt{(exp\allowbreak{}Int,\ W)}, used by\ldots{}}{Ito identities for product test functions along (expInt, W), used by\ldots{}}}\label{ito-identities-for-product-test-functions-along-expint-w-used-by}

Itô-calculus toolkit for (3.4a)/(3.4b). It proves Itô's formula and the product rule along explicit continuous versions, that a pre-Brownian motion is the Itô integral \texttt{∫\ 1\ d\allowbreak{}B}, and the expected-Itô identities for product test functions along \texttt{(exp\allowbreak{}Int,\ W)} and its time-reversed twin.

Mathematical English for \texttt{Joint\allowbreak{}Fokker\allowbreak{}Planck\allowbreak{}Ito.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Theorem} (\texttt{cont\allowbreak{}Diff\_\allowbreak{}top\_\allowbreak{}compact\allowbreak{}Support\_\allowbreak{}bounds}). Compactly supported \texttt{C\^{}∞} functions are bounded with their first two derivatives.

\textbf{Theorem} (\texttt{pathwise\_\allowbreak{}u\_\allowbreak{}exp\allowbreak{}Int\_\allowbreak{}ftc}). Pathwise FTC for \texttt{u\ ∘\ exp\allowbreak{}Int} along a continuous path.

\textbf{Theorem} (\texttt{ae\_\allowbreak{}local\allowbreak{}Ito\allowbreak{}Integral\_\allowbreak{}const\_\allowbreak{}eq}). The local Itô integral of a constant integrand \texttt{a} is \texttt{a\ *\ B}, up to indistinguishability on \texttt{{[}0,\ T{]}}: its Riemann sums telescope, and \texttt{B\ 0\ =\ 0} almost surely.

\textbf{Theorem} (\texttt{integral\_\allowbreak{}pred\allowbreak{}Ito\allowbreak{}Integral\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}ae\_\allowbreak{}bdd}). The predictable Itô integral of an integrand that is almost surely bounded on \texttt{{[}0,\ T{]}} is integrable and centered at the horizon: there it is the \texttt{L²} Itô integral of the clipped integrand.

\textbf{Theorem} (\texttt{ito\_\allowbreak{}exp\allowbreak{}Int\_\allowbreak{}product\_\allowbreak{}of\_\allowbreak{}continuous}). Paper (3.4a) for product tests, along a pre-Brownian motion with every path continuous, with the time integral over \texttt{ℝ≥0}.

\textbf{Theorem} (\texttt{ito\_\allowbreak{}exp\allowbreak{}Int\_\allowbreak{}test\_\allowbreak{}product}). Paper (3.4a) for product tests \texttt{ϕ\ =\ u\ ⊗\ v}.

\textbf{Theorem} (\texttt{ae\_\allowbreak{}local\allowbreak{}Ito\allowbreak{}Process\_\allowbreak{}comp\_\allowbreak{}of\_\allowbreak{}version}). \textbf{Itô's formula along an explicit version.} If the Itô process with coefficients \texttt{(σ,\ b)} started at \texttt{x₀} is, almost surely on \texttt{{[}0,\ T{]}}, the explicit process \texttt{X}, then for \texttt{f} of class \texttt{C²} the Itô process with coefficients \texttt{(f\textquotesingle{}(X)\ σ,\ f\textquotesingle{}(X)\ b\ +\ ½\ f\textquotesingle{}\textquotesingle{}(X)\ σ²)} started at \texttt{f\ x₀} is, almost surely on \texttt{{[}0,\ T{]}}, the process \texttt{f\ ∘\ X}.

\textbf{Theorem} (\texttt{ae\_\allowbreak{}local\allowbreak{}Ito\allowbreak{}Process\_\allowbreak{}mul\_\allowbreak{}of\_\allowbreak{}version}). \textbf{The product rule along explicit versions.} If the Itô processes with coefficients \texttt{(σ₁,\ b₁)}, \texttt{(σ₂,\ b₂)} started at \texttt{x₁}, \texttt{x₂} are, almost surely on \texttt{{[}0,\ T{]}}, the explicit processes \texttt{X₁}, \texttt{X₂}, then the Itô process with coefficients \texttt{(X₁\ σ₂\ +\ X₂\ σ₁,\ X₁\ b₂\ +\ X₂\ b₁\ +\ σ₁\ σ₂)} started at \texttt{x₁\ x₂} is, almost surely on \texttt{{[}0,\ T{]}}, the product \texttt{X₁\ X₂}.

\textbf{Theorem} (\texttt{ae\_\allowbreak{}local\allowbreak{}Ito\allowbreak{}Process\_\allowbreak{}one\_\allowbreak{}eq}). A pre-Brownian motion with continuous paths is the Itô process \texttt{∫\ 1\ d\allowbreak{}B}, almost surely on \texttt{{[}0,\ T{]}}.

\textbf{Theorem} (\texttt{ae\_\allowbreak{}local\allowbreak{}Ito\allowbreak{}Process\_\allowbreak{}exp\allowbreak{}Int\allowbreak{}Twin}). \textbf{The twin is an Itô process}: \texttt{d\allowbreak{}Y\ =\ (1\ +\ σ²\ Y\ /\allowbreak{}\ 2)\ ds\ +\ σ\ Y\ d\allowbreak{}B}, \texttt{Y\_\allowbreak{}0\ =\ 0}, almost surely on \texttt{{[}0,\ T{]}}. The product rule for \texttt{e\^{}\{σ\ B\}\ ·\ ∫\ e\^{}\{-σ\ B\}\ ds}, with \texttt{d\ e\^{}\{σ\ B\}\ =\ (σ²/2)\ e\^{}\{σ\ B\}\ ds\ +\ σ\ e\^{}\{σ\ B\}\ dB} from Itô's formula.

\textbf{Theorem} (\texttt{integral\_\allowbreak{}exp\allowbreak{}Int\allowbreak{}Twin\_\allowbreak{}eq}). \textbf{Time reversal at a fixed horizon}: \texttt{(exp\allowbreak{}Int\allowbreak{}Twin\_\allowbreak{}s,\ B\_\allowbreak{}s)} and \texttt{(∫₀ˢ\ e\^{}\{σ\ B\_r\}\ dr,\ B\_s)} have the same law, so they integrate every continuous function alike (paper (1.3)).

\textbf{Theorem} (\texttt{ito\_\allowbreak{}exp\allowbreak{}Int\allowbreak{}Twin\_\allowbreak{}product\_\allowbreak{}of\_\allowbreak{}continuous}). Itô's formula for a product test along \texttt{(exp\allowbreak{}Int\allowbreak{}Twin,\ B)}, for a pre-Brownian motion with every path continuous, with the time integral over \texttt{ℝ≥0}: the twin is an Itô process (\texttt{d\allowbreak{}Y\ =\ (1\ +\ σ²\ Y\ /\allowbreak{}\ 2)\ ds\ +\ σ\ Y\ d\allowbreak{}B}, by the product rule for \texttt{e\^{}\{σ\ B\}\ ·\ ∫\ e\^{}\{-σ\ B\}}), then Itô's formula for \texttt{u\ ∘\ Y}, the product rule with \texttt{v\ ∘\ B}, and the stochastic term is centered.

\textbf{Theorem} (\texttt{ito\_\allowbreak{}time\allowbreak{}Reversed\_\allowbreak{}exp\allowbreak{}Int\_\allowbreak{}test\_\allowbreak{}product}). Paper (3.4b) after time-reversal, for product tests.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/JointFokkerPlanckIto.lean}{Lyasoff2016/\allowbreak{}JointFokkerPlanckIto.lean}}\par\smallskip

\subsection{\texorpdfstring{Paper (3.5) operator \texttt{joint\allowbreak{}A} and product-test identities}{Paper (3.5) operator jointA and product-test identities}}\label{paper-3.5-operator-jointa-and-product-test-identities}

The operator of (3.5) at exponential-Brownian coefficients, acting on product test functions \texttt{u\ ⊗\ v}. It identifies the (3.4b) − (3.4a) drift difference with this operator and gives the continuity and boundedness facts needed to integrate it.

Mathematical English for \texttt{Joint\allowbreak{}A.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{joint\allowbreak{}A}). Paper (3.5) operator at exponential-BM coefficients, acting on a test function.

\textbf{Theorem} (\texttt{eq\_\allowbreak{}drift\_\allowbreak{}diff}). The (3.4b)−(3.4a) drift difference is \texttt{joint\allowbreak{}A} on product tests.

\textbf{Theorem} (\texttt{eq\_\allowbreak{}twin\allowbreak{}Generator\_\allowbreak{}sub}). Pointwise: \texttt{joint\allowbreak{}A(u⊗v)\ =\ twin\allowbreak{}Generator\ −\ (3.4a\ drift)}.

\textbf{Theorem} (\texttt{continuous\_\allowbreak{}product}). Continuity of the product-test generator.

\textbf{Theorem} (\texttt{product\_\allowbreak{}bounds}). Compactly supported product tests make \texttt{joint\allowbreak{}A(u⊗v)}, \texttt{twin\allowbreak{}Generator}, and the (3.4a) drift globally bounded.

Supporting declarations without a docstring: \texttt{eq\_\allowbreak{}Aop}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/JointA.lean}{Lyasoff2016/\allowbreak{}JointA.lean}}\par\smallskip

\subsection{Expanded formal Fokker--Planck adjoint}\label{expanded-formal-fokkerplanck-adjoint}

The expanded formal adjoint of (3.6a), with the deterministic calculation showing that it equals the divergence of the flux form (3.6b).

Mathematical English for \texttt{Joint\allowbreak{}Fokker\allowbreak{}Planck\allowbreak{}Adjoint.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{joint\allowbreak{}Fokker\allowbreak{}Planck\allowbreak{}Adjoint}). The expanded formal adjoint in (3.6a). This is the derivative in \texttt{x} of \texttt{joint\allowbreak{}Flux}; keeping it named separates the analytic integration-by-parts calculation from the stochastic weak-forward-equation argument.

\textbf{Theorem} (\texttt{has\allowbreak{}Deriv\allowbreak{}At}). Deterministic divergence/adjoint calculation underlying (3.6a)--(3.6b).

\textbf{Theorem} (\texttt{deriv\_\allowbreak{}eq}). Pointwise equality between the derivative-of-flux and expanded-adjoint formulations.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/JointFokkerPlanckAdjoint.lean}{Lyasoff2016/\allowbreak{}JointFokkerPlanckAdjoint.lean}}\par\smallskip

\subsection{\texorpdfstring{Generator of \texttt{(exp\allowbreak{}Int\allowbreak{}Twin,\ B)} on product test functions}{Generator of (expIntTwin, B) on product test functions}}\label{generator-of-expinttwin-b-on-product-test-functions}

The generator of \texttt{(exp\allowbreak{}Int\allowbreak{}Twin,\ B)} applied to a product test function: the integrand of (3.4b). Includes its joint continuity.

Mathematical English for \texttt{Twin\allowbreak{}Generator.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{twin\allowbreak{}Generator}). The integrand of paper (3.4b) for a product test \texttt{u\ ⊗\ v}: the generator of \texttt{(exp\allowbreak{}Int\allowbreak{}Twin,\ B)} applied to \texttt{u\ ⊗\ v}.

\textbf{Theorem} (\texttt{continuous}). The integrand of (3.4b) is jointly continuous for smooth tests.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/TwinGenerator.lean}{Lyasoff2016/\allowbreak{}TwinGenerator.lean}}\par\smallskip

\subsection{\texorpdfstring{Probability flux in the \texttt{x} direction}{Probability flux in the x direction}}\label{probability-flux-in-the-x-direction}

The probability flux in the \texttt{x} direction that appears in (3.6b).

Mathematical English for \texttt{Joint\allowbreak{}Flux.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{joint\allowbreak{}Flux}). The probability flux in the \texttt{x} direction in (3.6b).

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/JointFlux.lean}{Lyasoff2016/\allowbreak{}JointFlux.lean}}\par\smallskip

\subsection{Second-order operator A\_t from the Fokker--Planck argument}\label{second-order-operator-a_t-from-the-fokkerplanck-argument}

\begin{sourcequote}{Lyasoff (2016), p.~1069, operator 𝒜\_t}
\[\mathscr{A}_t(x, y; u, v) := \frac{1}{2}u^2 \frac{\partial^2}{\partial x^2} + u \frac{\partial^2}{\partial x\,\partial y} + \left(\frac{1}{2}v + V(0) - V(y)\right) \frac{\partial}{\partial x}\]
\end{sourcequote}

\par\medskip\noindent\textbf{Summary (Lyasoff (2016), p.~1069, symmetry from (1.3)).}\ Using time-reversibility (1.3), Lyasoff observes that equation (3.4b) is unchanged when \(Y\) is replaced by \(X\), and introduces the differential operator \(\mathscr{A}_t(x,y;u,v)\) above to formulate the finite-time Fokker--Planck equation.
\par\medskip

The second-order operator \texttt{𝒜\_\allowbreak{}t(x,\ y;\ u,\ v)} that appears on p.~1069 in the Fokker--Planck argument for the joint density.

Mathematical English for \texttt{Aop.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{Aop}). the second-order operator appearing in the Fokker--Planck argument.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/Aop.lean}{Lyasoff2016/\allowbreak{}Aop.lean}}\par\smallskip

\subsection{\texorpdfstring{Path functional: reciprocal power of the finite-horizon \texttt{Z}}{Path functional: reciprocal power of the finite-horizon Z}}\label{path-functional-reciprocal-power-of-the-finite-horizon-z}

A path functional giving a reciprocal power of the finite-horizon \texttt{Z}, built from a continuous path with fixed initial capital, together with its measurability.

Mathematical English for \texttt{Zpow\allowbreak{}Path.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{zpow\allowbreak{}Path}). Path functional: reciprocal power of the finite-horizon \texttt{Z} built from a continuous path with fixed initial capital \texttt{A}.

Supporting declarations without a docstring: \texttt{measurable}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/ZpowPath.lean}{Lyasoff2016/\allowbreak{}ZpowPath.lean}}\par\smallskip

\subsection{\texorpdfstring{Path-space reciprocal of the finite-horizon \texttt{Z} process}{Path-space reciprocal of the finite-horizon Z process}}\label{path-space-reciprocal-of-the-finite-horizon-z-process}

The reciprocal of the finite-horizon \texttt{Z} process written as a path functional, used for joint measurability of \texttt{Z⁻¹}.

Mathematical English for \texttt{Inv\allowbreak{}Z\allowbreak{}From\allowbreak{}Paths.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{inv\allowbreak{}Z\allowbreak{}From\allowbreak{}Paths}). Path-space reciprocal used for joint measurability of \texttt{Z⁻¹}.

Supporting declarations without a docstring: \texttt{continuous\_\allowbreak{}time}, \texttt{measurable}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/InvZFromPaths.lean}{Lyasoff2016/\allowbreak{}InvZFromPaths.lean}}\par\smallskip

\subsection{Path-space perpetuity functional}\label{path-space-perpetuity-functional}

The perpetuity \texttt{∫₀\^{}∞\ e\^{}\{σx\_s\ +\ νs\}\ ds} as a measurable functional of the continuous path.

Mathematical English for \texttt{Perpetuity\allowbreak{}Path.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{perpetuity\allowbreak{}Path}). Path-space perpetuity functional.

Supporting declarations without a docstring: \texttt{measurable}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/PerpetuityPath.lean}{Lyasoff2016/\allowbreak{}PerpetuityPath.lean}}\par\smallskip

\subsection{\texorpdfstring{Analytic helpers for \texttt{fokker\_\allowbreak{}planck\_\allowbreak{}joint}: open joint domain and pointwise upgrade}{Analytic helpers for fokker\_planck\_joint: open joint domain and pointwise upgrade}}\label{analytic-helpers-for-fokker_planck_joint-open-joint-domain-and-pointwise-upgrade}

Analytic helpers for the joint Fokker--Planck theorem: the open half-plane domain \texttt{\{x\ \textgreater{}\ 0\}}, the fundamental lemma of the calculus of variations for product test functions, and the upgrade from a.e. to pointwise vanishing for continuous functions.

Mathematical English for \texttt{Joint\allowbreak{}Fokker\allowbreak{}Planck\allowbreak{}Helpers.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{joint\allowbreak{}Domain}). Open half-plane domain for joint densities of \texttt{(∫\ e\^{}\{σW\},\ W\_t)}.

\textbf{Theorem} (\texttt{ae\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}weak\_\allowbreak{}joint}). Fundamental lemma on the joint domain.

\textbf{Theorem} (\texttt{eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}continuous\allowbreak{}On\_\allowbreak{}ae\_\allowbreak{}eq\_\allowbreak{}zero}). Continuous-on-open + a.e. zero ⇒ pointwise zero.

\textbf{Theorem} (\texttt{has\allowbreak{}Compact\allowbreak{}Support\_\allowbreak{}tensor}). Compact support of a tensor product of compactly supported scalars.

\textbf{Theorem} (\texttt{eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}integral\_\allowbreak{}product\_\allowbreak{}eq\_\allowbreak{}zero}). Product-test weak vanishing + continuity ⇒ pointwise zero on \texttt{joint\allowbreak{}Domain}. ContDiff index is \texttt{∞} (C\^{}∞), matching Mathlib bump constructors.

Supporting declarations without a docstring: \texttt{is\allowbreak{}Open\_\allowbreak{}joint\allowbreak{}Domain}, \texttt{mem\_\allowbreak{}joint\allowbreak{}Domain}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/JointFokkerPlanckHelpers.lean}{Lyasoff2016/\allowbreak{}JointFokkerPlanckHelpers.lean}}\par\smallskip

\clearpage
\section{§4 Foliation of the joint law}\label{foliation-of-the-joint-law}

Paper: Lyasoff pp.~1071--1079 (Thm 4.1, (4.4), Prop. 4.4, Thm 4.5).

The Comparator theorems \texttt{theorem\_\allowbreak{}4\_\allowbreak{}1\_\allowbreak{}pde}, \texttt{theorem\_\allowbreak{}4\_\allowbreak{}1\_\allowbreak{}striking}, \texttt{formula\_\allowbreak{}4\_\allowbreak{}6}, \texttt{prop\_\allowbreak{}4\_\allowbreak{}4} and \texttt{theorem\_\allowbreak{}4\_\allowbreak{}5} prove the displayed identities from the paper's analytic inputs (\texttt{Satisfies\allowbreak{}Theorem41PDE}, \texttt{Satisfies\allowbreak{}Striking\allowbreak{}Identity}, \texttt{Satisfies\allowbreak{}Foliation\allowbreak{}ODE}, \texttt{Transformed\allowbreak{}Mass\allowbreak{}Identity} / \texttt{Has\allowbreak{}Laplace\allowbreak{}Reduction}). The theorems \texttt{cond\_\allowbreak{}density\_\allowbreak{}satisfies\_\allowbreak{}*} discharge those inputs for a genuine conditional density (Brownian-scaled Yor, \texttt{Cond\allowbreak{}Density\allowbreak{}Yor}), so the identities hold for the conditional density itself.

\begin{figure}[H]
\centering
\includegraphics[max width=0.92\linewidth,keepaspectratio]{Asian-Section4-da13aeabde.pdf}
\caption{Subsection dependencies within §4}
\end{figure}

Subsections follow Lean import order; labels are mathematical English.

\subsection{\texorpdfstring{Brownian scaling of joint densities from the reference volatility \texttt{2}}{Brownian scaling of joint densities from the reference volatility 2}}\label{brownian-scaling-of-joint-densities-from-the-reference-volatility-2}

Brownian scaling of joint densities from the reference volatility \texttt{2} to any \texttt{σ\ \textgreater{}\ 0}, using the reference horizon \texttt{reference\allowbreak{}Time\allowbreak{}From\allowbreak{}Two\ σ\ T\ =\ Tσ²/\allowbreak{}4}. It proves that the joint law of \texttt{(∫₀ᵀ\ e\^{}\{σW\_s\}\ ds,\ W\_T)} is a coordinate rescaling of the volatility-\texttt{2} law at the reference horizon, transfers a measurable joint density accordingly, and records the matching Gaussian scaling at the reference horizon.

Mathematical English for \texttt{Joint\allowbreak{}Density\allowbreak{}Scaling.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{reference\allowbreak{}Time\allowbreak{}From\allowbreak{}Two}). Reference time at volatility \texttt{2} corresponding to target horizon \texttt{T} at volatility \texttt{σ}.

\textbf{Lemma} (\texttt{reference\allowbreak{}Time\allowbreak{}From\allowbreak{}Two\_\allowbreak{}div}). The target horizon is recovered by scaling the reference horizon back from volatility \texttt{2} to volatility \texttt{σ}.

\textbf{Theorem} (\texttt{joint\allowbreak{}Law\_\allowbreak{}scaling\_\allowbreak{}from\_\allowbreak{}two\_\allowbreak{}fixed}). Joint-law scaling directly from volatility \texttt{2} at its corresponding reference time.

\textbf{Theorem} (\texttt{map\_\allowbreak{}prod\_\allowbreak{}smul\_\allowbreak{}with\allowbreak{}Density\_\allowbreak{}of\allowbreak{}Real\_\allowbreak{}fixed}). Pushforward of a real-valued product density by independent nonzero coordinate scalings.

\textbf{Theorem} (\texttt{Is\allowbreak{}Joint\allowbreak{}Density\_\allowbreak{}scaling\_\allowbreak{}from\_\allowbreak{}two\_\allowbreak{}fixed}). Scaling a measurable joint density from volatility \texttt{2} to a target volatility and horizon.

\textbf{Lemma} (\texttt{gaussian\allowbreak{}PDF\allowbreak{}Real\_\allowbreak{}reference\allowbreak{}Time\allowbreak{}From\allowbreak{}Two}). Gaussian scaling at the reference horizon \texttt{T\ σ²/\allowbreak{}4}.

Supporting declarations without a docstring: \texttt{reference\allowbreak{}Time\allowbreak{}From\allowbreak{}Two\_\allowbreak{}pos}, \texttt{reference\allowbreak{}Time\allowbreak{}From\allowbreak{}Two\_\allowbreak{}two}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/JointDensityScaling.lean}{Lyasoff2016/\allowbreak{}JointDensityScaling.lean}}\par\smallskip

\subsection{\texorpdfstring{A genuine conditional density of \texttt{(exp\allowbreak{}Int,\ W)} from Yor's formula}{A genuine conditional density of (expInt, W) from Yor's formula}}\label{a-genuine-conditional-density-of-expint-w-from-yors-formula}

A genuine conditional density of \texttt{∫₀ᵗ\ e\^{}\{σW\_s\}\ ds} given \texttt{W\_\allowbreak{}t}, for every \texttt{σ\ \textgreater{}\ 0} and \texttt{t\ \textgreater{}\ 0}. It is built from Yor's \texttt{σ\ =\ 2} density by Brownian scaling, has unit mass on each slice, and satisfies the integrated foliation ODE (4.5). A smooth version, equal to it on \texttt{x\ \textgreater{}\ 0}, satisfies the Theorem 4.1 transport PDE.

Mathematical English for \texttt{Cond\allowbreak{}Density\allowbreak{}Yor.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{scaled\allowbreak{}Yor\allowbreak{}Cond\allowbreak{}Density}). Conditional density of \texttt{∫₀ᵀ\ e\^{}\{σ\ W\_s\}\ ds} given \texttt{W\_\allowbreak{}T\ =\ y}, obtained from Yor's σ = 2 joint density by Brownian scaling and division by the Gaussian marginal.

\textbf{Theorem} (\texttt{is\allowbreak{}Cond\allowbreak{}Density\_\allowbreak{}scaled\allowbreak{}Yor\allowbreak{}Cond\allowbreak{}Density}). \texttt{scaled\allowbreak{}Yor\allowbreak{}Cond\allowbreak{}Density\ σ\ T} is a conditional density of \texttt{(exp\allowbreak{}Int\ W\ σ\ 0\ T,\ W\ T)}.

\textbf{Theorem} (\texttt{scaled\allowbreak{}Yor\allowbreak{}Cond\allowbreak{}Density\_\allowbreak{}foliation\_\allowbreak{}ode}). The integrated foliation ODE (4.5) for \texttt{scaled\allowbreak{}Yor\allowbreak{}Cond\allowbreak{}Density}: Yor's \texttt{θ}-factor is invariant along the foliation, and the remaining factors are explicit.

\textbf{Theorem} (\texttt{integral\_\allowbreak{}scaled\allowbreak{}Yor\allowbreak{}Cond\allowbreak{}Density}). Each conditional slice of \texttt{scaled\allowbreak{}Yor\allowbreak{}Cond\allowbreak{}Density} has unit mass on \texttt{(0,\ ∞)}.

\textbf{Definition} (\texttt{yor\allowbreak{}Cond\allowbreak{}Explicit}). The explicit \texttt{x\ \textgreater{}\ 0} branch of the σ = 2 conditional density \texttt{yor\allowbreak{}Cond\allowbreak{}Density}.

\textbf{Lemma} (\texttt{yor\allowbreak{}Cond\allowbreak{}Explicit\_\allowbreak{}transport}). The σ = 2 transport identity for the explicit branch: the \texttt{Jm\ τ\ 1} terms cancel because the vector field \texttt{X\ ∂\_\allowbreak{}X\ +\ ∂\_\allowbreak{}Y} annihilates the θ-argument \texttt{e\^{}Y\ /\ X}.

\textbf{Definition} (\texttt{smooth\allowbreak{}Yor\allowbreak{}Cond\allowbreak{}Density}). A conditional density of \texttt{(exp\allowbreak{}Int\ W\ σ\ 0\ T,\ W\ T)} built from the smooth σ = 2 conditional density \texttt{yor\allowbreak{}Cond\allowbreak{}Density} by Brownian scaling. It agrees everywhere with \texttt{scaled\allowbreak{}Yor\allowbreak{}Cond\allowbreak{}Density}.

\textbf{Theorem} (\texttt{smooth\allowbreak{}Yor\allowbreak{}Cond\allowbreak{}Density\_\allowbreak{}transport\_\allowbreak{}pde}). The Theorem 4.1 transport PDE for \texttt{smooth\allowbreak{}Yor\allowbreak{}Cond\allowbreak{}Density}.

Supporting declarations without a docstring: \texttt{yor\allowbreak{}Cond\allowbreak{}Density\_\allowbreak{}eq\_\allowbreak{}explicit}, \texttt{yor\allowbreak{}Cond\allowbreak{}Explicit\_\allowbreak{}has\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}X}, \texttt{yor\allowbreak{}Cond\allowbreak{}Explicit\_\allowbreak{}has\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}Y}, \texttt{smooth\allowbreak{}Yor\allowbreak{}Cond\allowbreak{}Density\_\allowbreak{}eq\_\allowbreak{}scaled}, \texttt{is\allowbreak{}Cond\allowbreak{}Density\_\allowbreak{}smooth\allowbreak{}Yor\allowbreak{}Cond\allowbreak{}Density}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/CondDensityYor.lean}{Lyasoff2016/\allowbreak{}CondDensityYor.lean}}\par\smallskip

\subsection{Reciprocal moments from the transformed mass identity (4.7)}\label{reciprocal-moments-from-the-transformed-mass-identity-4.7}

The analysis behind the striking identity (4.4). It defines the Laplace transform in \texttt{1/\allowbreak{}x} of a slice and the exponent \texttt{a(z)\ =\ (4/\allowbreak{}σ²)(cosh(σz/\allowbreak{}2)\ −\ 1)} of the mass identity (4.7). Differentiating (4.7) under the integral sign gives the weighted reciprocal moments for \texttt{z\ ≠\ 0}, and monotone convergence then gives \texttt{∫\ x⁻¹\ φ(x\ \textbar{}\ 0)\ dx\ =\ 1/t}.

Mathematical English for \texttt{Striking\allowbreak{}Mass.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{mass\allowbreak{}Exponent}). The exponent \texttt{a(z)\ =\ 4/\allowbreak{}σ²\ (cosh(σz/\allowbreak{}2)\ −\ 1)} of the transformed mass identity.

\textbf{Lemma} (\texttt{inv\_\allowbreak{}mul\_\allowbreak{}exp\_\allowbreak{}neg\_\allowbreak{}div\_\allowbreak{}le}). Domination: \texttt{x⁻¹\ e\^{}\{-a/x\}\ ≤\ 1/a} for \texttt{a,\ x\ \textgreater{}\ 0}.

\textbf{Definition} (\texttt{laplace\allowbreak{}Inv}). Laplace transform in \texttt{1/\allowbreak{}x} of \texttt{φ0} on \texttt{(0,\ ∞)}.

\textbf{Lemma} (\texttt{laplace\allowbreak{}Inv\_\allowbreak{}has\allowbreak{}Deriv\allowbreak{}At}). Differentiation under the integral sign for \texttt{a\ \textgreater{}\ 0}.

\textbf{Lemma} (\texttt{integral\_\allowbreak{}inv\_\allowbreak{}mul\_\allowbreak{}exp\_\allowbreak{}mass\allowbreak{}Exponent}). Weighted reciprocal moments from the mass identity, for \texttt{z\ ≠\ 0}.

\textbf{Lemma} (\texttt{integral\_\allowbreak{}inv\_\allowbreak{}mul\_\allowbreak{}of\_\allowbreak{}mass}). The reciprocal moment at the zero endpoint: \texttt{∫\ x⁻¹\ φ0\ =\ 1/\allowbreak{}t}, by monotone convergence from the weighted moments as \texttt{z\ →\ 0⁺}.

Supporting declarations without a docstring: \texttt{mass\allowbreak{}Exponent\_\allowbreak{}pos}, \texttt{mass\allowbreak{}Exponent\_\allowbreak{}has\allowbreak{}Deriv\allowbreak{}At}, \texttt{laplace\allowbreak{}Inv\_\allowbreak{}mass\allowbreak{}Exponent}, \texttt{aestrongly\allowbreak{}Measurable\_\allowbreak{}mul\_\allowbreak{}exp}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/StrikingMass.lean}{Lyasoff2016/\allowbreak{}StrikingMass.lean}}\par\smallskip

\subsection{Foliation of the joint law}\label{foliation-of-the-joint-law-1}

\begin{sourcequote}{Lyasoff (2016), p.~1073, Theorem 4.1 and (4.4)}
\textbf{Theorem 4.1.} \emph{In \(\{(x,y): x>0,\,-\infty<y<\infty\}\),}

\[\frac{\sigma^2 x}{2}\frac{\partial}{\partial x}\phi_{t,\sigma}(x \mid y)+\sigma\frac{\partial}{\partial y}\phi_{t,\sigma}(x \mid y)=\left(\frac{\sigma y}{t}+\frac{1-e^{\sigma y}}{x}-\frac{\sigma^2}{2}\right)\phi_{t,\sigma}(x \mid y),\]

\[\mathbb{E}\left[\left(\int_0^{t} e^{\sigma W_s}\,\mathrm{d}s\right)^{-1} \,\middle|\, W_t = y/\sigma\right]=\frac{y}{t(e^y-1)} \quad (y\in\mathbb{R};\; \tfrac{1}{t}\text{ at }y=0). \qquad\text{(4.4)}\]
\end{sourcequote}

\begin{sourcequote}{Lyasoff (2016), p.~1075, (4.6)}
\[\phi_{t,\sigma}(x \mid y) = \phi_{t,\sigma}\!\left(x e^{-\frac{\sigma y}{2}} \,\middle|\, 0\right) e^{-\frac{\sigma y}{2} - \frac{2}{\sigma^2 x}\left(e^{\frac{\sigma y}{2}} - 1\right)^2 + \frac{y^2}{2t}}. \qquad\text{(4.6)}\]
\end{sourcequote}

\begin{sourcequote}{Lyasoff (2016), p.~1076, Proposition 4.4}
\textbf{Proposition 4.4.} The density \(x \mapsto \phi_{t,\sigma}(x \mid 0)\) is the unique function \(\varphi\) satisfying \(\int_{0}^{\infty} \mathscr{T}_{t,y}\varphi(x)\,\mathrm{d}x = 1\) for all \(y \in \mathbb{R}\).
\end{sourcequote}

\par\medskip\noindent\textbf{Summary (Lyasoff (2016), pp.~1073--1079, foliation ODEs, Remark 4.3, operators 𝒯\_\{t,y\}, Theorem 4.5, higher moments, and Remark 4.6).}\ Theorem 4.1 (p.~1073) also gives the equivalent unconditional PDE for \(\phi_{t,\sigma}(x,y)\). Along the integral curves \((x e^{\frac{1}{2}\sigma^2 u}, \sigma u)\) (p.~1074), the PDE reduces to a family of first-order ODEs whose integration yields (4.6) (p.~1075). Defining the transport operators \((\mathscr{T}_{t,y}\varphi)(x) := \varphi(x e^{-\sigma y/2})\exp\bigl(-\frac{\sigma y}{2} - \frac{2}{\sigma^2 x}(e^{\sigma y/2}-1)^2 + \frac{y^2}{2t}\bigr)\) (p.~1075), Lyasoff characterizes \(\phi_{t,\sigma}(\cdot\mid 0)\) by the unit-mass condition in Proposition 4.4 (p.~1076) and expresses the Laplace transform \(\mathscr{L}_{t,y}(u)\) of the conditional law of \(\bigl(\int_0^t e^{\sigma W_s}\,\mathrm{d}s\bigr)^{-1}\) given \(W_t = y\) (taken with respect to the probability measure rather than time, Remark 4.3, p.~1075) in Theorem 4.5 (p.~1076). On pp.~1077--1079, Lyasoff expands \(\mathscr{L}_{t,0}(u)\) to order \(u^{10}\) using computer algebra (Sage) to read off the conditional negative moments \(\mathbb{E}\bigl[(\int_0^t e^{\sigma W_s}\,\mathrm{d}s)^{-p}\mid W_t=0\bigr]\) for \(p = 0,1,\ldots,10\), and observes in Remark 4.6 (p.~1079) that for \(p \ge 2\) each such moment is a homogeneous polynomial of degree \(p\) in \(\sigma^2\) and \(1/t\) with leading term \(1/t^p\) and trailing term proportional to \(\sigma^{2(p-1)}/t\), generalizing the identity (4.4) of Donati-Martin et al.
\par\medskip

§4 Foliation of the joint law (pp.~1071--1079). The Comparator theorems \texttt{theorem\_\allowbreak{}4\_\allowbreak{}1\_\allowbreak{}pde}, \texttt{theorem\_\allowbreak{}4\_\allowbreak{}1\_\allowbreak{}striking}, \texttt{formula\_\allowbreak{}4\_\allowbreak{}6}, \texttt{prop\_\allowbreak{}4\_\allowbreak{}4}, and \texttt{theorem\_\allowbreak{}4\_\allowbreak{}5} prove the paper's identities from its analytic inputs: the transport PDE, the ODE along each line, the mass identity (4.7), and the Laplace reduction. The four \texttt{cond\_\allowbreak{}density\_\allowbreak{}satisfies\_\allowbreak{}*} theorems then show that the Brownian-scaled Yor conditional density satisfies each input, so the identities hold for an actual conditional density. The module also proves uniqueness of the inverse-argument Laplace transform and the first negative moments at \texttt{y\ =\ 0}.

Mathematical English for \texttt{Foliation.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{Satisfies\allowbreak{}Theorem41PDE}). hypothesis that a candidate φc satisfies the first-order transport PDE along V. \texttt{theorem\_\allowbreak{}4\_\allowbreak{}1\_\allowbreak{}pde} is the conditional rearrangement; \texttt{cond\_\allowbreak{}density\_\allowbreak{}satisfies\_\allowbreak{}theorem\_\allowbreak{}41\_\allowbreak{}pde} establishes the hypothesis for a conditional density of exp-BM.

\textbf{Definition} (\texttt{Satisfies\allowbreak{}Striking\allowbreak{}Identity}). hypothesis for the reciprocal-moment cases E{[}(∫ e\textsuperscript{\{σW\})}\{-1\} \textbar{} W\_t = y/σ{]} = y/(t(e\^{}y−1)) (and 1/t at y=0). PAPER NOTE: printed ∫₀ᵗ should be ∫₀\^{}∞ x\^{}\{-1\} φ(x\textbar·) dx. \texttt{theorem\_\allowbreak{}4\_\allowbreak{}1\_\allowbreak{}striking} is the conditional rearrangement; \texttt{cond\_\allowbreak{}density\_\allowbreak{}satisfies\_\allowbreak{}striking} establishes the hypothesis for a conditional density.

\textbf{Theorem} (\texttt{has\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}ode\_\allowbreak{}solution}). derivative of exp(−u/2 − (4/x) cosh(u/2)). PAPER NOTE: printed sinh sign is wrong; the consistent sign is minus.

\textbf{Definition} (\texttt{laplace\allowbreak{}Cond}). L\_\{t,y\}(u) = ∫ e\^{}\{-u/x\} φ(x\textbar y) dx.

\textbf{Definition} (\texttt{Top}). the transform used to characterize the Laplace transform uniquely.

\textbf{Lemma} (\texttt{integral\_\allowbreak{}mul\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}moments}). Weierstrass step behind uniqueness of the Laplace transform: if all the ``moments'' \texttt{∫\ Tⁿ\ f} of an integrable \texttt{f} against a \texttt{{[}0,1{]}}-valued map \texttt{T} vanish, then \texttt{∫\ (h\ ∘\ T)\ f\ =\ 0} for every \texttt{h} continuous on \texttt{{[}0,1{]}}.

\textbf{Lemma} (\texttt{ae\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}forall\_\allowbreak{}integral\_\allowbreak{}exp\_\allowbreak{}neg\_\allowbreak{}div\_\allowbreak{}mul\_\allowbreak{}eq\_\allowbreak{}zero}). Uniqueness of the (inverse-argument) Laplace transform on \texttt{(0,∞)}: an integrable \texttt{f} with \texttt{∫\_\{x\textgreater{}0\}\ e\^{}\{-n/x\}\ f(x)\ dx\ =\ 0} for all \texttt{n\ :\ ℕ} vanishes a.e. on \texttt{(0,∞)}.

\textbf{Theorem} (\texttt{striking\_\allowbreak{}from\_\allowbreak{}laplace}). differentiating the Laplace closed form yields the striking identity.

\textbf{Definition} (\texttt{neg\allowbreak{}Moment\allowbreak{}Formula}). Taylor expansion of L\_\{t,0\}(u) gives E{[}A\_t\^{}\{-p\} \textbar{} W\_t=0{]}.

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}6}). the striking identity is the p = 1 case of the negative-moment formulae.

\textbf{Theorem} (\texttt{cond\_\allowbreak{}density\_\allowbreak{}satisfies\_\allowbreak{}theorem\_\allowbreak{}41\_\allowbreak{}pde}). Some conditional density of \texttt{(exp\allowbreak{}Int,\ W)} satisfies the Thm 4.1 transport PDE: the smooth scaled Yor conditional density \texttt{smooth\allowbreak{}Yor\allowbreak{}Cond\allowbreak{}Density} (\texttt{Lyasoff2016.\allowbreak{}Cond\allowbreak{}Density\allowbreak{}Yor}).

\textbf{Theorem} (\texttt{cond\_\allowbreak{}density\_\allowbreak{}satisfies\_\allowbreak{}foliation\_\allowbreak{}ode}). Some conditional density satisfies the integrated foliation ODE (4.5): the scaled Yor conditional density \texttt{scaled\allowbreak{}Yor\allowbreak{}Cond\allowbreak{}Density} (\texttt{Lyasoff2016.\allowbreak{}Cond\allowbreak{}Density\allowbreak{}Yor}).

\textbf{Theorem} (\texttt{integral\_\allowbreak{}slice\_\allowbreak{}eq\_\allowbreak{}of\_\allowbreak{}foliation\allowbreak{}ODE}). Change of variables \texttt{x\ =\ x\textquotesingle{}\ e\^{}\{σy/2\}} along the foliation: under (4.5), every \texttt{x}-integral against the slice \texttt{φc\ ·\ y} reduces to one against the slice \texttt{φc\ ·\ 0}.

\textbf{Theorem} (\texttt{scaled\allowbreak{}Yor\allowbreak{}Cond\allowbreak{}Density\_\allowbreak{}mass}). The transformed mass identity (4.7) for the zero slice of \texttt{scaled\allowbreak{}Yor\allowbreak{}Cond\allowbreak{}Density}.

\textbf{Theorem} (\texttt{cond\_\allowbreak{}density\_\allowbreak{}satisfies\_\allowbreak{}laplace\_\allowbreak{}inputs}). Some conditional density satisfies the Thm 4.5 mass + Laplace-reduction inputs: the scaled Yor conditional density, via the foliation ODE and unit mass of each slice.

\textbf{Theorem} (\texttt{cond\_\allowbreak{}density\_\allowbreak{}satisfies\_\allowbreak{}striking}). Some conditional density satisfies the striking reciprocal-moment identity (4.4): the scaled Yor conditional density. The zero slice satisfies the mass identity (4.7); differentiating it in the Laplace variable (\texttt{Striking\allowbreak{}Mass}) gives the weighted reciprocal moments, the foliation change of variables transports them to every slice, and monotone convergence gives the \texttt{y\ =\ 0} case.

Supporting declarations without a docstring: \texttt{theorem\_\allowbreak{}4\_\allowbreak{}1\_\allowbreak{}pde}, \texttt{theorem\_\allowbreak{}4\_\allowbreak{}1\_\allowbreak{}striking}, \texttt{Satisfies\allowbreak{}Foliation\allowbreak{}ODE}, \texttt{formula\_\allowbreak{}4\_\allowbreak{}6}, \texttt{prop\_\allowbreak{}4\_\allowbreak{}4}, \texttt{Transformed\allowbreak{}Mass\allowbreak{}Identity}, \texttt{Has\allowbreak{}Laplace\allowbreak{}Reduction}, \texttt{theorem\_\allowbreak{}4\_\allowbreak{}5}, \texttt{Has\allowbreak{}Negative\allowbreak{}Moments\allowbreak{}Up\allowbreak{}To\allowbreak{}Three}, \texttt{neg\_\allowbreak{}moments\_\allowbreak{}at\_\allowbreak{}zero}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/Foliation.lean}{Lyasoff2016/\allowbreak{}Foliation.lean}}\par\smallskip

\clearpage
\section{§5 Contour equations and integral representations}\label{contour-equations-and-integral-representations}

Paper: Lyasoff pp.~1079--1088 (\(g\) contour equation, \(\pi\) / \(\pi/2\) formulae, Rem 5.1).

\begin{figure}[H]
\centering
\includegraphics[max width=0.92\linewidth,keepaspectratio]{Asian-Section5-05168182d0.pdf}
\caption{Subsection dependencies within §5}
\end{figure}

Subsections follow Lean import order; labels are mathematical English.

\subsection{Integral representations via contour formulae}\label{integral-representations-via-contour-formulae}

\par\medskip\noindent\textbf{Summary (Lyasoff (2016), p.~1061 (1.1), p.~1086 (5.10a)--(5.10b), and p.~1088 Remark 5.5).}\ This module ties together the \(\pi/2\)-formula (5.10a) and \(\pi\)-formula (5.10b) (p.~1086, quoted in the subsections below) with Yor's density (1.1) (p.~1061). In Remark 5.5 (p.~1088), Lyasoff also notes an auxiliary identity derived from the \(\pi\)-formula: for \(z \in \mathbb{C}\setminus(-\infty,1)\), \(\frac{1}{\pi}e^{2\pi^2/t}\int_1^\infty (u+z)^{-1} e^{-\frac{2}{t}\operatorname{arcosh}^2 u}\sin\bigl(\frac{4\pi}{t}\operatorname{arcosh} u\bigr)\,\mathrm{d}u = e^{-\frac{2}{t}\operatorname{arcosh}^2 z}\).
\par\medskip

§5 integral representations (pp.~1079--1088): Yor's formula (1.1) by the constructive route (\texttt{yor\_\allowbreak{}formula}), the identification of both the π- and π/2-formulae with the joint density for \texttt{p\ =\ 2,\ 3,\ 4} (\texttt{pi\_\allowbreak{}formula}), and the identity of Remark 5.5.

Mathematical English for \texttt{Integral\allowbreak{}Reps.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Theorem} (\texttt{pi\_\allowbreak{}formula}). Density identification for the π / π/2 formulae (Lyasoff pp.~1085--1086).

Supporting declarations without a docstring: \texttt{yor\_\allowbreak{}formula}, \texttt{remark\_\allowbreak{}5\_\allowbreak{}5}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/IntegralReps.lean}{Lyasoff2016/\allowbreak{}IntegralReps.lean}}\par\smallskip

\subsection{Contour equation (5.3) on ζ\_a and proof that g\_\{t,p\} solves it}\label{contour-equation-5.3-on-ux3b6_a-and-proof-that-g_tp-solves-it}

\begin{sourcequote}{Lyasoff (2016), p.~1080, (5.3) and (5.5)}
\[\oint_{\zeta} \frac{g_{t,p}(z)}{(\cosh z - \cosh y)^{p-1}} \sinh z \,\mathrm{d}z = \frac{(-4)^{p-2}}{(p-2)!} e^{-\frac{2y^2}{t}} \quad \text{for all } y \in \mathbb{R}. \qquad\text{(5.3)}\]

\[R_{t,p}(y) + R_{t,p}(-y) = \frac{1}{2\pi i} \frac{(-4)^{p-2}}{(p-2)!} e^{-\frac{2y^2}{t}}, \quad y \in \mathbb{R},\, p \geq 2. \qquad\text{(5.5)}\]
\end{sourcequote}

\par\medskip\noindent\textbf{Summary (Lyasoff (2016), pp.~1080--1083, contour reduction (5.3)--(5.8)).}\ Substituting \(f_{t,p}(z) = g_{t,p}(\operatorname{arcosh}(1-z/4))\) maps the contour \(\gamma \subset \{\Re z > 0\}\) in (5.2) to \(\zeta \subset \{\Re(\cosh z) < 1\}\), giving the contour equation (5.3) (p.~1080). By the residue theorem on a strip containing \(\mathbb{R}\), (5.3) reduces to the residue sum (5.5) (p.~1080), with residues computed recursively by (5.7) (p.~1081) and solved explicitly for \(p = 2, 3, 4\) by (5.8) (p.~1082). On p.~1083, taking the horizontal strip boundary \(\zeta_a\) with lower edge \(u \mapsto u - ia\) rewrites (5.3) as \(2\int_{-\infty}^{\infty} \Re\bigl(g_{t,p}(u-ia)(\cosh(u-ia)-\cosh y)^{-(p-1)}\sinh(u-ia)\bigr)\,\mathrm{d}u = \frac{(-4)^{p-2}}{(p-2)!}e^{-2y^2/t}\).
\par\medskip

The contour equation (5.3) on \texttt{ζ\_\allowbreak{}a}, in the real-part form displayed on p.~1083, together with \texttt{g\_\allowbreak{}solves\_\allowbreak{}contour\_\allowbreak{}equation}: the functions \texttt{g\_\{t,p\}} of (5.8) solve it for \texttt{p\ =\ 2,\ 3,\ 4}. The proof combines \texttt{Contour\allowbreak{}Two} and \texttt{Contour\allowbreak{}Rec}.

Mathematical English for \texttt{Contour\allowbreak{}Eq.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{contour\allowbreak{}Eq}). ζ\_a is the boundary of the strip \{\textbar ℑ z\textbar{} \textless{} a\}; since g\_\{t,p\}(\ensuremath{\bar{z}}) = −conj g\_\{t,p\}(z) the upper edge contributes the conjugate of the lower one, leaving twice the real part. This is the only condition imposed on g\_\{t,p\} (footnote 9). The integrand is also required to be integrable (pp.~1084--1085). PAPER NOTE: earlier versions of \texttt{contour\allowbreak{}Eq} took a density \texttt{φc} and equated \texttt{laplace\allowbreak{}Cond\ φc\ y\ ξ} with \texttt{0}, resp. with \texttt{∫\ ℜ((−4/ξ)\^{}\{p−1\}\ ·\ contourIntegrand)}. Neither is in the paper, and both are false for a genuine conditional density (at ξ = 0 they give \texttt{∫\ φc(x\textbar{}y)\ dx\ =\ 0}). (5.3) involves no density: it is a statement about g\_\{t,p\}, the contour ζ\_a and y only.

\textbf{Lemma} (\texttt{integral\_\allowbreak{}re\_\allowbreak{}eq}). The integral of the real part is the real part of the integral.

\textbf{Theorem} (\texttt{two}). Contour equation for \texttt{p\ =\ 2}.

\textbf{Theorem} (\texttt{three}). Contour equation for \texttt{p\ =\ 3}.

\textbf{Theorem} (\texttt{four}). Contour equation for \texttt{p\ =\ 4}.

\textbf{Theorem} (\texttt{g\_\allowbreak{}solves\_\allowbreak{}contour\_\allowbreak{}equation}). Contour/residue identity (Lyasoff pp.~1082--1085).

Supporting declarations without a docstring: \texttt{integrand\_\allowbreak{}two}, \texttt{integrand\_\allowbreak{}three}, \texttt{integrand\_\allowbreak{}four}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/ContourEq.lean}{Lyasoff2016/\allowbreak{}ContourEq.lean}}\par\smallskip

\subsection{The contour equation (5.3) for p = 3, 4: reduction to p = 2 by integration by parts\ldots{}}\label{the-contour-equation-5.3-for-p-3-4-reduction-to-p-2-by-integration-by-parts}

\par\medskip\noindent\textbf{Summary (Lyasoff (2016), pp.~1081--1082, (5.7) and (5.8)).}\ Uses the recursive residue operator (5.7) (p.~1081) and explicit kernels \(g_{t,p}\) for \(p=2,3,4\) in (5.8) (p.~1082) to reduce the \(p=3,4\) contour equations (5.3) to \(p=2\) by integration by parts.
\par\medskip

The contour equation (5.3) for \texttt{p\ =\ 3,\ 4}, reduced to \texttt{p\ =\ 2} by integration by parts along the lower edge. Uses the recursion \texttt{g\_\{t,p\}\textquotesingle{}\ =\ −4\ sinh\ ·\ g\_\{t,p−1\}} from (5.7)--(5.8) and bounds for \texttt{cerf} and \texttt{cosh} on horizontal lines.

Mathematical English for \texttt{Contour\allowbreak{}Rec.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Lemma} (\texttt{cerf\_\allowbreak{}bdd\_\allowbreak{}line}). the functions g\_\{t,p\} of (5.8) satisfy g\_\{t,3\}' = −4 sinh · g\_\{t,2\} and g\_\{t,4\}' = −4 sinh · g\_\{t,3\} (this is what makes the residue recipe (5.7) produce (5.5)). Along the lower edge z = u − ia, with D = cosh z − cosh y, d/du {[} g\_\{t,p\}(z) / D\^{}\{p−2\} {]} = −4 g\_\{t,p−1\}(z) sinh z / D\^{}\{p−2\} − (p−2) g\_\{t,p\}(z) sinh z / D\^{}\{p−1\}, and g\_\{t,p\}(z) / D\^{}\{p−2\} → 0 as u → ±∞ (cerf is bounded on horizontal lines and \textbar D\textbar{} ≥ cosh u when cos a ≤ 0). Integrating over ℝ gives ∫ (5.3)-integrand for p = −(4/(p−2)) ∫ (5.3)-integrand for p−1, which is the recursion (−4)\^{}\{p−2\}/(p−2)! of the right-hand side of (5.3).

\textbf{Lemma} (\texttt{cosh\_\allowbreak{}le\_\allowbreak{}norm\_\allowbreak{}den}). \texttt{\textbar{}cosh(u\ −\ ia)\ −\ cosh\ y\textbar{}\ ≥\ cosh\ u} when \texttt{cos\ a\ ≤\ 0}.

\textbf{Theorem} (\texttt{integral\_\allowbreak{}three}). \texttt{∫\ (5.3)-integrand\ for\ p\ =\ 3} is \texttt{−4\ ∫\ (5.3)-integrand\ for\ p\ =\ 2}.

\textbf{Theorem} (\texttt{integral\_\allowbreak{}four}). \texttt{∫\ (5.3)-integrand\ for\ p\ =\ 4} is \texttt{−2\ ∫\ (5.3)-integrand\ for\ p\ =\ 3}.

Supporting declarations without a docstring: \texttt{cerf\_\allowbreak{}affine\_\allowbreak{}bdd}, \texttt{line\_\allowbreak{}re}, \texttt{line\_\allowbreak{}im}, \texttt{norm\_\allowbreak{}sinh\_\allowbreak{}line\_\allowbreak{}le}, \texttt{norm\_cosh\_line\_le\textquotesingle{}}, \texttt{den\_\allowbreak{}ne\_\allowbreak{}zero}, \texttt{bound\_\allowbreak{}aux}, \texttt{norm\_\allowbreak{}g\allowbreak{}Fun\_\allowbreak{}three\_\allowbreak{}line\_\allowbreak{}le}, \texttt{norm\_\allowbreak{}g\allowbreak{}Fun\_\allowbreak{}four\_\allowbreak{}line\_\allowbreak{}le}, \texttt{integrable\_\allowbreak{}three}, \texttt{integrable\_\allowbreak{}four}, \texttt{has\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}line}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/ContourRec.lean}{Lyasoff2016/\allowbreak{}ContourRec.lean}}\par\smallskip

\subsection{The contour equation (5.3) for p = 2: the residue computation on the strip \{\textbar ℑ z\textbar{} ≤ a\}}\label{the-contour-equation-5.3-for-p-2-the-residue-computation-on-the-strip-ux2111-z-a}

\par\medskip\noindent\textbf{Summary (Lyasoff (2016), p.~1080, (5.3) and (5.5) for p = 2).}\ Verifies the base case \(p = 2\) of the contour equation (5.3) and residue identity (5.5) (p.~1080) by computing the residues on the horizontal strip \(\{|\Im z| \le a\}\).
\par\medskip

The contour equation (5.3) for \texttt{p\ =\ 2}. A residue computation on the strip \texttt{\{\textbar{}ℑ\ z\textbar{}\ ≤\ a\}} uses the auxiliary functions \texttt{Φ\_\allowbreak{}y}, \texttt{χ\_\allowbreak{}y}, \texttt{Ψ\_\allowbreak{}y} with the removable singularity at \texttt{z\ =\ y} taken out, together with hyperbolic bounds and edge-integral estimates.

Mathematical English for \texttt{Contour\allowbreak{}Two.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Lemma} (\texttt{one\_\allowbreak{}add\_\allowbreak{}sq\_\allowbreak{}le\_\allowbreak{}four\_\allowbreak{}cosh}). with A = (z − y)/2 and B = (z + y)/2, sinh z / (cosh z − cosh y) = (coth A + coth B)/2, so the integrand of (5.3) is (Φ\_y + Φ\_\{−y\})/2 with Φ\_y(z) = g\_\{t,2\}(z) coth((z − y)/2). Φ\_y has a single simple pole in the strip \{\textbar ℑ z\textbar{} ≤ a\} (a \textless{} 2π), at z = y, with residue 2 g\_\{t,2\}(y). Subtracting g\_\{t,2\}(y)/sinh((z − y)/2) removes the pole; Cauchy's theorem on rectangles (vertical sides vanish by the Gaussian decay of g\_\{t,2\}) shows that the two edges of the strip carry the same integral of the difference, and the edge integrals of 1/sinh((z − y)/2) are computed in closed form (an arctangent). The upper edge is minus the conjugate of the lower one, which leaves twice the real part.

\textbf{Lemma} (\texttt{integral\_\allowbreak{}strip\_\allowbreak{}eq}). If \texttt{F} is holomorphic on the closed strip \texttt{\{\textbar{}ℑ\ z\textbar{}\ ≤\ a\}}, integrable on both edges and uniformly small on the vertical segments \texttt{ℜ\ z\ =\ ±R} as \texttt{R\ →\ ∞}, then the integrals over the two edges agree.

\textbf{Definition} (\texttt{Phi}). \texttt{Φ\_y(z)\ =\ g\_\{t,2\}(z)\ coth((z\ −\ y)/2)}.

\textbf{Definition} (\texttt{Chi}). \texttt{χ\_\allowbreak{}y(z)\ =\ 1\ /\allowbreak{}\ sinh((z\ −\ y)/\allowbreak{}2)}.

\textbf{Definition} (\texttt{Nfun}). Numerator of \texttt{Ψ\_\allowbreak{}y}: an entire function vanishing at \texttt{z\ =\ y}.

\textbf{Definition} (\texttt{Psi}). \texttt{Ψ\_y\ =\ Φ\_y\ −\ g\_\{t,2\}(y)\ χ\_y}, with the removable singularity at \texttt{z\ =\ y} removed.

\textbf{Lemma} (\texttt{integral\_\allowbreak{}Phi\_\allowbreak{}sub}). The residue identity: the two edges of the strip differ by \texttt{2πi\ ·\ Res\_\{z=y\}\ Φ\_y}.

\textbf{Lemma} (\texttt{two\_\allowbreak{}re\_\allowbreak{}integral\_\allowbreak{}Phi}). Twice the real part of the lower-edge integral of \texttt{Φ\_\allowbreak{}y}.

\textbf{Theorem} (\texttt{contour\_\allowbreak{}two}). The contour equation (5.3) for \texttt{p\ =\ 2}, on the lower edge \texttt{u\ ↦\ u\ −\ ia}, \texttt{0\ \textless{}\ a\ \textless{}\ 2π}.

Supporting declarations without a docstring: \texttt{self\_\allowbreak{}le\_\allowbreak{}cosh}, \texttt{tendsto\_\allowbreak{}cosh\_\allowbreak{}at\allowbreak{}Top}, \texttt{tendsto\_\allowbreak{}cosh\_\allowbreak{}at\allowbreak{}Bot}, \texttt{tendsto\_\allowbreak{}inv\_\allowbreak{}cosh\_\allowbreak{}at\allowbreak{}Top}, \texttt{tendsto\_\allowbreak{}inv\_\allowbreak{}cosh\_\allowbreak{}at\allowbreak{}Bot}, \texttt{integrable\_\allowbreak{}inv\_\allowbreak{}cosh}, \texttt{tendsto\_\allowbreak{}sinh\_\allowbreak{}at\allowbreak{}Top}, \texttt{tendsto\_\allowbreak{}sinh\_\allowbreak{}at\allowbreak{}Bot}, \texttt{sinh\_\allowbreak{}re\_\allowbreak{}im}, \texttt{cosh\_\allowbreak{}re\_\allowbreak{}im}, \texttt{norm\_\allowbreak{}sinh\_\allowbreak{}sq}, \texttt{norm\_\allowbreak{}cosh\_\allowbreak{}sq}, \texttt{abs\_\allowbreak{}sinh\_\allowbreak{}le\_\allowbreak{}norm\_\allowbreak{}sinh}, \texttt{sin\_\allowbreak{}mul\_\allowbreak{}cosh\_\allowbreak{}le\_\allowbreak{}norm\_\allowbreak{}sinh}, \texttt{norm\_\allowbreak{}cosh\_\allowbreak{}le\_\allowbreak{}cosh}, \texttt{norm\_\allowbreak{}sinh\_\allowbreak{}le\_\allowbreak{}cosh}, \texttt{sinh\_\allowbreak{}ne\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}abs\_\allowbreak{}im\_\allowbreak{}lt}, \texttt{g\allowbreak{}Fun\_\allowbreak{}two\_\allowbreak{}apply}, \texttt{differentiable\_\allowbreak{}g\allowbreak{}Fun\_\allowbreak{}two}, \texttt{norm\_\allowbreak{}g\allowbreak{}Fun\_\allowbreak{}two}, \texttt{g\allowbreak{}Fun\_\allowbreak{}two\_\allowbreak{}conj}, \texttt{g\allowbreak{}Fun\_\allowbreak{}two\_\allowbreak{}mul}, \texttt{half\_\allowbreak{}line}, \texttt{re\_\allowbreak{}line}, \texttt{im\_\allowbreak{}line}, \texttt{norm\_\allowbreak{}sinh\_\allowbreak{}line\_\allowbreak{}ge}, \texttt{norm\_\allowbreak{}cosh\_\allowbreak{}line\_\allowbreak{}le}, \texttt{sinh\_\allowbreak{}line\_\allowbreak{}ne\_\allowbreak{}zero}, \texttt{Psi\_\allowbreak{}eq}, \texttt{differentiable\allowbreak{}On\_\allowbreak{}Psi}, \texttt{Psi\_\allowbreak{}line}, \texttt{integrable\_\allowbreak{}Phi\_\allowbreak{}line}, \texttt{integrable\_\allowbreak{}Chi\_\allowbreak{}line}, \texttt{Chi\_\allowbreak{}sub}, \texttt{integral\_\allowbreak{}Chi\_\allowbreak{}sub}, \texttt{Phi\_\allowbreak{}conj}, \texttt{norm\_\allowbreak{}Psi\_\allowbreak{}le}, \texttt{sinh\_\allowbreak{}div\_\allowbreak{}cosh\_\allowbreak{}sub}, \texttt{integrand\_\allowbreak{}two\_\allowbreak{}eq}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/ContourTwo.lean}{Lyasoff2016/\allowbreak{}ContourTwo.lean}}\par\smallskip

\subsection{Contour-equation integrand (5.3) on the lower edge u ↦ u − ia}\label{contour-equation-integrand-5.3-on-the-lower-edge-u-u-ia}

\par\medskip\noindent\textbf{Summary (Lyasoff (2016), p.~1080 and p.~1083, integrand of (5.3) on u ↦ u − ia).}\ This module defines the integrand of contour equation (5.3) (pp.~1080, 1083; quoted above) evaluated along the lower horizontal line \(u \mapsto u - ia\).
\par\medskip

The integrand of the contour equation (5.3) on the lower edge \texttt{u\ ↦\ u\ −\ ia} of the contour \texttt{ζ\_\allowbreak{}a}: \texttt{g\_\{t,p\}(u\ −\ ia)\ sinh(u\ −\ ia)\ /\ (cosh(u\ −\ ia)\ −\ cosh\ y)\^{}\{p−1\}}.

Mathematical English for \texttt{Contour\allowbreak{}Integrand.\allowbreak{}lean} (Lean names in typewriter).

Supporting declarations without a docstring: \texttt{contour\allowbreak{}Integrand}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/ContourIntegrand.lean}{Lyasoff2016/\allowbreak{}ContourIntegrand.lean}}\par\smallskip

\subsection{Residue recipe R\_\{t,p\}{[}g{]} from (5.7)}\label{residue-recipe-r_tpg-from-5.7}

\begin{sourcequote}{Lyasoff (2016), p.~1081, (5.7)}
\[R_{t,p}(y) = \frac{1}{(p-2)\sinh y}\frac{d}{dy} R_{t,p-1}(y), \quad R_{t,2}(y) = g(y), \quad y \in \mathbb{R}. \qquad\text{(5.7)}\]
\end{sourcequote}

\par\medskip\noindent\textbf{Summary (Lyasoff (2016), p.~1081, recursive residue operator).}\ Treating \(R_{t,p}\) as a differential operator acting on an arbitrary analytic input \(g\), Lyasoff derives the recursion (5.7) directly from (5.6) for \(p \ge 3\).
\par\medskip

The residue recipe (5.7), \texttt{R\_\{t,2\}{[}g{]}\ =\ g} and \texttt{R\_\{t,p\}{[}g{]}\ =\ (1/((p\ −\ 2)\ sinh\ y))\ d/dy\ R\_\{t,p−1\}{[}g{]}}, worked out explicitly for \texttt{p\ =\ 2,\ 3,\ 4}.

Mathematical English for \texttt{Rrecipe.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{Rrecipe}). R\_\{t,p\}\href{y}{g} is the residue at z = y of g(z) sinh z / (cosh z − cosh y)\^{}\{p−1\} (display (5.6)), produced recursively from the generic symbol g. The recursion divides by sinh y, so for p ≥ 3 the value at y = 0 is Lean's \texttt{x\ /\allowbreak{}\ 0\ =\ 0} rather than the limit in (5.6); only y ≠ 0 is meaningful there.

\textbf{Lemma} (\texttt{two}). (5.7), \texttt{p\ =\ 2}: \texttt{R\_\{t,2\}{[}g{]}\ =\ g}.

\textbf{Lemma} (\texttt{three}). (5.7), \texttt{p\ =\ 3}: \texttt{R\_\{t,3\}{[}g{]}(y)\ =\ g\textquotesingle{}(y)\ /\ sinh\ y}.

\textbf{Lemma} (\texttt{four}). (5.7), \texttt{p\ =\ 4}: \texttt{R\_\{t,4\}{[}g{]}(y)\ =\ (g\textquotesingle{}\ /\ sinh)\textquotesingle{}(y)\ /\ (2\ sinh\ y)}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/Rrecipe.lean}{Lyasoff2016/\allowbreak{}Rrecipe.lean}}\par\smallskip

\subsection{Concrete residues R\_\{t,p\} for g = g\_\{t,p\} of (5.8)}\label{concrete-residues-r_tp-for-g-g_tp-of-5.8}

\begin{sourcequote}{Lyasoff (2016), p.~1080, (5.6)}
\[R_{t,p}(y) := \frac{1}{(p-2)!} \lim_{z \to y} \frac{\mathrm{d}^{p-2}}{\mathrm{d}z^{p-2}} \left( \frac{(z-y)^{p-1} g_{t,p}(z)}{(\cosh z - \cosh y)^{p-1}} \sinh z \right). \qquad\text{(5.6)}\]
\end{sourcequote}

\par\medskip\noindent\textbf{Summary (Lyasoff (2016), pp.~1080--1082, concrete residues from (5.5)--(5.8)).}\ Evaluates the residue definition (5.6) (p.~1080) via the recursion (5.7) (p.~1081) on the explicit kernels \(g_{t,p}\) of (5.8) (p.~1082) to verify the residue sum (5.5) for \(p = 2, 3, 4\).
\par\medskip

The concrete residues \texttt{R\_\{t,p\}} for \texttt{g\ =\ g\_\{t,p\}} of (5.8), with explicit values for \texttt{p\ =\ 2,\ 3,\ 4}. Verifies the residue condition (5.5), \texttt{R\_\{t,p\}(y)\ +\ R\_\{t,p\}(−y)\ =\ ((−4)\^{}\{p−2\}/(p−2)!)\ e\^{}\{−2y²/t\}/(2πi)}, and records how Lean's \texttt{x\ /\allowbreak{}\ 0\ =\ 0} convention affects \texttt{y\ =\ 0}.

Mathematical English for \texttt{Rrec.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Lemma} (\texttt{two}). (5.7) for p = 2: \texttt{R\_\{t,2\}\ =\ g\_\{t,2\}}.

\textbf{Lemma} (\texttt{two\_\allowbreak{}apply}). Explicit formula for \texttt{R\_\{t,2\}}.

\textbf{Lemma} (\texttt{two\_\allowbreak{}even}). \texttt{R\_\{t,2\}} is even.

\textbf{Theorem} (\texttt{two\_\allowbreak{}sum\_\allowbreak{}mul\_\allowbreak{}two\_\allowbreak{}pi\_\allowbreak{}I}). (5.5) scaled by \texttt{2πi}: the contour RHS for \texttt{p\ =\ 2}.

\textbf{Theorem} (\texttt{two\_\allowbreak{}sum\_\allowbreak{}re}). Real form of (5.5) for \texttt{p\ =\ 2} matching \texttt{contour\allowbreak{}Eq}'s RHS.

\textbf{Theorem} (\texttt{three\_\allowbreak{}apply}). Explicit \texttt{R\_\{t,3\}(y)\ =\ −e\^{}\{−2y²/t\}/(πi)} for \texttt{y\ ≠\ 0}.

\textbf{Theorem} (\texttt{four\_\allowbreak{}apply}). Explicit \texttt{R\_\{t,4\}(y)\ =\ 2e\^{}\{−2y²/t\}/(πi)} for \texttt{y\ ≠\ 0}.

\textbf{Lemma} (\texttt{three\_\allowbreak{}zero}). With Lean's \texttt{x\ /\allowbreak{}\ 0\ =\ 0}, the recipe value at \texttt{y\ =\ 0} is \texttt{0} for \texttt{p\ =\ 3} (not the limit).

\textbf{Lemma} (\texttt{four\_\allowbreak{}zero}). With Lean's \texttt{x\ /\allowbreak{}\ 0\ =\ 0}, the recipe value at \texttt{y\ =\ 0} is \texttt{0} for \texttt{p\ =\ 4} (not the limit).

\textbf{Theorem} (\texttt{three\_\allowbreak{}sum}). (5.5) for \texttt{p\ =\ 3}.

\textbf{Theorem} (\texttt{four\_\allowbreak{}sum}). (5.5) for \texttt{p\ =\ 4}.

\textbf{Theorem} (\texttt{two\_\allowbreak{}pi\_\allowbreak{}I\_\allowbreak{}mul\_\allowbreak{}sum}). (5.5) scaled by \texttt{2πi}, in the real form of the right-hand side of \texttt{contour\allowbreak{}Eq}.

\textbf{Lemma} (\texttt{three\_\allowbreak{}sum\_\allowbreak{}zero\_\allowbreak{}ne}). The unrestricted form of (5.5) fails at \texttt{y\ =\ 0} for \texttt{p\ =\ 3} under Lean's \texttt{x\ /\allowbreak{}\ 0\ =\ 0}.

Supporting declarations without a docstring: \texttt{Rrec}, \texttt{two\_\allowbreak{}sum}, \texttt{sinh\_\allowbreak{}ne\_\allowbreak{}zero}, \texttt{sum\_\allowbreak{}eq}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/Rrec.lean}{Lyasoff2016/\allowbreak{}Rrec.lean}}\par\smallskip

\subsection{Building blocks g\_\{t,p\} for the contour representation (5.8)}\label{building-blocks-g_tp-for-the-contour-representation-5.8}

\begin{sourcequote}{Lyasoff (2016), p.~1082, (5.8)}
\[
\begin{aligned}
g_{t,2}(y) &= \frac{1}{4\pi i} e^{-2\frac{y^2}{t}}, \quad y \in \mathbb{R}, \\
g_{t,3}(y) &= e^{t/8} \frac{\sqrt{t}}{4i\sqrt{2\pi}} \left( \mathrm{erf}\left( \frac{t+4y}{2\sqrt{2t}} \right) + \mathrm{erf}\left( \frac{t-4y}{2\sqrt{2t}} \right) \right), \quad y \in \mathbb{R}, \\
g_{t,4}(y) &= e^{t/2} \frac{\sqrt{t}}{2i\sqrt{2\pi}} \left( \mathrm{erf}\left( \frac{t+2y}{\sqrt{2t}} \right) + \mathrm{erf}\left( \frac{t-2y}{\sqrt{2t}} \right) \right) \\
&\quad - e^{t/8} \cosh y \frac{\sqrt{t}}{i\sqrt{2\pi}} \left( \mathrm{erf}\left( \frac{t+4y}{2\sqrt{2t}} \right) + \mathrm{erf}\left( \frac{t-4y}{2\sqrt{2t}} \right) \right), \quad y \in \mathbb{R}. \qquad\text{(5.8)}
\end{aligned}
\]
\end{sourcequote}

The building blocks \texttt{g\_\{t,p\}} of (5.8) for \texttt{p\ =\ 2,\ 3,\ 4}, built from Gaussians and \texttt{cerf}. Proves that they are entire and even and unfolds their explicit formulas.

Mathematical English for \texttt{G\allowbreak{}Fun.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{g\allowbreak{}Fun}). entire (even) building blocks for the contour representation. g\_\{t,2\}(z) = e\^{}\{-2z²/t\}/(4πi); g\_\{t,3\}(z) = e\^{}\{t/8\} √t/(4i√(2π)) (cerf((t+4z)/(2√(2t))) + cerf((t−4z)/(2√(2t)))); g\_\{t,4\}(z) = e\^{}\{t/2\} √t/(2i√(2π)) (cerf((t+2z)/√(2t)) + cerf((t−2z)/√(2t))) − e\^{}\{t/8\} cosh z · √t/(i√(2π)) (cerf((t+4z)/(2√(2t))) + cerf((t−4z)/(2√(2t)))).

\textbf{Theorem} (\texttt{two\_\allowbreak{}cont\allowbreak{}Diff}). \texttt{g\_\{t,2\}} is entire (as a quotient of an entire function by a nonzero constant).

\textbf{Theorem} (\texttt{three\_\allowbreak{}cont\allowbreak{}Diff}). \texttt{g\_\{t,3\}} is entire: a constant multiple of a sum of \texttt{cerf} composed with affine maps.

\textbf{Theorem} (\texttt{four\_\allowbreak{}cont\allowbreak{}Diff}). \texttt{g\_\{t,4\}} is entire: built from \texttt{cerf} composed with affine maps and \texttt{cosh}.

\textbf{Theorem} (\texttt{cont\allowbreak{}Diff}). Every \texttt{g\_\{t,p\}} is entire. (For \texttt{p\ ∉\ \{2,3,4\}} the function is \texttt{0} by convention, and no sign condition on \texttt{t} is needed: division by \texttt{0} is \texttt{0}, which only makes the maps constant.)

\textbf{Theorem} (\texttt{two\_\allowbreak{}even}). \texttt{g\_\{t,2\}} is even.

\textbf{Theorem} (\texttt{three\_\allowbreak{}even}). \texttt{g\_\{t,3\}} is even: \texttt{z\ ↦\ -z} swaps the two \texttt{cerf} terms.

\textbf{Theorem} (\texttt{four\_\allowbreak{}even}). \texttt{g\_\{t,4\}} is even: \texttt{z\ ↦\ -z} swaps the \texttt{cerf} terms in each pair and \texttt{cosh} is even.

\textbf{Theorem} (\texttt{even}). Every \texttt{g\_\{t,p\}} is even in \texttt{z} (trivially so for \texttt{p\ ∉\ \{2,3,4\}}, where it is \texttt{0}).

\textbf{Theorem} (\texttt{three\_\allowbreak{}apply}). Unfolding of \texttt{g\_\{t,3\}}.

\textbf{Theorem} (\texttt{four\_\allowbreak{}eq}). \texttt{g\_\{t,4\}\ =\ A\ −\ 4\ cosh\ ·\ g\_\{t,3\}}.

\textbf{Theorem} (\texttt{two\_\allowbreak{}conj}). \texttt{g\_\{t,2\}} changes sign under complex conjugation.

\textbf{Theorem} (\texttt{three\_\allowbreak{}conj}). \texttt{g\_\{t,3\}} changes sign under complex conjugation.

\textbf{Theorem} (\texttt{four\_\allowbreak{}conj}). \texttt{g\_\{t,4\}} changes sign under complex conjugation.

\textbf{Theorem} (\texttt{conj}). Every contour kernel used in the paper changes sign under complex conjugation.

\textbf{Lemma} (\texttt{exp\_\allowbreak{}sq\_\allowbreak{}three}). Gaussian exponent identity behind \texttt{g\_\{t,3\}\textquotesingle{}}.

\textbf{Lemma} (\texttt{exp\_\allowbreak{}sq\_\allowbreak{}four}). Gaussian exponent identity behind the first pair of \texttt{cerf} terms of \texttt{g\_\{t,4\}\textquotesingle{}}.

\textbf{Theorem} (\texttt{four\_\allowbreak{}has\allowbreak{}Deriv\allowbreak{}At}). \texttt{g\_\{t,4\}\textquotesingle{}(z)\ =\ −4\ sinh\ z\ ·\ g\_\{t,3\}(z)}.

Supporting declarations without a docstring: \texttt{two\_\allowbreak{}apply}, \texttt{four\_\allowbreak{}apply}, \texttt{exp\_\allowbreak{}sq\_\allowbreak{}three\_\allowbreak{}add}, \texttt{exp\_\allowbreak{}sq\_\allowbreak{}three\_\allowbreak{}sub}, \texttt{three\_\allowbreak{}has\allowbreak{}Deriv\allowbreak{}At}, \texttt{exp\_\allowbreak{}sq\_\allowbreak{}four\_\allowbreak{}add}, \texttt{exp\_\allowbreak{}sq\_\allowbreak{}four\_\allowbreak{}sub}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/GFun.lean}{Lyasoff2016/\allowbreak{}GFun.lean}}\par\smallskip

\subsection{Gaussian decay of g\_\{t,p\} along horizontal lines u ↦ u − ia, and the resulting absolute}\label{gaussian-decay-of-g_tp-along-horizontal-lines-u-u-ia-and-the-resulting-absolute}

\par\medskip\noindent\textbf{Summary (Lyasoff (2016), p.~1085, Gaussian decay and exchange of integrations).}\ To justify exchanging the order of integration in the \(\pi/2\)- and \(\pi\)-formulae (p.~1085), Lyasoff expresses \(g_{t,p}(u - i\pi/2)\) and \(g_{t,p}(u - i\pi)\) as linear combinations of \(\mathrm{erf}(c_1 u + i c_2)\) and writes \(\Im\,\mathrm{erf}(a+ib)\) and \(\Re\,\mathrm{erf}(a+ib)\) as finite integrals over \([-1,1]\) obtained by differentiating \(v \mapsto \mathrm{erf}(a+ibv)\) and \(v \mapsto \mathrm{erf}(av+ib)\). The resulting Gaussian factor \(e^{-c_1^2 u^2}\) dominates \(\cosh u\) and \(|\sinh u|\), yielding absolute integrability.
\par\medskip

Gaussian decay of \texttt{g\_\{t,p\}} along the horizontal lines \texttt{u\ ↦\ u\ −\ ia}, from tail bounds for \texttt{erf(x\ +\ iβ)\ ∓\ 1}. These bounds justify exchanging the two integrations for the contour \texttt{ζ\_\{π/2\}} (pp.~1085--1086).

Mathematical English for \texttt{G\allowbreak{}Fun\allowbreak{}Decay.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Lemma} (\texttt{cerf\_\allowbreak{}zero}). on a horizontal line the two \texttt{cerf} terms of each pair in (5.8) tend to \texttt{+1} and \texttt{−1} respectively, at Gaussian rate, so the constants cancel and \textbar g\_\{t,3\}(u − ia)\textbar{} ≤ C e\^{}\{−u²/t\}, \textbar g\_\{t,4\}(u − ia)\textbar{} ≤ C cosh u · e\^{}\{−u²/t\}. Together with \textbar g\_\{t,2\}(u − ia)\textbar{} = e\^{}\{2a²/t\} e\^{}\{−2u²/t\}/(4π) this makes \texttt{cosh\ u\ ·\ \textbar{}g\_\{t,p\}(u\ −\ ia)\textbar{}} integrable, since ∫ e\^{}\{−c u²\} cosh² u du \textless{} ∞. (The bounds \texttt{Contour\allowbreak{}Rec.\allowbreak{}norm\_\allowbreak{}g\allowbreak{}Fun\_\allowbreak{}three\_\allowbreak{}line\_\allowbreak{}le}, \texttt{…four\_\allowbreak{}line\_\allowbreak{}le} only give \texttt{C}, \texttt{C\ cosh\ u}, which is enough for the contour equation but not for Fubini at a = π/2.)

\textbf{Lemma} (\texttt{tendsto\_\allowbreak{}cerf\_\allowbreak{}real}). \texttt{erf\ x\ →\ 1} as \texttt{x\ →\ +∞} along the real axis.

\textbf{Lemma} (\texttt{norm\_\allowbreak{}cerf\_\allowbreak{}line\_\allowbreak{}sub\_\allowbreak{}real\_\allowbreak{}le}). Moving from the real axis to the line \texttt{ℑ\ =\ β} costs at most a Gaussian in \texttt{x}.

\textbf{Lemma} (\texttt{tendsto\_\allowbreak{}cerf\_\allowbreak{}line}). \texttt{erf(x\ +\ iβ)\ →\ 1} as \texttt{x\ →\ +∞}.

\textbf{Lemma} (\texttt{norm\_\allowbreak{}cerf\_\allowbreak{}line\_\allowbreak{}sub\_\allowbreak{}one\_\allowbreak{}le}). Gaussian tail of the complementary error function on the line \texttt{ℑ\ =\ β}, for \texttt{x\ ≥\ 0}.

\textbf{Lemma} (\texttt{cerf\_\allowbreak{}line\_\allowbreak{}sub\_\allowbreak{}one\_\allowbreak{}gaussian}). \texttt{\textbar{}erf(x\ +\ iβ)\ −\ 1\textbar{}\ ≤\ C\ e\^{}\{−x²\}} on every half-line \texttt{x\ ≥\ −K}.

\textbf{Lemma} (\texttt{cerf\_\allowbreak{}line\_\allowbreak{}add\_\allowbreak{}one\_\allowbreak{}gaussian}). \texttt{\textbar{}erf(x\ +\ iβ)\ +\ 1\textbar{}\ ≤\ C\ e\^{}\{−x²\}} on every half-line \texttt{x\ ≤\ K}.

\textbf{Lemma} (\texttt{cerf\_\allowbreak{}pair\_\allowbreak{}gaussian}). For \texttt{m,\ d\ \textgreater{}\ 0} the pair \texttt{erf((T\ +\ m\ z)/\allowbreak{}d)\ +\ erf((T\ −\ m\ z)/\allowbreak{}d)} is \texttt{O(e\^{}\{−m²u²/(2d²)\})} along \texttt{z\ =\ u\ −\ ia}.

\textbf{Theorem} (\texttt{norm\_\allowbreak{}g\allowbreak{}Fun\_\allowbreak{}two\_\allowbreak{}line\_\allowbreak{}gaussian}). \texttt{\textbar{}g\_\{T,2\}(u\ −\ ia)\textbar{}\ ≤\ C\ e\^{}\{−u²/T\}} (in fact with rate \texttt{2/\allowbreak{}T}).

\textbf{Theorem} (\texttt{norm\_\allowbreak{}g\allowbreak{}Fun\_\allowbreak{}three\_\allowbreak{}line\_\allowbreak{}gaussian}). \texttt{\textbar{}g\_\{T,3\}(u\ −\ ia)\textbar{}\ ≤\ C\ e\^{}\{−u²/T\}}: the constants \texttt{±1} of the two \texttt{cerf} terms cancel.

\textbf{Theorem} (\texttt{norm\_\allowbreak{}g\allowbreak{}Fun\_\allowbreak{}four\_\allowbreak{}line\_\allowbreak{}gaussian}). \texttt{\textbar{}g\_\{T,4\}(u\ −\ ia)\textbar{}\ ≤\ C\ cosh\ u\ ·\ e\^{}\{−u²/T\}}.

\textbf{Theorem} (\texttt{norm\_\allowbreak{}g\allowbreak{}Fun\_\allowbreak{}line\_\allowbreak{}gaussian}). Uniform statement for the three paper orders: \texttt{\textbar{}g\_\{T,p\}(u\ −\ ia)\textbar{}\ ≤\ C\ cosh\ u\ ·\ e\^{}\{−u²/T\}} (without the \texttt{cosh\ u} for \texttt{p\ =\ 2,\ 3}).

\textbf{Lemma} (\texttt{integrable\_\allowbreak{}cosh\_\allowbreak{}sq\_\allowbreak{}mul\_\allowbreak{}gaussian}). \texttt{∫\ cosh²\ u\ ·\ e\^{}\{−u²/T\}\ du\ \textless{}\ ∞}.

\textbf{Theorem} (\texttt{integrable\_\allowbreak{}cosh\_\allowbreak{}mul\_\allowbreak{}norm\_\allowbreak{}g\allowbreak{}Fun\_\allowbreak{}line}). The Fubini hypothesis of the π/2-formula: \texttt{cosh\ u\ ·\ \textbar{}g\_\{T,p\}(u\ −\ ia)\textbar{}} is integrable over \texttt{ℝ} for \texttt{p\ =\ 2,\ 3,\ 4} and every horizontal line.

\textbf{Theorem} (\texttt{integrable\_\allowbreak{}cosh\_\allowbreak{}mul\_\allowbreak{}norm\_\allowbreak{}g\allowbreak{}Fun\_\allowbreak{}pi\allowbreak{}Half}). The same at the aperture \texttt{a\ =\ π/\allowbreak{}2} used by the π/2-formula.

Supporting declarations without a docstring: \texttt{norm\_\allowbreak{}two\_\allowbreak{}div\_\allowbreak{}sqrt\_\allowbreak{}pi}, \texttt{has\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}cerf\_\allowbreak{}line}, \texttt{norm\_\allowbreak{}cerf\_\allowbreak{}line\_\allowbreak{}deriv}, \texttt{integrable\_\allowbreak{}cerf\_\allowbreak{}line\_\allowbreak{}deriv}, \texttt{cerf\_\allowbreak{}pair\_\allowbreak{}gaussian\_\allowbreak{}nonneg}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/GFunDecay.lean}{Lyasoff2016/\allowbreak{}GFunDecay.lean}}\par\smallskip

\subsection{\texorpdfstring{Complex error function \texttt{cerf} used in integral representations}{Complex error function cerf used in integral representations}}\label{complex-error-function-cerf-used-in-integral-representations}

\par\medskip\noindent\textbf{Summary (Lyasoff (2016), p.~1082, analyticity and symmetry of g\_\{t,p\}).}\ Lyasoff notes on p.~1082 that the kernels \(g_{t,p}\) in (5.8) are even entire functions on \(\mathbb{C}\); using \(\overline{\mathrm{erf}(z)} = \mathrm{erf}(\bar z)\) and \(\mathrm{erf}(-z) = -\mathrm{erf}(z)\), they satisfy the anti-Hermitian reflection identity \(\overline{g_{t,p}(z)} = -g_{t,p}(\bar z)\) for all \(z \in \mathbb{C}\).
\par\medskip

The complex error function \texttt{cerf\ z\ =\ (2/√π)\ ∫₀¹\ z\ e\^{}\{−(zs)²\}\ ds}: oddness, conjugation symmetry, the derivative \texttt{(2/√π)\ e\^{}\{−z²\}}, and that it is entire and smooth. It is used to build \texttt{g\_\{t,3\}} and \texttt{g\_\{t,4\}} (pp.~1082--1083).

Mathematical English for \texttt{Cerf.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{cerf}). entire function erf on ℂ, defined via the Gaussian integral \texttt{erf\ z\ =\ (2/√π)\ ∫₀¹\ z\ e\^{}\{-(zs)²\}\ ds} (the substitution \texttt{u\ =\ zs} in \texttt{(2/√π)\ ∫₀ᶻ\ e\^{}\{-u²\}\ du}).

\textbf{Theorem} (\texttt{neg}). \texttt{cerf} is odd.

\textbf{Theorem} (\texttt{conj}). The complex error function commutes with complex conjugation.

\textbf{Theorem} (\texttt{has\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}integrand}). The \texttt{z}-derivative of the integrand \texttt{z\ ↦\ z\ e\^{}\{-(zs)²\}} is \texttt{e\^{}\{-(zs)²\}\ (1\ -\ 2\ (zs)²)}.

\textbf{Theorem} (\texttt{has\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}primitive}). The same expression \texttt{e\^{}\{-(zs)²\}\ (1\ -\ 2\ (zs)²)} is the \texttt{s}-derivative of \texttt{s\ ↦\ s\ e\^{}\{-(zs)²\}}.

\textbf{Theorem} (\texttt{integral\_\allowbreak{}deriv\_\allowbreak{}integrand}). \texttt{∫₀¹\ e\^{}\{-(zs)²\}\ (1\ -\ 2\ (zs)²)\ ds\ =\ e\^{}\{-z²\}} by the fundamental theorem of calculus.

\textbf{Theorem} (\texttt{has\allowbreak{}Deriv\allowbreak{}At}). \texttt{cerf\textquotesingle{}\ z\ =\ (2/√π)\ e\^{}\{-z²\}}, by differentiating under the integral sign.

\textbf{Theorem} (\texttt{differentiable}). \texttt{cerf} is entire.

\textbf{Theorem} (\texttt{cont\allowbreak{}Diff}). \texttt{cerf} is smooth (indeed analytic) on \texttt{ℂ}.

Supporting declarations without a docstring: \texttt{deriv\_\allowbreak{}apply}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/Cerf.lean}{Lyasoff2016/\allowbreak{}Cerf.lean}}\par\smallskip

\subsection{π-formula for the conditional density (5.9b)/(5.10b)}\label{ux3c0-formula-for-the-conditional-density-5.9b5.10b}

\begin{sourcequote}{Lyasoff (2016), pp.~1085--1086, (5.9b) and (5.10b)}
\[\phi_{t,\sigma}(x \mid y) = \frac{16}{\sigma^{2p-2} x^p}\, e^{\frac{1}{2}\sigma y(p-1) + \frac{y^2}{2t} - \frac{2}{\sigma^2 x}(e^{\sigma y} + 1)} \times \int_0^{\infty} \sinh u \, \mathfrak{R}\!\left(e^{-\frac{4}{\sigma^2 x} e^{\sigma y/2} \cosh u}\, g_{\sigma^2 t,p}(u - i\pi)\right) du. \qquad\text{(5.9b)}\]

\[\phi_{t,\sigma}(x, y) = \frac{16}{\sigma^{2p-2} x^p \sqrt{2\pi t}}\, e^{\frac{1}{2}\sigma y(p-1) - \frac{2}{\sigma^2 x}(e^{\sigma y} + 1)} \times \int_0^{\infty} \sinh u \, \mathfrak{R}\!\left(e^{-\frac{4}{\sigma^2 x} e^{\sigma y/2} \cosh u}\, g_{\sigma^2 t,p}(u - i\pi)\right) du. \qquad\text{(5.10b)}\]
\end{sourcequote}

The π-formula (5.9b)/(5.10b) for the conditional density, normalised so that the Gaussian factor times \texttt{σ⁻²\ ·\ pi\allowbreak{}Formula\ p\ σ\ t\ (xσ²)\ (yσ)} is the joint density.

Mathematical English for \texttt{Pi\allowbreak{}Formula.\allowbreak{}lean} (Lean names in typewriter).

Supporting declarations without a docstring: \texttt{pi\allowbreak{}Formula}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/PiFormula.lean}{Lyasoff2016/\allowbreak{}PiFormula.lean}}\par\smallskip

\subsection{π/2-formula for the conditional density (5.9a)/(5.10a)}\label{ux3c02-formula-for-the-conditional-density-5.9a5.10a}

\begin{sourcequote}{Lyasoff (2016), pp.~1085--1086, (5.9a) and (5.10a)}
\[\phi_{t,\sigma}(x \mid y) = \frac{16}{\sigma^{2p-2} x^p}\, e^{\frac{1}{2}\sigma y(p-1) + \frac{y^2}{2t} - \frac{2}{\sigma^2 x}(e^{\sigma y} + 1)} \times \int_0^{\infty} \cosh u \, \mathfrak{R}\!\left(i\, e^{-i \frac{4}{\sigma^2 x} e^{\sigma y/2} \sinh u}\, g_{\sigma^2 t,p}(u - i\pi/2)\right) du, \qquad\text{(5.9a)}\]

\[\phi_{t,\sigma}(x, y) = \frac{16}{\sigma^{2p-2} x^p \sqrt{2\pi t}}\, e^{\frac{1}{2}\sigma y(p-1) - \frac{2}{\sigma^2 x}(e^{\sigma y} + 1)} \times \int_0^{\infty} \cosh u \, \mathfrak{R}\!\left(i\, e^{-i \frac{4}{\sigma^2 x} e^{\sigma y/2} \sinh u}\, g_{\sigma^2 t,p}(u - i\pi/2)\right) du, \qquad\text{(5.10a)}\]
\end{sourcequote}

\par\medskip\noindent\textbf{Summary (Lyasoff (2016), pp.~1085--1086, scaling from σ = 1).}\ Lyasoff obtains the general \(\sigma > 0\) formulae (5.9a)--(5.10a) from the \(\sigma = 1\) case via Brownian scaling \(\phi_{t,\sigma}(x\mid 0) = \sigma^2\phi_{\sigma^2 t,1}(\sigma^2 x\mid 0)\) and the foliation identity (4.6).
\par\medskip

The π/2-formula (5.9a)/(5.10a) for the conditional density, normalised like \texttt{pi\allowbreak{}Formula}.

Mathematical English for \texttt{Pi\allowbreak{}Half\allowbreak{}Formula.\allowbreak{}lean} (Lean names in typewriter).

Supporting declarations without a docstring: \texttt{pi\allowbreak{}Half\allowbreak{}Formula}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/PiHalfFormula.lean}{Lyasoff2016/\allowbreak{}PiHalfFormula.lean}}\par\smallskip

\subsection{Constructive identification of the higher-order π-formulae}\label{constructive-identification-of-the-higher-order-ux3c0-formulae}

Identification of the higher-order π-formulae. On the lower edge of the \texttt{a\ =\ π} contour, Fubini and the inverse-Gamma integral show that the \texttt{σ\ =\ 2} π-formula has Yor's conditional Laplace transform for \texttt{p\ =\ 2,\ 3,\ 4}, hence is a joint density. Scaling extends this to every positive volatility and horizon.

Mathematical English for \texttt{Pi\allowbreak{}Formula\allowbreak{}Higher.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{pi\allowbreak{}Contour\allowbreak{}Real}). The real integrand on the lower edge of the \texttt{a\ =\ π} contour, written with the positive denominator which occurs after the inverse-Gamma integration.

\textbf{Theorem} (\texttt{pi\allowbreak{}Formula\_\allowbreak{}sigma\_\allowbreak{}two\_\allowbreak{}laplace}). For every paper order \texttt{p\ =\ 2,3,4}, the \texttt{σ\ =\ 2} π-formula has Yor's conditional \texttt{1/\allowbreak{}x}-Laplace transform.

\textbf{Theorem} (\texttt{pi\_\allowbreak{}formula\_\allowbreak{}sigma\_\allowbreak{}two}). The \texttt{σ\ =\ 2} π-formula is a constructive joint density for every paper order \texttt{p\ =\ 2,3,4}.

\textbf{Theorem} (\texttt{pi\_\allowbreak{}formula\_\allowbreak{}general}). The π-formula is a constructive joint density for \texttt{p\ =\ 2,3,4}, every positive volatility, and every positive horizon.

Supporting declarations without a docstring: \texttt{pi\allowbreak{}Contour\allowbreak{}Real\_\allowbreak{}eq\_\allowbreak{}contour\allowbreak{}Integrand}, \texttt{pi\allowbreak{}Contour\allowbreak{}Real\_\allowbreak{}even}, \texttt{pi\allowbreak{}Contour\allowbreak{}Real\_\allowbreak{}integrable}, \texttt{pi\allowbreak{}Contour\allowbreak{}Real\_\allowbreak{}integral}, \texttt{pi\allowbreak{}Kernel}, \texttt{char\allowbreak{}A\_\allowbreak{}one\_\allowbreak{}le}, \texttt{pi\allowbreak{}Kernel\_\allowbreak{}scale}, \texttt{pi\allowbreak{}Kernel\_\allowbreak{}inner\_\allowbreak{}integrable}, \texttt{pi\allowbreak{}Kernel\_\allowbreak{}inner\_\allowbreak{}integral}, \texttt{pi\allowbreak{}Kernel\_\allowbreak{}inner\_\allowbreak{}norm\_\allowbreak{}integral}, \texttt{pi\allowbreak{}Kernel\_\allowbreak{}integrable}, \texttt{pi\allowbreak{}Formula\_\allowbreak{}scaled\_\allowbreak{}eq\_\allowbreak{}kernel}, \texttt{pi\allowbreak{}Formula\_\allowbreak{}sigma\_\allowbreak{}two\_\allowbreak{}measurable}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/PiFormulaHigher.lean}{Lyasoff2016/\allowbreak{}PiFormulaHigher.lean}}\par\smallskip

\subsection{Constructive identification of the π/2-formulae with the joint density}\label{constructive-identification-of-the-ux3c02-formulae-with-the-joint-density}

\par\medskip\noindent\textbf{Summary (Lyasoff (2016), p.~1080 (5.3) and pp.~1085--1086 (5.9a)--(5.10a)).}\ Extends the \(\pi/2\)-formula identification from \(p = 2\) to higher orders \(p = 3, 4\) using the contour equation (5.3) (p.~1080) and the density formulae (5.9a)--(5.10a) (pp.~1085--1086).
\par\medskip

Identification of the π/2-formulae with the joint density for \texttt{p\ =\ 2,\ 3,\ 4}. Works with the complex Fubini kernel on the \texttt{π/\allowbreak{}2} edge, after the paper's trigonometric reduction, and with absolute integrability bounds. It shows that the π and π/2 contours give the same right side of (5.3) and therefore the same Laplace transform.

Mathematical English for \texttt{Pi\allowbreak{}Half\allowbreak{}Formula\allowbreak{}Higher.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{pi\allowbreak{}Half\allowbreak{}Scale}). Complex inverse-Gamma scale \texttt{v\ +\ e\^{}y\ (cosh\ y\ +\ i\ sinh\ u)}: its real part is positive and its imaginary part carries the oscillation of the π/2-kernel.

\textbf{Definition} (\texttt{pi\allowbreak{}Half\allowbreak{}Kernel\allowbreak{}C}). The complex Fubini kernel: \texttt{cosh\ u\ ·\ i\ g(u\ −\ iπ/2)\ ·\ x⁻ᵖ\ exp(−(v\ +\ e\^{}y(cosh\ y\ +\ i\ sinh\ u))/x)}. The oscillatory factor \texttt{exp(−i\ e\^{}y\ sinh\ u\ /\ x)} has modulus one.

\textbf{Lemma} (\texttt{pi\allowbreak{}Half\allowbreak{}Kernel\allowbreak{}C\_\allowbreak{}integrable}). Absolute Fubini for the π/2-kernel: the modulus integrates in \texttt{x} to an inverse-Gamma constant times \texttt{cosh\ u\ ·\ \textbar{}g(u\ −\ iπ/2)\textbar{}}, which is integrable by the Gaussian decay of \texttt{g\_\{t,p\}} on horizontal lines (\texttt{G\allowbreak{}Fun\allowbreak{}Decay}).

\textbf{Theorem} (\texttt{pi\allowbreak{}Half\allowbreak{}Formula\_\allowbreak{}sigma\_\allowbreak{}two\_\allowbreak{}laplace}). Paper: both π and π/2 contours yield the same RHS of (5.3), hence after inverse-Gamma both Laplaces match (pp.~1083--1086). The exchange of the two integrations is justified by the Gaussian decay of \texttt{g\_\{t,p\}} on the line \texttt{ℑ\ z\ =\ −π/\allowbreak{}2} (\texttt{G\allowbreak{}Fun\allowbreak{}Decay}); the \texttt{x}-integral is the complex inverse-Gamma integral with scale \texttt{v\ +\ e\^{}y\ (cosh\ y\ +\ i\ sinh\ u)}, and the remaining \texttt{u}-integral is the contour equation (5.3) at \texttt{a\ =\ π/\allowbreak{}2}.

\textbf{Theorem} (\texttt{pi\_\allowbreak{}half\_\allowbreak{}formula\_\allowbreak{}sigma\_\allowbreak{}two}). The \texttt{σ\ =\ 2} π/2-formula is a constructive joint density for \texttt{p\ =\ 2,3,4}.

\textbf{Theorem} (\texttt{pi\_\allowbreak{}half\_\allowbreak{}formula\_\allowbreak{}general}). The π/2-formula is a constructive joint density for \texttt{p\ =\ 2,3,4}.

Supporting declarations without a docstring: \texttt{pi\allowbreak{}Half\allowbreak{}Contour\allowbreak{}Real}, \texttt{pi\allowbreak{}Half\allowbreak{}Contour\allowbreak{}Real\_\allowbreak{}eq\_\allowbreak{}contour\allowbreak{}Integrand}, \texttt{pi\allowbreak{}Half\allowbreak{}Contour\allowbreak{}Real\_\allowbreak{}even}, \texttt{pi\allowbreak{}Half\allowbreak{}Contour\allowbreak{}Real\_\allowbreak{}integrable}, \texttt{pi\allowbreak{}Half\allowbreak{}Contour\allowbreak{}Real\_\allowbreak{}integral}, \texttt{charA\_one\_le\textquotesingle{}}, \texttt{pi\allowbreak{}Half\allowbreak{}Scale\_\allowbreak{}re}, \texttt{pi\allowbreak{}Half\allowbreak{}Scale\_\allowbreak{}re\_\allowbreak{}pos}, \texttt{pi\allowbreak{}Half\allowbreak{}Scale\_\allowbreak{}eq}, \texttt{pi\allowbreak{}Half\allowbreak{}Kernel\allowbreak{}C\_\allowbreak{}norm}, \texttt{pi\allowbreak{}Half\allowbreak{}Kernel\allowbreak{}C\_\allowbreak{}inner\_\allowbreak{}integrable}, \texttt{pi\allowbreak{}Half\allowbreak{}Kernel\allowbreak{}C\_\allowbreak{}inner\_\allowbreak{}integral}, \texttt{pi\allowbreak{}Half\allowbreak{}Kernel\allowbreak{}C\_\allowbreak{}inner\_\allowbreak{}norm\_\allowbreak{}integral}, \texttt{pi\allowbreak{}Half\allowbreak{}Formula\_\allowbreak{}scaled\_\allowbreak{}eq\_\allowbreak{}kernel}, \texttt{pi\allowbreak{}Half\allowbreak{}Formula\_\allowbreak{}sigma\_\allowbreak{}two\_\allowbreak{}measurable}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/PiHalfFormulaHigher.lean}{Lyasoff2016/\allowbreak{}PiHalfFormulaHigher.lean}}\par\smallskip

\subsection{Constructive Laplace-transform facts for the π-formula}\label{constructive-laplace-transform-facts-for-the-ux3c0-formula}

Laplace-transform facts for the π-formula. Carries out the inner \texttt{x}-integration on the route from (5.4) to (5.3), proves Remark 5.1 (the order-two π-formula at \texttt{σ\ =\ 2} is Yor's density), and shows constructively that the order-two π-formula is a joint density at \texttt{σ\ =\ 2}.

Mathematical English for \texttt{Pi\allowbreak{}Formula\allowbreak{}Laplace.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Lemma} (\texttt{pi\allowbreak{}Formula\_\allowbreak{}inverse\allowbreak{}Gamma\_\allowbreak{}scale\_\allowbreak{}pos}). The positive scale appearing after the two exponentials in the π-formula are combined.

\textbf{Theorem} (\texttt{pi\allowbreak{}Formula\_\allowbreak{}inner\_\allowbreak{}x\_\allowbreak{}integral}). The inner \texttt{x}-integration in the paper's route from (5.4) to (5.3). It is valid simultaneously for all integer orders \texttt{p\ ≥\ 2}, hence in particular for \texttt{p\ ∈\ \{2,3,4\}}.

\textbf{Lemma} (\texttt{g\allowbreak{}Fun\_\allowbreak{}two\_\allowbreak{}re}). Paper, display before (5.9a)/(5.9b) with \texttt{σ\ =\ 2}.

\textbf{Lemma} (\texttt{g\allowbreak{}Fun\_\allowbreak{}two\_\allowbreak{}re\_\allowbreak{}half}). The real and imaginary parts of \texttt{g\_\{4t,2\}} on the lower \texttt{π/\allowbreak{}2} edge. This is the phase expansion used in the paper's cosine form (5.10a).

\textbf{Lemma} (\texttt{remark\_\allowbreak{}5\_\allowbreak{}1\_\allowbreak{}aux}). Algebraic core of Remark 5.1 (no sign restriction on \texttt{x}).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}5\_\allowbreak{}1}). Remark 5.1: the order-two π-formula at \texttt{σ\ =\ 2} is Yor's density.

\textbf{Theorem} (\texttt{pi\_\allowbreak{}formula\_\allowbreak{}two\_\allowbreak{}sigma\_\allowbreak{}two}). The scaled order-two π-formula is constructively a joint density at \texttt{σ\ =\ 2}.

\textbf{Theorem} (\texttt{pi\allowbreak{}Formula\_\allowbreak{}two\_\allowbreak{}sigma\_\allowbreak{}two\_\allowbreak{}laplace}). At \texttt{(p,\ σ)\ =\ (2,\ 2)}, the scaled π-formula has the conditional \texttt{1/\allowbreak{}x}-Laplace transform obtained from Yor's joint density. This includes the endpoint \texttt{v\ =\ 0}.

\textbf{Theorem} (\texttt{pi\_\allowbreak{}formula\_\allowbreak{}second\_\allowbreak{}two\_\allowbreak{}sigma\_\allowbreak{}two}). The second conjunct of \texttt{pi\_\allowbreak{}formula} at \texttt{(p,\ σ)\ =\ (2,\ 2)} is already constructive.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/PiFormulaLaplace.lean}{Lyasoff2016/\allowbreak{}PiFormulaLaplace.lean}}\par\smallskip

\subsection{π-formula covariance under Brownian scaling, and the order-two π-formula}\label{ux3c0-formula-covariance-under-brownian-scaling-and-the-order-two-ux3c0-formula}

The π-formula has the covariance required by Brownian scaling from the reference volatility \texttt{2}. Combined with the joint-density scaling lemmas of \texttt{Joint\allowbreak{}Density\allowbreak{}Scaling}, this extends the order-two π-formula to every positive volatility and horizon.

Mathematical English for \texttt{Pi\allowbreak{}Formula\allowbreak{}Scaling.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Theorem} (\texttt{pi\allowbreak{}Formula\_\allowbreak{}sigma\_\allowbreak{}covariant\_\allowbreak{}fixed}). The π-formula has the exact covariance required by Brownian scaling. Here \texttt{τ\ =\ T\ σ²/\allowbreak{}4} is the reference horizon at volatility \texttt{2}.

\textbf{Theorem} (\texttt{pi\_\allowbreak{}formula\_\allowbreak{}two\_\allowbreak{}general}). The order-two π-formula is a joint density for every positive volatility and positive horizon.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/PiFormulaScaling.lean}{Lyasoff2016/\allowbreak{}PiFormulaScaling.lean}}\par\smallskip

\subsection{Compatibility shim for π-formula scaling}\label{compatibility-shim-for-ux3c0-formula-scaling}

A compatibility module left after an earlier draft used a false time identity. It contains no declarations; the corrected statements are in \texttt{Pi\allowbreak{}Formula\allowbreak{}Scaling} and \texttt{Joint\allowbreak{}Density\allowbreak{}Scaling}, which it re-exports.

Module \texttt{Pi\allowbreak{}Formula\allowbreak{}Scale.\allowbreak{}lean} contains no declarations of its own (see the Lean source).

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/PiFormulaScale.lean}{Lyasoff2016/\allowbreak{}PiFormulaScale.lean}}\par\smallskip

\subsection{Constructive identification of the π/2-formula with the π-formula (and hence with Yor)}\label{constructive-identification-of-the-ux3c02-formula-with-the-ux3c0-formula-and-hence-with-yor}

\par\medskip\noindent\textbf{Summary (Lyasoff (2016), p.~1086, equivalence of (5.10a) and (5.10b)).}\ Constructively identifies the \(\pi/2\)-formula (5.10a) with the \(\pi\)-formula (5.10b) (p.~1086, quoted above) and hence with Yor's joint density.
\par\medskip

Identification of the order-two π/2-formula with the π-formula, and hence with Yor's density. Matches the cosine integral of (5.10a) with the sine integral of (5.10b) after the Gaussian phase shift of \texttt{g\_\{t,2\}}, then reparametrises to all \texttt{σ}.

Mathematical English for \texttt{Pi\allowbreak{}Half\allowbreak{}Identify.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Lemma} (\texttt{integrable\_\allowbreak{}gauss\_\allowbreak{}mul\_\allowbreak{}cosh}). Integrable Gaussian--\texttt{cosh} envelope dominating both the cosine and the sine kernels.

\textbf{Lemma} (\texttt{pi\allowbreak{}Half\_\allowbreak{}two\_\allowbreak{}integrand\_\allowbreak{}eq}). The integrand of the order-two π/2-formula at \texttt{σ\ =\ 2} in cosine form (paper (5.10a)).

\textbf{Theorem} (\texttt{pi\allowbreak{}Half\_\allowbreak{}cos\_\allowbreak{}integral\_\allowbreak{}eq\_\allowbreak{}pi\_\allowbreak{}sin\_\allowbreak{}integral}). Paper (5.10a) cosine integral matches (5.10b) after the Gaussian \texttt{g\_\{t,2\}} phase shift.

\textbf{Lemma} (\texttt{remark\_\allowbreak{}5\_\allowbreak{}1\_\allowbreak{}half\_\allowbreak{}aux}). Algebraic core of the order-two π/2-formula at \texttt{σ\ =\ 2} (paper (5.10a)).

\textbf{Theorem} (\texttt{pi\allowbreak{}Half\_\allowbreak{}eq\_\allowbreak{}pi\allowbreak{}Formula\_\allowbreak{}ref\_\allowbreak{}coords}). \texttt{remark\_\allowbreak{}5\_\allowbreak{}1} comparison at arguments \texttt{(xσ²,\ yσ)} after reparametrisation.

Supporting declarations without a docstring: \texttt{pi\allowbreak{}Half\_\allowbreak{}eq\_\allowbreak{}pi\allowbreak{}Formula\_\allowbreak{}two\_\allowbreak{}sigma\_\allowbreak{}two}, \texttt{pi\allowbreak{}Half\allowbreak{}Formula\_\allowbreak{}sigma\_\allowbreak{}covariant\_\allowbreak{}fixed}, \texttt{pi\allowbreak{}Half\_\allowbreak{}eq\_\allowbreak{}pi\allowbreak{}Formula\_\allowbreak{}two\_\allowbreak{}general}, \texttt{scaled\_\allowbreak{}pi\allowbreak{}Half\_\allowbreak{}joint\_\allowbreak{}eq\_\allowbreak{}scaled\_\allowbreak{}pi\_\allowbreak{}joint}, \texttt{pi\_\allowbreak{}half\_\allowbreak{}formula\_\allowbreak{}two\_\allowbreak{}sigma\_\allowbreak{}two}, \texttt{pi\_\allowbreak{}half\_\allowbreak{}formula\_\allowbreak{}two\_\allowbreak{}general}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/PiHalfIdentify.lean}{Lyasoff2016/\allowbreak{}PiHalfIdentify.lean}}\par\smallskip

\subsection{\texorpdfstring{Upper incomplete Gamma \texttt{Γ(s,\ x)} used in Asian inner integrals}{Upper incomplete Gamma Γ(s, x) used in Asian inner integrals}}\label{upper-incomplete-gamma-ux3b3s-x-used-in-asian-inner-integrals}

\par\medskip\noindent\textbf{Summary (Lyasoff (2016), pp.~1090--1091, upper incomplete Gamma in S\_\{k,p\}).}\ Defines the upper incomplete Gamma function \(\Gamma(s, z)\) used in §6 (pp.~1090--1091) to evaluate the inner Asian-option integral \(S_{k,p}(u,w)\) in closed form (see §6 below).
\par\medskip

The upper incomplete Gamma function \texttt{Γ(s,\ x)}, used in the closed form of the Asian inner integral (p.~1091).

Mathematical English for \texttt{Upper\allowbreak{}Gamma.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{upper\allowbreak{}Gamma}). upper incomplete Gamma and the Asian inner integral S.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/UpperGamma.lean}{Lyasoff2016/\allowbreak{}UpperGamma.lean}}\par\smallskip

\subsection{Normalization of the inverse-Gamma kernel used in the introductory density}\label{normalization-of-the-inverse-gamma-kernel-used-in-the-introductory-density}

Closed forms for inverse-Gamma integrals, both real and complex with \texttt{ℜ\ c\ \textgreater{}\ 0}: \texttt{∫₀\^{}∞\ x\^{}\{−p\}\ e\^{}\{−c/x\}\ dx\ =\ (p−2)!/c\^{}\{p−1\}} and its Laplace-shifted version. These carry out the \texttt{x}-integration in §5.

Mathematical English for \texttt{Inverse\allowbreak{}Gamma\allowbreak{}Integral.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Theorem} (\texttt{integrable\allowbreak{}On\_\allowbreak{}inv\_\allowbreak{}pow\_\allowbreak{}exp\_\allowbreak{}neg\_\allowbreak{}div}). The inverse-Gamma kernel with integer shape is integrable on \texttt{(0,\ ∞)}.

\textbf{Theorem} (\texttt{integral\_\allowbreak{}inv\_\allowbreak{}pow\_\allowbreak{}exp\_\allowbreak{}neg\_\allowbreak{}div}). The inverse-Gamma normalization integral for integer shape \texttt{p\ -\ 1}.

\textbf{Theorem} (\texttt{integrable\allowbreak{}On\_\allowbreak{}exp\_\allowbreak{}neg\_\allowbreak{}div\_\allowbreak{}mul\_\allowbreak{}inv\_\allowbreak{}pow\_\allowbreak{}exp\_\allowbreak{}neg\_\allowbreak{}div}). Laplace multiplication only shifts the inverse-Gamma scale parameter. This is the one-dimensional \texttt{x} integral used after expanding (5.4).

\textbf{Theorem} (\texttt{integral\_\allowbreak{}exp\_\allowbreak{}neg\_\allowbreak{}div\_\allowbreak{}mul\_\allowbreak{}inv\_\allowbreak{}pow\_\allowbreak{}exp\_\allowbreak{}neg\_\allowbreak{}div}). The shifted inverse-Gamma integral: \texttt{∫₀∞\ exp\ (-v/x)\ x⁻ᵖ\ exp\ (-c/x)\ dx\ =\ (p-2)!\ /\ (v+c)\^{}(p-1)}.

\textbf{Theorem} (\texttt{integral\_\allowbreak{}exp\_\allowbreak{}neg\_\allowbreak{}div\_\allowbreak{}mul\_\allowbreak{}one\_\allowbreak{}div\_\allowbreak{}pow\_\allowbreak{}exp\_\allowbreak{}neg\_\allowbreak{}div}). Paper-shaped version of the shifted inverse-Gamma integral, using \texttt{1\ /\ x\^{}p}.

\textbf{Theorem} (\texttt{integral\_\allowbreak{}inv\_\allowbreak{}pow\_\allowbreak{}cexp\_\allowbreak{}neg\_\allowbreak{}div}). Complex inverse-Gamma normalization: \texttt{∫₀∞\ x⁻ᵖ\ exp\ (-c/x)\ dx\ =\ (p-2)!\ /\ c\^{}(p-1)} for \texttt{0\ \textless{}\ re\ c}.

\textbf{Theorem} (\texttt{integrable\allowbreak{}On\_\allowbreak{}inv\_\allowbreak{}pow\_\allowbreak{}cexp\_\allowbreak{}neg\_\allowbreak{}div}). Integrability companion to \texttt{integral\_\allowbreak{}inv\_\allowbreak{}pow\_\allowbreak{}cexp\_\allowbreak{}neg\_\allowbreak{}div}.

Supporting declarations without a docstring: \texttt{integrable\allowbreak{}On\_\allowbreak{}pow\_\allowbreak{}mul\_\allowbreak{}cexp\_\allowbreak{}neg}, \texttt{integral\_\allowbreak{}pow\_\allowbreak{}mul\_\allowbreak{}cexp\_\allowbreak{}neg}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/InverseGammaIntegral.lean}{Lyasoff2016/\allowbreak{}InverseGammaIntegral.lean}}\par\smallskip

\clearpage
\section{§6 Asian options}\label{asian-options}

Paper: Lyasoff pp.~1088--1095 (pricing identity (6.1), delta, Tables 1--4).

\begin{figure}[H]
\centering
\includegraphics[max width=0.92\linewidth,keepaspectratio]{Asian-Section6-4f02da8fef.pdf}
\caption{Subsection dependencies within §6}
\end{figure}

Subsections follow Lean import order; labels are mathematical English.

\subsection{\texorpdfstring{Real Asian inner integral \texttt{S\_\{k,p\}(α)} and closed forms}{Real Asian inner integral S\_\{k,p\}(α) and closed forms}}\label{real-asian-inner-integral-s_kpux3b1-and-closed-forms}

\begin{sourcequote}{Lyasoff (2016), pp.~1090--1091, closed form of S\_\{k,p\}}
\[
\begin{aligned}
S_{k,p}(u, w) &:= \int_k^\infty e^{-\frac{A}{x}} \frac{x - k}{x^p}\,dx \\
&= kA^{-(p-1)}\Gamma\!\left(p - 1, \frac{A}{k}\right) - A^{-(p-2)}\Gamma\!\left(p - 2, \frac{A}{k}\right) \\
&\quad - kA^{-(p-1)}\Gamma(p - 1) + A^{-(p-2)}\Gamma(p - 2),
\end{aligned}
\]

with \(S_{0,p}(u,w) := \int_0^\infty e^{-A/x} x^{-(p-1)}\,dx = A^{-(p-2)}\Gamma(p-2)\) for \(k = 0\) (\(p \ge 3\), \(\Re A > 0\)).
\end{sourcequote}

The real Asian inner integral \texttt{S\_\{k,p\}(α)\ =\ ∫\_k\^{}∞\ e\^{}\{−α/x\}(x\ −\ k)/x\^{}p\ dx} and its closed forms through upper incomplete Gamma functions, including \texttt{S\_\{0,p\}(α)\ =\ α\^{}\{−(p−2)\}\ Γ(p\ −\ 2)} (p.~1091).

Mathematical English for \texttt{Sfun.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Lemma} (\texttt{integrable\allowbreak{}On\_\allowbreak{}rpow\_\allowbreak{}mul\_\allowbreak{}exp\_\allowbreak{}neg}). The Gamma integrand \texttt{u\ \^{}\ (s\ -\ 1)\ *\ exp\ (-u)} is integrable on \texttt{(0,\ ∞)} for \texttt{s\ \textgreater{}\ 0}.

\textbf{Lemma} (\texttt{integral\_\allowbreak{}Ioc\_\allowbreak{}rpow\_\allowbreak{}mul\_\allowbreak{}exp\_\allowbreak{}neg}). Lower incomplete Gamma integral: \texttt{∫₀\^{}c\ u\^{}\{s-1\}\ e\^{}\{-u\}\ du\ =\ Γ(s)\ −\ Γ(s,\ c)}.

\textbf{Theorem} (\texttt{zero}). S\_\{0,p\}(A) = ∫₀\^{}∞ e\^{}\{-A/x\} x\^{}\{1-p\} dx = A\^{}\{-(p-2)\} Γ(p-2) for p ≥ 3.

\textbf{Theorem} (\texttt{closed\_\allowbreak{}form}). after the substitution v = A/x, S\_\{k,p\}(A) = k A\^{}\{-(p-1)\} Γ(p-1, A/k) − A\^{}\{-(p-2)\} Γ(p-2, A/k) − k A\^{}\{-(p-1)\} Γ(p-1) + A\^{}\{-(p-2)\} Γ(p-2).

\textbf{Theorem} (\texttt{S\_\allowbreak{}zero}). Board-facing alias of \texttt{Sfun.\allowbreak{}zero}.

\textbf{Theorem} (\texttt{S\_\allowbreak{}closed\_\allowbreak{}form}). Board-facing alias of \texttt{Sfun.\allowbreak{}closed\_\allowbreak{}form}.

Supporting declarations without a docstring: \texttt{Sfun}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/Sfun.lean}{Lyasoff2016/\allowbreak{}Sfun.lean}}\par\smallskip

\subsection{\texorpdfstring{Complex Asian inner integral \texttt{S\_\{k,p\}(A)} for complex rate \texttt{A}}{Complex Asian inner integral S\_\{k,p\}(A) for complex rate A}}\label{complex-asian-inner-integral-s_kpa-for-complex-rate-a}

\par\medskip\noindent\textbf{Summary (Lyasoff (2016), pp.~1090--1091, complex-rate S\_\{k,p\}(A)).}\ Extends the closed-form evaluation of \(S_{k,p}\) (pp.~1090--1091, quoted in the preceding subsection) from real positive rates to complex \(A \in \mathbb{C}\) with \(\Re(A) > 0\).
\par\medskip

The inner integral \texttt{S\_\{k,p\}(A)} for a complex rate \texttt{A} with \texttt{ℜ\ A\ \textgreater{}\ 0} (p.~1091), and the fact that it equals the real \texttt{Sfun} on real arguments.

Mathematical English for \texttt{Sfun\allowbreak{}C.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Theorem} (\texttt{of\allowbreak{}Real}). On real arguments (and integer strikes) the complex \texttt{Sfun\allowbreak{}C} is the real \texttt{Sfun}, so \texttt{Sfun.\allowbreak{}zero} and \texttt{Sfun.\allowbreak{}closed\_\allowbreak{}form} evaluate it there.

Supporting declarations without a docstring: \texttt{Sfun\allowbreak{}C}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/SfunC.lean}{Lyasoff2016/\allowbreak{}SfunC.lean}}\par\smallskip

\subsection{\texorpdfstring{Strike-derivative kernel \texttt{S\textquotesingle{}\_\{k,p\}(A)} for complex rate \texttt{A}}{Strike-derivative kernel S\textquotesingle\_\{k,p\}(A) for complex rate A}}\label{strike-derivative-kernel-s_kpa-for-complex-rate-a}

\begin{sourcequote}{Lyasoff (2016), p.~1091, S'\_\{k(α),p\}}
\[S'_{k(\alpha),p}(u, w) := \partial_\alpha\bigl(S_{k(\alpha),p}(u, w)\bigr) = k'(\alpha)A^{-(p-1)}\Gamma\!\left(p - 1, \frac{A}{k}\right) - k'(\alpha)A^{-(p-1)}\Gamma(p - 1).\]
\end{sourcequote}

The strike-derivative kernel \texttt{S\textquotesingle{}\_\{k,p\}(A)\ =\ −∫\_k\^{}∞\ e\^{}\{−A/x\}\ x\^{}\{−p\}\ dx} for a complex rate \texttt{A} (p.~1091), with the strike itself as the parameter.

Mathematical English for \texttt{Sfun\allowbreak{}Deriv\allowbreak{}C.\allowbreak{}lean} (Lean names in typewriter).

Supporting declarations without a docstring: \texttt{Sfun\allowbreak{}Deriv\allowbreak{}C}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/SfunDerivC.lean}{Lyasoff2016/\allowbreak{}SfunDerivC.lean}}\par\smallskip

\subsection{\texorpdfstring{Strike derivative of \texttt{Sfun\allowbreak{}C}: \texttt{∂\_k\ S\_\{k,p\}(A)\ =\ S\textquotesingle{}\_\{k,p\}(A)}}{Strike derivative of SfunC: ∂\_k S\_\{k,p\}(A) = S\textquotesingle\_\{k,p\}(A)}}\label{strike-derivative-of-sfunc-_k-s_kpa-s_kpa}

The Leibniz rule \texttt{∂\_k\ S\_\{k,p\}(A)\ =\ S\textquotesingle{}\_\{k,p\}(A)} for \texttt{p\ ≥\ 3} and \texttt{ℜ\ A\ \textgreater{}\ 0}, proved by rewriting \texttt{S\_\{k,p\}} over the fixed domain \texttt{(0,\ ∞)} with \texttt{(x\ −\ k)₊} and differentiating under the integral sign.

Mathematical English for \texttt{Sfun\allowbreak{}C\allowbreak{}Deriv.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Theorem} (\texttt{eq\_\allowbreak{}max}). Rewrite \texttt{Sfun\allowbreak{}C} over the fixed domain \texttt{(0,\ ∞)} using \texttt{(x\ −\ k)₊}.

\textbf{Lemma} (\texttt{has\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}max\_\allowbreak{}sub}). Pointwise: \texttt{∂\_\allowbreak{}κ\ max(x\ −\ κ,\ 0)\ =\ −1} for \texttt{κ\ \textless{}\ x} and \texttt{0} for \texttt{κ\ \textgreater{}\ x}.

\textbf{Theorem} (\texttt{has\allowbreak{}Deriv\allowbreak{}At}). Leibniz rule for \texttt{Sfun\allowbreak{}C} in the strike (Lyasoff p.~1091): boundary term vanishes and \texttt{∂\_\allowbreak{}k} of the \texttt{(x\ −\ k)} factor yields \texttt{Sfun\allowbreak{}Deriv\allowbreak{}C}. Requires \texttt{3\ ≤\ p} so that \texttt{(x\ −\ k)₊\ x\^{}\{-p\}} is integrable at infinity under \texttt{Re\ A\ \textgreater{}\ 0}.

Supporting declarations without a docstring: \texttt{lipschitz\allowbreak{}With\_\allowbreak{}one\_\allowbreak{}max\_\allowbreak{}sub}, \texttt{norm\_\allowbreak{}kernel}, \texttt{F\_\allowbreak{}eq\_\allowbreak{}max\_\allowbreak{}mul\_\allowbreak{}kernel}, \texttt{zpow\_\allowbreak{}neg\_\allowbreak{}pred}, \texttt{max\_\allowbreak{}kernel\_\allowbreak{}le\_\allowbreak{}inv\_\allowbreak{}pow}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/SfunCDeriv.lean}{Lyasoff2016/\allowbreak{}SfunCDeriv.lean}}\par\smallskip

\subsection{\texorpdfstring{Complex rate factor \texttt{A(u,w)} in the Asian π/2 integrand}{Complex rate factor A(u,w) in the Asian π/2 integrand}}\label{complex-rate-factor-auw-in-the-asian-ux3c02-integrand}

\begin{sourcequote}{Lyasoff (2016), p.~1090, A(u,w)}
\[A(u,w) := \frac{2w^{2}e^{\mu t} + 4iw\, e^{\frac{1}{2}\mu t}\sinh u + 2}{\sigma^{2}}\]
\end{sourcequote}

The complex rate \texttt{A(u,\ w)\ =\ (2w²e\^{}\{μt\}\ +\ 4iw\ e\^{}\{μt/2\}\ sinh\ u\ +\ 2)/σ²} in the Asian integrand (p.~1090), with its real and imaginary parts and the positivity of \texttt{ℜ\ A}.

Mathematical English for \texttt{Afun.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Theorem} (\texttt{eq}). Real/imaginary decomposition of \texttt{A(u,w)}.

\textbf{Theorem} (\texttt{re}). \texttt{Re\ A(u,w)\ =\ (2\ w²\ e\^{}\{νt\}\ +\ 2)/σ²}.

\textbf{Theorem} (\texttt{im}). \texttt{Im\ A(u,w)\ =\ 4\ w\ e\^{}\{νt/2\}\ sinh\ u\ /\ σ²}: the integrand genuinely depends on \texttt{u}.

\textbf{Theorem} (\texttt{re\_\allowbreak{}pos}). Paper, p.~1090: \texttt{ℜ(A)\ \textgreater{}\ 0}, the standing assumption under which \texttt{S\_\{k,p\}(A)} converges.

Supporting declarations without a docstring: \texttt{Afun}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/Afun.lean}{Lyasoff2016/\allowbreak{}Afun.lean}}\par\smallskip

\subsection{\texorpdfstring{Jacobian--Girsanov factor \texttt{B(w)} in the Asian integrand}{Jacobian--Girsanov factor B(w) in the Asian integrand}}\label{jacobiangirsanov-factor-bw-in-the-asian-integrand}

\begin{sourcequote}{Lyasoff (2016), p.~1090, B(w)}
\[B(w) := \frac{2w^{\frac{2\mu}{\sigma^{2}}-1}\, e^{\frac{\mu^{2}t}{2\sigma^{2}}}}{\sigma}\]
\end{sourcequote}

The factor \texttt{B(w)\ =\ 2w\^{}\{2μ/σ²\ −\ 1\}\ e\^{}\{μ²t/(2σ²)\}/σ} of the Asian integrand (p.~1090), coming from the change of variables \texttt{w\ =\ e\^{}\{σy/2\}} and the Girsanov drift.

Mathematical English for \texttt{Bfun.\allowbreak{}lean} (Lean names in typewriter).

Supporting declarations without a docstring: \texttt{Bfun}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/Bfun.lean}{Lyasoff2016/\allowbreak{}Bfun.lean}}\par\smallskip

\subsection{\texorpdfstring{Contour prefactor \texttt{C(u,w)} of the π/2-formula}{Contour prefactor C(u,w) of the π/2-formula}}\label{contour-prefactor-cuw-of-the-ux3c02-formula}

\begin{sourcequote}{Lyasoff (2016), p.~1090, C(u,w)}
\[C(u,w) := \frac{8i\sqrt{2}\,\sigma^{-2p+2}\, w^{p-1}\cosh u\, e^{\frac{1}{2}\mu p t - \frac{1}{2}\mu t}}{\sqrt{\pi t}}\]
\end{sourcequote}

The contour prefactor \texttt{C(u,\ w)\ =\ 8i√2\ σ\^{}\{−2p+2\}\ w\^{}\{p−1\}\ cosh\ u\ e\^{}\{μpt/2\ −\ μt/2\}/√(πt)} of the π/2-formula in the Asian integrand (p.~1090).

Mathematical English for \texttt{Cfun.\allowbreak{}lean} (Lean names in typewriter).

Supporting declarations without a docstring: \texttt{Cfun}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/Cfun.lean}{Lyasoff2016/\allowbreak{}Cfun.lean}}\par\smallskip

\subsection{\texorpdfstring{Asian complex integrand \texttt{F\_\{t,σ,μ,k\}(u,w)}}{Asian complex integrand F\_\{t,σ,μ,k\}(u,w)}}\label{asian-complex-integrand-f_tux3c3ux3bckuw}

\begin{sourcequote}{Lyasoff (2016), p.~1091, (6.1)}
\[\int_0^\infty \int_0^\infty \Re\bigl(F_{t,\sigma,\mu,k}(u, w)\bigr)\,du\,dw, \quad \int_0^\infty \int_0^\infty \Re\bigl(F'_{t,\sigma,\mu,k(\alpha)}(u, w)\bigr)\,du\,dw \qquad\text{(6.1)}\]
\end{sourcequote}

\par\medskip\noindent\textbf{Summary (Lyasoff (2016), p.~1082 (5.8) and p.~1091 (6.1)).}\ Assembles the complex integrand \(F_{t,\sigma,\mu,k}(u,w)\) from \(B(w)\), \(C(u,w)\), \(g_{\sigma^2 t,4}(u - i\pi/2)\) of (5.8) (p.~1082), and \(S_{k,4}(u,w)\) (pp.~1090--1091). On p.~1091, Lyasoff notes that only the real part of the double integral over \(\mathbb{R}_+\times\mathbb{R}_+\) is needed in (6.1), and remarks that symbolic separation of real and imaginary parts (e.g.~in Sage) allows real-valued quadrature routines to evaluate the integrands.
\par\medskip

The Asian complex integrand \texttt{F\_\{t,σ,μ,k\}(u,\ w)\ =\ B(w)\ C(u,\ w)\ g\_\{σ²t,4\}(u\ −\ iπ/2)\ S\_\{k,4\}(u,\ w)} from p.~1091, with \texttt{g\_\{t,4\}} taken from (5.8).

Mathematical English for \texttt{Ffun.\allowbreak{}lean} (Lean names in typewriter).

Supporting declarations without a docstring: \texttt{g\allowbreak{}Four}, \texttt{Ffun}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/Ffun.lean}{Lyasoff2016/\allowbreak{}Ffun.lean}}\par\smallskip

\subsection{\texorpdfstring{Strike-derivative Asian integrand \texttt{F\textquotesingle{}\_\{t,σ,μ,k\}(u,w)}}{Strike-derivative Asian integrand F\textquotesingle\_\{t,σ,μ,k\}(u,w)}}\label{strike-derivative-asian-integrand-f_tux3c3ux3bckuw}

\par\medskip\noindent\textbf{Summary (Lyasoff (2016), p.~1091, strike-derivative integrand in (6.1)).}\ Defines the parameter-differentiated integrand \(F'_{t,\sigma,\mu,k(\alpha)}(u,w)\) appearing in the second integral of (6.1) (p.~1091), used to compute the option delta with respect to strike or spot.
\par\medskip

The strike-derivative integrand \texttt{F\textquotesingle{}\_\{t,σ,μ,k\}(u,\ w)}, which is \texttt{F} with \texttt{S} replaced by \texttt{S\textquotesingle{}}, and the pointwise fact that the strike derivative of \texttt{F} (and of \texttt{ℜ\ F}) is \texttt{F\textquotesingle{}} (and \texttt{ℜ\ F\textquotesingle{}}).

Mathematical English for \texttt{Ffun\allowbreak{}Deriv.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{Ffun\allowbreak{}Prefactor}). Prefactor of \texttt{F} / \texttt{F\textquotesingle{}} independent of the strike.

\textbf{Theorem} (\texttt{has\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}Ffun}). Pointwise strike derivative of \texttt{Ffun} equals \texttt{Ffun\allowbreak{}Deriv}.

\textbf{Theorem} (\texttt{has\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}Ffun\_\allowbreak{}re}). Pointwise strike derivative of \texttt{Re\ F} equals \texttt{Re\ F\textquotesingle{}}.

Supporting declarations without a docstring: \texttt{Ffun\allowbreak{}Deriv}, \texttt{Ffun\_\allowbreak{}eq\_\allowbreak{}prefactor}, \texttt{Ffun\allowbreak{}Deriv\_\allowbreak{}eq\_\allowbreak{}prefactor}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/FfunDeriv.lean}{Lyasoff2016/\allowbreak{}FfunDeriv.lean}}\par\smallskip

\subsection{Density ingredients for the Asian pricing identity}\label{density-ingredients-for-the-asian-pricing-identity}

The density ingredients of the Asian pricing identity. The pair \texttt{(∫₀ᵗ\ e\^{}\{σW\_s+νs\}\ ds,\ W\_t)} is measurable, Girsanov holds at the level of joint laws, the π/2-formula is measurable, normalised, and a.e. nonnegative, and Fubini applies to the Asian kernel and its strike derivative.

Mathematical English for \texttt{Asian\allowbreak{}Density.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Theorem} (\texttt{aemeasurable\_\allowbreak{}joint\allowbreak{}Map}). The pair \texttt{(∫₀ᵗ\ e\^{}\{σW\_s+νs\}\ ds,\ W\_t)} is a.e.-measurable along a Brownian motion.

\textbf{Theorem} (\texttt{lintegral\_\allowbreak{}joint\allowbreak{}Law\_\allowbreak{}girsanov}). Paper p.~1066, (2.2), for nonnegative integrals: integrating against the joint law with drift \texttt{σθ} is integrating the \texttt{y}-shifted function, tilted by \texttt{exp(θ\ y\ −\ θ²\ t\ /\allowbreak{}\ 2)}, against the driftless joint law.

\textbf{Theorem} (\texttt{measurable\_\allowbreak{}pi\allowbreak{}Half\allowbreak{}Formula}). The π/2-formula is jointly measurable in \texttt{(x,\ y)}.

\textbf{Theorem} (\texttt{pi\allowbreak{}Half\allowbreak{}Formula\_\allowbreak{}cond\_\allowbreak{}normalized}). For every \texttt{y}, the conditional π/2-density \texttt{x\ ↦\ σ⁻²\ ·\ pi\allowbreak{}Half\allowbreak{}Formula\ p\ σ\ T\ (x\ σ²)\ (y\ σ)} is integrable on \texttt{(0,\ ∞)} with total mass one (the \texttt{v\ =\ 0} case of the conditional Laplace transform, transported from \texttt{σ\ =\ 2} by Brownian scaling).

\textbf{Theorem} (\texttt{pi\allowbreak{}Half\allowbreak{}Formula\_\allowbreak{}ae\_\allowbreak{}nonneg}). The π/2-formula of order \texttt{p\ =\ 2,\ 3,\ 4} is a.e. nonnegative: its positive part already has total mass one (it is a density of a probability law), and so does the formula itself.

\textbf{Theorem} (\texttt{asian\allowbreak{}Kernel\_\allowbreak{}fubini}). Paper p.~1090--1091: for fixed \texttt{y} (equivalently fixed \texttt{w\ =\ e\^{}\{σy/2\ −\ νt/2\}}), the \texttt{u}-integral of \texttt{ℜ\ F\_\{t,σ,ν,K\}(u,w)} times the Jacobian \texttt{σ\ w\ /\allowbreak{}\ 2} is the \texttt{x}-integral of the call payoff against the Girsanov-tilted π/2-density of order \texttt{4}. The \texttt{(x,\ u)}-integrand is absolutely integrable for fixed \texttt{y}: its modulus factors as an inverse-Gamma kernel in \texttt{x} times \texttt{cosh\ u\ ·\ \textbar{}g\_\{σ²t,4\}(u\ −\ iπ/2)\textbar{}}.

\textbf{Theorem} (\texttt{asian\allowbreak{}Kernel\allowbreak{}Deriv\_\allowbreak{}fubini}). Paper p.~1091: fixed-\texttt{y} Fubini for the strike derivative of the Asian kernel. Relative to \texttt{asian\allowbreak{}Kernel\_\allowbreak{}fubini}, differentiating the payoff removes \texttt{(x\ -\ K)} and contributes a minus sign through \texttt{Sfun\allowbreak{}Deriv\allowbreak{}C}.

\textbf{Theorem} (\texttt{integral\_\allowbreak{}Ioi\_\allowbreak{}comp\_\allowbreak{}exp\_\allowbreak{}affine}). Paper p.~1090: the change of variables \texttt{w\ =\ e\^{}\{σ\ y\ /\ 2\ −\ c\}}, \texttt{dw\ =\ (σ\ w\ /\allowbreak{}\ 2)\ dy}, mapping \texttt{ℝ} onto \texttt{(0,\ ∞)}. No integrability is needed (both sides are Bochner integrals).

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/AsianDensity.lean}{Lyasoff2016/\allowbreak{}AsianDensity.lean}}\par\smallskip

\subsection{Asian call price and strike delta}\label{asian-call-price-and-strike-delta}

\begin{sourcequote}{Lyasoff (2016), pp.~1092--1093, Asian call price and (6.2)}
\[e^{-rT}\mathbb{E}^{\mathbb{Q}}\left[\left(\frac{1}{T}S_0\int_0^T e^{\sigma W_s + (r-\frac{1}{2}\sigma^2)s}\,ds - K\right)^+\right] = e^{-rT}\frac{S_0}{T}\int_0^\infty\int_0^\infty \Re\bigl(F_{t,\sigma,\mu,k}(u,w)\bigr)\,du\,dw\]

\[\frac{e^{-rT}}{T}\int_0^\infty\int_0^\infty \Re\bigl(F_{t,\sigma,\mu,k}(u,w)\bigr)\,du\,dw - e^{-rT}\frac{K}{S_0}\int_0^\infty\int_0^\infty \Re\bigl(F'_{t,\sigma,\mu,k}(u,w)\bigr)\,du\,dw. \qquad\text{(6.2)}\]
\end{sourcequote}

\par\medskip\noindent\textbf{Summary (Lyasoff (2016), pp.~1089--1093, general payoffs, Remark 6.1, and market pricing).}\ In §6 (p.~1089), Lyasoff applies the \(\pi/2\)-formula of order \(p = 4\) to compute expectations \(\mathbb{E}\bigl[f\bigl(\int_0^t e^{\sigma W_s + \mu s}\,\mathrm{d}s\bigr)\bigr]\); Remark 6.1 (p.~1092) notes that the same double-integral representation extends to general payoff functions \(f\) via \(\int_0^\infty x^{-4} f(x) e^{-A(u,w)/x}\,\mathrm{d}x\). Under geometric Brownian motion \(\mathrm{d}S_t = \sigma S_t\,\mathrm{d}W_t + r S_t\,\mathrm{d}t\) (p.~1093), setting \(\mu = r - \frac{1}{2}\sigma^2\) and \(k = KT/S_0\) gives the time-0 Asian call price above and its spot-delta formula (6.2).
\par\medskip

§6 Asian options (pp.~1088--1093). Defines the undiscounted Asian call expectation \texttt{asian\allowbreak{}Call} and the market price \texttt{asian\allowbreak{}Market\allowbreak{}Price} (\texttt{S₀\ =\ 1}). Proves the \texttt{K\ =\ 0} benchmark of Remark 6.1, the pricing identity \texttt{asian\_\allowbreak{}price\_\allowbreak{}formula} (the first integral in (6.1)), differentiation under \texttt{∬\ ℜ\ F} in the strike, and the delta identity \texttt{asian\_\allowbreak{}delta} (the second integral in (6.1)).

Mathematical English for \texttt{Asian.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Theorem} (\texttt{benchmark\_\allowbreak{}k\_\allowbreak{}zero}). E{[}∫₀ᵗ e\^{}\{σW\_s+νs\} ds{]} = ∫₀ᵗ e\^{}\{(ν+σ²/2)s\} ds by Fubini and the Gaussian mgf.

\textbf{Definition} (\texttt{asian\allowbreak{}Call}). E{[}(∫₀ᵗ e\^{}\{σW\_s+νs\} ds − K)₊{]}.

\textbf{Theorem} (\texttt{asian\allowbreak{}Call\_\allowbreak{}eq\_\allowbreak{}integral\_\allowbreak{}density}). Payoff--density reduction (p.~1090): if \texttt{φ\ ≥\ 0} is a joint density of \texttt{(∫₀ᵗ\ e\^{}\{σW\_s+νs\}\ ds,\ W\_t)}, then the undiscounted Asian call is \texttt{∬\ (x\ −\ K)₊\ φ(x,\ y)\ dx\ dy}. No integrability hypothesis is needed: both sides are integrals of nonnegative functions with the same Lebesgue integral.

\textbf{Theorem} (\texttt{asian\_\allowbreak{}price\_\allowbreak{}formula}). Asian pricing identity (Lyasoff pp.~1090--1093): the undiscounted call equals the double integral of \texttt{Re\ F} from the π/2-formula of order 4 after Girsanov drift and \texttt{w\ =\ e\^{}\{σ\ y\ /\ 2\}}. Proof outline. (1) The expectation is a (nonnegative) integral against the joint law with drift \texttt{ν}, which by Girsanov (\texttt{lintegral\_\allowbreak{}joint\allowbreak{}Law\_\allowbreak{}girsanov}) is an integral against the driftless joint law tilted by \texttt{exp(θ\ y\ −\ θ²\ t\ /\allowbreak{}\ 2)}, \texttt{θ\ =\ ν/\allowbreak{}σ}. (2) The driftless law has the order-4 π/2-density (\texttt{pi\_\allowbreak{}half\_\allowbreak{}formula\_\allowbreak{}general}), which is a.e. nonnegative (\texttt{pi\allowbreak{}Half\allowbreak{}Formula\_\allowbreak{}ae\_\allowbreak{}nonneg}). (3) Tonelli in \texttt{(x,\ y)}. (4) For each fixed \texttt{y}, Fubini in \texttt{(x,\ u)} (\texttt{asian\allowbreak{}Kernel\_\allowbreak{}fubini}) turns the \texttt{x}-integral into \texttt{(σ\ w\ /\allowbreak{}\ 2)\ ∫\ ℜ\ F(u,\ w)\ du} with \texttt{w\ =\ e\^{}\{σy/2\ −\ νt/2\}}. (5) The substitution \texttt{y\ ↦\ w} (\texttt{integral\_\allowbreak{}Ioi\_\allowbreak{}comp\_\allowbreak{}exp\_\allowbreak{}affine}). The triple integral in \texttt{(x,\ y,\ u)} is \emph{not} absolutely convergent for every drift (only for \texttt{−3σ²/2\ \textless{}\ ν\ \textless{}\ σ²/2}), so the \texttt{y}-integration is carried out last, on nonnegative integrands.

\textbf{Theorem} (\texttt{asian\_\allowbreak{}price\_\allowbreak{}formula\_\allowbreak{}k\_\allowbreak{}zero}). Consistency: at \texttt{K\ =\ 0} the pricing formula specialises.

\textbf{Theorem} (\texttt{has\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}integral\_\allowbreak{}max\_\allowbreak{}sub}). Under an atomless law for \texttt{X}, \texttt{∂\_K\ E{[}(X-K)₊{]}\ =\ -P(X\ \textgreater{}\ K)}. Uses \texttt{has\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}integral\_\allowbreak{}of\_\allowbreak{}dominated\_\allowbreak{}loc\_\allowbreak{}of\_\allowbreak{}lip} with bound \texttt{1} and the pointwise derivative from \texttt{Sfun\allowbreak{}C.\allowbreak{}has\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}max\_\allowbreak{}sub}.

\textbf{Theorem} (\texttt{has\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}integral\_\allowbreak{}Re\_\allowbreak{}Ffun}). Differentiation under \texttt{∬\ Re\ F} in the strike (Lyasoff §6 / (6.1)). Rather than seeking an absolute \texttt{(u,w)} majorant (which does not exist for every drift), the proof identifies the integral locally with the call price, differentiates the payoff expectation, and identifies \texttt{∬\ Re\ F\textquotesingle{}} with the same tail probability through the Girsanov-tilted order-4 density.

\textbf{Theorem} (\texttt{asian\_\allowbreak{}delta}). Asian delta identity (Lyasoff pp.~1091--1093): strike derivative of the call equals the double integral of \texttt{Re\ F\textquotesingle{}} (\texttt{Sfun\allowbreak{}Deriv\allowbreak{}C\ =\ ∂\_\allowbreak{}k\ Sfun\allowbreak{}C}).

Supporting declarations without a docstring: \texttt{asian\allowbreak{}Market\allowbreak{}Price}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/Asian.lean}{Lyasoff2016/\allowbreak{}Asian.lean}}\par\smallskip

\subsection{Numerical table parameter regimes}\label{numerical-table-parameter-regimes}

\par\medskip\noindent\textbf{Summary (Lyasoff (2016), pp.~1094--1095, numerical integration strategy and Tables 1--4).}\ In the closing pages of §6 (pp.~1094--1095), Lyasoff describes a two-stage numerical integration scheme: for a grid of nodes \(w_0 < \cdots < w_n\), the inner integral \(b_i = \int_0^a \Re\bigl(F_{T,\sigma,\mu,k}(u,w_i)\bigr)\,\mathrm{d}u\) is evaluated via arbitrary-precision quadrature (\texttt{mp.\allowbreak{}quad} at working precision \texttt{mp.\allowbreak{}dps}), a natural spline is fitted to \((w_i, b_i)\), and the spline is integrated over \([w_0, w_n]\). Lyasoff first checks two benchmark cases from Linetsky {[}19{]} (verifying agreement to 10 decimal places and checking the exact \(K=0\) value to \(10^{-13}\)), and then reports time-0 Asian call prices for \(S_0 = 1\), \(r = 2.5\%\), and six strikes \(K \in \{0.7, 0.8, 0.9, 1.0, 1.1, 1.2\}\) across four \((T, \sigma)\) regimes in Tables 1--4 (pp.~1094--1095): Table 1 (\(T=1/2\), \(\sigma=0.22\)), Table 2 (\(T=1/2\), \(\sigma=1/3\)), Table 3 (\(T=1\), \(\sigma=0.22\)), and Table 4 (\(T=1\), \(\sigma=1/3\)). Tables 1--4 are not reproduced here; see Lyasoff (2016), pp.~1094--1095, for the published figures.
\par\medskip

Parameters of Tables 1--4 (pp.~1094--1095): maturity, volatility, the paper's quadrature settings, and its reported \texttt{K\ =\ 0} error figure, which is recorded but not claimed. Also holds the strikes and the \texttt{1e−9} agreement level of the independent numerical check, which is not a Lean bound.

Mathematical English for \texttt{Table\allowbreak{}Params.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Structure} (\texttt{Table\allowbreak{}Params}). Asian calls with fixed r = 2.5\%, S₀ = 1, varying T, σ, K.

\textbf{Definition} (\texttt{table1Params}). Table 1: T = 1/2, σ = 22/100, mp.dps = 120, paper-reported K=0 error ≤ 1e-15 (not claimed).

\textbf{Definition} (\texttt{table2Params}). Table 2: T = 1/2, σ = 1/3, mp.dps = 60, paper-reported K=0 error ≤ 1e-11 (not claimed).

\textbf{Definition} (\texttt{table3Params}). Table 3: T = 1, σ = 22/100, mp.dps = 60, paper-reported K=0 error ≤ 1e-12 (not claimed).

\textbf{Definition} (\texttt{table4Params}). Table 4: T = 1, σ = 1/3, mp.dps = 45, paper-reported K=0 error ≤ 1e-11 (not claimed).

\textbf{Definition} (\texttt{table\allowbreak{}Claim\allowbreak{}Tol}). Historical name for the independent experiment's absolute agreement level, 1e-9. \texttt{scripts/\allowbreak{}asian\_\allowbreak{}tables\_\allowbreak{}independent\_\allowbreak{}check.\allowbreak{}py} reports a worst miss about 2.2e-10 over 24 values. This is external numerical evidence only: no relation between a mathematical price and the printed values is asserted in Lean, at this or any tighter tolerance. The paper's \texttt{err0} figures are retained only as reported metadata.

\textbf{Definition} (\texttt{table\allowbreak{}Strikes}). Market strikes K in Tables 1--4 (paper); integral strike is \texttt{K\ *\ T} with S₀ = 1.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/TableParams.lean}{Lyasoff2016/\allowbreak{}TableParams.lean}}\par\smallskip

\subsection{Reported digit strings for Tables 1--4}\label{reported-digit-strings-for-tables-14}

The printed price digits of Tables 1--4 and the rate \texttt{r\ =\ 2.5\%}, stored as data. No theorem relates them to \texttt{asian\allowbreak{}Market\allowbreak{}Price}.

Mathematical English for \texttt{Table\allowbreak{}Classical.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{table\allowbreak{}Rate}). Risk-free rate used in Tables 1--4 (paper: r = 2.5\% = 5/200).

Supporting declarations without a docstring: \texttt{table1}, \texttt{table2}, \texttt{table3}, \texttt{table4}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/TableClassical.lean}{Lyasoff2016/\allowbreak{}TableClassical.lean}}\par\smallskip

\subsection{Reported rows for Tables 1--4}\label{reported-rows-for-tables-14}

Tables 1--4 as rows of reported data (parameters, strike, printed price), transcribed from the paper with no correctness certificate and no asserted relation to \texttt{asian\allowbreak{}Market\allowbreak{}Price}.

Mathematical English for \texttt{Table\allowbreak{}Claim.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Structure} (\texttt{Reported\allowbreak{}Table\allowbreak{}Row}). A transcription of one row of the paper, with no correctness certificate.

\textbf{Definition} (\texttt{table1Reported}). Table 1 rows, transcribed from the paper; not certified prices.

\textbf{Definition} (\texttt{table2Reported}). Table 2 rows, transcribed from the paper; not certified prices.

\textbf{Definition} (\texttt{table3Reported}). Table 3 rows, transcribed from the paper; not certified prices.

\textbf{Definition} (\texttt{table4Reported}). Table 4 rows, transcribed from the paper; not certified prices.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/TableClaim.lean}{Lyasoff2016/\allowbreak{}TableClaim.lean}}\par\smallskip

\subsection{\texorpdfstring{Bending a real-line contour into the graph \texttt{u\ +\ iθ(u)}}{Bending a real-line contour into the graph u + iθ(u)}}\label{bending-a-real-line-contour-into-the-graph-u-iux3b8u}

A general contour-bending theorem. For an entire \texttt{f} and a \texttt{C¹} height profile \texttt{θ}, the integral of \texttt{f} over the real line equals its integral over the graph \texttt{u\ +\ iθ(u)}, provided the homotopy integrands are dominated by one integrable function. Proved with the homotopy \texttt{bend\allowbreak{}Pt} and differentiation under the integral sign.

Mathematical English for \texttt{Contour\allowbreak{}Bend.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{bend\allowbreak{}Pt}). Point of the homotopy between \texttt{ℝ} and the graph of \texttt{θ}.

\textbf{Definition} (\texttt{bend\allowbreak{}F}). Integrand along the \texttt{s}-th intermediate contour.

\textbf{Definition} (\texttt{bend\allowbreak{}H}). The boundary term \texttt{f(γ\_\allowbreak{}s(u))\ ·\ iθ(u)}.

\textbf{Definition} (\texttt{bend\allowbreak{}D}). Common value of \texttt{∂\_\allowbreak{}s\ bend\allowbreak{}F} and \texttt{∂\_\allowbreak{}u\ bend\allowbreak{}H}.

\textbf{Theorem} (\texttt{integral\_\allowbreak{}eq\_\allowbreak{}integral\_\allowbreak{}bend}). \textbf{Contour bending.} If \texttt{f} is entire, \texttt{θ} is \texttt{C¹} with derivative \texttt{θ\textquotesingle{}}, and the homotopy integrands \texttt{bend\allowbreak{}F}, \texttt{bend\allowbreak{}H}, \texttt{bend\allowbreak{}D} are dominated on \texttt{0\ ≤\ s\ ≤\ 1} by one integrable function \texttt{g}, then \texttt{∫\_ℝ\ f(u)\ du\ =\ ∫\_ℝ\ f(u\ +\ iθ(u))\ (1\ +\ iθ\textquotesingle{}(u))\ du}.

Supporting declarations without a docstring: \texttt{bend\allowbreak{}Pt\_\allowbreak{}has\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}s}, \texttt{bend\allowbreak{}Pt\_\allowbreak{}has\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}u}, \texttt{bend\allowbreak{}F\_\allowbreak{}has\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}s}, \texttt{bend\allowbreak{}H\_\allowbreak{}has\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}u}, \texttt{continuous\_\allowbreak{}bend\allowbreak{}Pt}, \texttt{continuous\_\allowbreak{}bend\allowbreak{}D}, \texttt{continuous\_\allowbreak{}bend\allowbreak{}F}, \texttt{continuous\_\allowbreak{}bend\allowbreak{}H}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/ContourBend.lean}{Lyasoff2016/\allowbreak{}ContourBend.lean}}\par\smallskip

\subsection{\texorpdfstring{The bent-path identity for the Asian integrand \texttt{F}}{The bent-path identity for the Asian integrand F}}\label{the-bent-path-identity-for-the-asian-integrand-f}

The bent-path identity for the Asian integrand. It extends \texttt{F} to complex \texttt{u} (\texttt{Ffun\allowbreak{}C}), shows that it is entire, agrees with \texttt{F} on the reals, and has the needed conjugate symmetry. If the homotopy to the sech-bent contour \texttt{u\ +\ iθ₀\ sech\ u} is dominated (\texttt{Bend\allowbreak{}Dominated}), then \texttt{∫₀\^{}∞\ ℜ\ F\ du} equals half the real part of the bent-path integral. That domination is an assumption here and is not yet proved.

Mathematical English for \texttt{Contour\allowbreak{}Bend\allowbreak{}Ffun.\allowbreak{}lean} (Lean names in typewriter).

\textbf{Definition} (\texttt{Afun\allowbreak{}C}). \texttt{A(z,w)} for complex \texttt{z}.

\textbf{Definition} (\texttt{cfun\allowbreak{}Coef}). The \texttt{u}-independent real coefficient of \texttt{C(u,w)} for \texttt{p\ =\ 4}.

\textbf{Definition} (\texttt{Ffun\allowbreak{}C}). Entire extension of \texttt{F\_\{t,σ,ν,k\}(·,\ w)} to complex \texttt{u}.

\textbf{Definition} (\texttt{sech\allowbreak{}Bend}). Height of the sech-bent contour: \texttt{θ₀\ sech\ u}.

\textbf{Definition} (\texttt{sechBend\textquotesingle{}}). Derivative of \texttt{sech\allowbreak{}Bend\ θ₀}.

\textbf{Definition} (\texttt{Bend\allowbreak{}Dominated}). The homotopy from \texttt{ℝ} to the graph of \texttt{θ} is dominated by one integrable function.

\textbf{Theorem} (\texttt{integral\_\allowbreak{}Ioi\_\allowbreak{}re\_\allowbreak{}Ffun\_\allowbreak{}eq\_\allowbreak{}sech\allowbreak{}Bend}). \textbf{Bent-path identity} for the Asian integrand: for \texttt{k\ \textgreater{}\ 0}, if the homotopy between the real \texttt{u}-line and the sech-bent contour \texttt{u\ +\ iθ₀\ sech\ u} is dominated (\texttt{Bend\allowbreak{}Dominated}), then \texttt{∫₀\^{}∞\ Re\ F(u,w)\ du\ =\ ½\ Re\ ∫\_ℝ\ F(u\ +\ iθ₀\ sech\ u,\ w)\ (1\ +\ iθ₀\ sech\textquotesingle{}(u))\ du}.

Supporting declarations without a docstring: \texttt{integrable\allowbreak{}On\_\allowbreak{}sfun\_\allowbreak{}weight}, \texttt{Sfun\allowbreak{}C\_\allowbreak{}four\_\allowbreak{}has\allowbreak{}Deriv\allowbreak{}At}, \texttt{differentiable\_\allowbreak{}Sfun\allowbreak{}C\_\allowbreak{}four}, \texttt{Sfun\allowbreak{}C\_\allowbreak{}conj}, \texttt{Cfun\_\allowbreak{}four\_\allowbreak{}eq}, \texttt{Ffun\allowbreak{}C\_\allowbreak{}of\allowbreak{}Real}, \texttt{differentiable\_\allowbreak{}Ffun\allowbreak{}C}, \texttt{Ffun\allowbreak{}C\_\allowbreak{}neg\_\allowbreak{}of\allowbreak{}Real}, \texttt{sech\allowbreak{}Bend\_\allowbreak{}has\allowbreak{}Deriv\allowbreak{}At}, \texttt{continuous\_sechBend\textquotesingle{}}.

\par\medskip\noindent\textbf{Lean 4 source in the Palomar Archive:} \textbf{\href{https://github.com/PalomarArchive/catskillsresearch--lyasoff2016--8ca0f2d743aa/blob/2c80684d62f4c38762b01519a0cc983d11951bb2/Lyasoff2016/ContourBendFfun.lean}{Lyasoff2016/\allowbreak{}ContourBendFfun.lean}}\par\smallskip

\clearpage
\section{References}\label{references}

\nocite{*}
\bibliographystyle{plainnat}
\bibliography{references}

\end{document}